\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage{enumitem}
\usepackage[hidelinks,breaklinks=true,hypertexnames=false]{hyperref}
\usepackage{xurl,accsupp,mathrsfs}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}

\newcommand{\cS}{\mathcal S}
\newcommand{\cY}{\mathcal Y}

\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}

\newcommand{\nc}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\ab}{\mathrm{ab}}

\DeclareMathOperator{\Inn}{Inn}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\rank}{rank}

\newcommand{\copyeq}[2]{\BeginAccSupp{method=escape,ActualText={\detokenize{#1}}}#2\EndAccSupp{}}
\newcommand{\mathcopy}[1]{\copyeq{#1}{#1}}
\setlist{itemsep=2pt,topsep=4pt}
\title{Universal 2-Knot Groups and\\Cyclic Branched Covers of Every Degree}
\author{Akihiro Koide\\[2pt]\small
\href{https://orcid.org/0009-0002-8391-3480}{ORCID: 0009-0002-8391-3480}}
\date{}
\hypersetup{bookmarksdepth=2,pdftitle={Universal 2-Knot Groups and Cyclic Branched Covers of Every Degree},pdfauthor={Akihiro Koide}}
\begin{document}
\maketitle
\begin{abstract}
We construct a smooth $2$-sphere in the standard four-sphere
whose knot group contains every finitely presented group.
This answers an embedding question of Gonz\'alez-Acu\~na, Gordon
and Simon. A single finitely presented universal subgroup of the
commutator group injects compatibly into the fundamental groups of
all cyclic branched covers of degree at least two. In degree $d$
its translates generate their free product of $d$ factors, and
every quotient of this product embeds isometrically in the
corresponding quotient of the covering group for suitable generators.
Every finitely generated subgroup of the commutator group maps
injectively to the cover group in every sufficiently large degree. The finite cyclic branched covers are integral
homology four-spheres. Their groups contain every finite group and
have only trivial finite-dimensional representations over fields. The construction combines two lifts through central
extensions with a surgery relation conjugating a free pair.

We also prescribe kernels and word problem degrees in quotients
and give a sharp degree-four test for a class of meridional
presentations. We construct families in which corresponding finite
branched covers have diffeomorphic total spaces, yet abstract
commensurability of the knot groups encodes every computably
enumerable equivalence relation. For smoothly unknotted spheres in Euclidean four-space,
the worst cost of untying, measured by the square root of area
divided by normal radius, eventually exceeds every computable
function of the initial budget.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}

Gonz\'alez-Acu\~na, Gordon and Simon asked whether every finitely
presented group embeds in the group of a $2$-knot
\cite[p.~167, Question (2)]{GGS}. Gordon \cite[Theorem 1.4 and
Conjecture 1.6(2)]{Gordon} constructed a ribbon surface of genus
$40$ with a universal group and stated the genus-zero question for
one knot containing all recursively presented groups. A universal
finitely presented group makes the two embedding questions equivalent.
We give an affirmative answer and ask how much of the subgroup can
be kept when the meridian is made periodic.

For knot dimensions at least three the embedding statement follows
from the higher-dimensional realization theory
\cite{Ker65,GGS}. A smooth sphere in dimension four requires
control of the ambient manifold. The recent preprint
\emph{No Algorithm Recognizes the 4-Sphere} \cite{Claude} obtains
a $2$-knot group with unsolvable word problem, and undecidability
of unknotting, by combining twist-spun trefoils and cancelling
circle surgeries. Section 8 of that paper explicitly leaves the
embedding question open. We use its trefoil blocks, shift arguments
and surgery method. The new difficulty is to retain a whole group
law inside the presentation. A representation in which prescribed
words have the right values may give only a quotient of the
subgroup generated by those words. We first force the relators
to hold in the constructed group itself. We then use a separate
representation to exclude any extra relations.

There is also a topological obstruction to an immediate
passage to covers. Write $t$ for a meridian. In passing from the
exterior to the cyclic branched cover of degree $d$ one kills
the lifts of $t^d$. An embedding in the exterior group alone
gives no control over the kernel of this operation. We choose
the relation involving $t$ so that the kernel can be read from
a cyclic list of free generators.

Write $\copyeq{G(K) = pi_1(S^4 minus K)}{G(K)=\pi_1(S^4\setminus K)}$, $\copyeq{X_d(K)}{X_d(K)}$ for the $d$-fold cyclic
cover of $\copyeq{S^4}{S^4}$ branched over $K$, and $\copyeq{N_d(K) = pi_1 X_d(K)}{N_d(K)=\pi_1 X_d(K)}$.
Set $\copyeq{N_infty(K) = G(K)'}{N_\infty(K)=G(K)'}$. Use compatible base paths for the maps
from the infinite cyclic cover and between finite degrees ordered
by divisibility.

\begin{theorem}[Simultaneous universality]\label{thm:main}
There exist a smooth $2$-knot $K$ in the standard $\copyeq{S^4}{S^4}$, a meridian $t$
and a finitely presented subgroup $\copyeq{U <= G(K)'}{U\le G(K)'}$ containing every countable recursively
presented group up to isomorphism, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $d\ge2$ the natural map $\copyeq{G(K)' -> N_d(K)}{G(K)'\to N_d(K)}$ is injective
on $U$. These copies agree under reduction from degree $e$ to degree
$d$ whenever $d\mid e$. Each $\copyeq{X_d(K)}{X_d(K)}$ is an integral homology
four-sphere.
\item Write $U_i$ for the image of
$U^{t^i}$. In every finite degree $d$ these groups generate
their free product
\begin{equation}\label{eq:orbitproduct}
 \copyeq{U_0 * U_1 * ... * U_(d-1) injects into N_d(K).}
 {U_0*U_1*\cdots*U_{d-1}\ \lhook\joinrel\longrightarrow\ N_d(K).}
\end{equation}
Reduction identifies the factors with congruent indices.
Each finitely generated subgroup of $G(K)'$ maps injectively
to $N_d(K)$ for all sufficiently large $d$.
\item Every nontrivial quotient of $\copyeq{N_d(K)}{N_d(K)}$, for $\copyeq{2 <= d <= infinity}{2\le d\le\infty}$,
contains all finite groups and a nonabelian free group. Every
finite-dimensional linear representation of $\copyeq{N_d(K)}{N_d(K)}$ over any field
is trivial.
\item The Alexander module of $K$ vanishes. Every finite-dimensional
linear representation of $G(K)$ has cyclic image, and the Gluck twist
of $K$ is standard.
\end{enumerate}
\end{theorem}

An additional choice in the construction makes
\eqref{eq:orbitproduct} isometric even after imposing arbitrary
relations on the free product, as specified in
Theorem~\ref{thm:marked}(i).
Already at $d=2$ the group of a closed integral homology four-sphere
can thus contain all finitely presented groups while admitting no
nontrivial finite quotient. The distinction between containing a
finite subgroup and having a finite image persists in every degree.
We impose no ribbon condition on the embedded sphere.

\subsection{How to preserve the subgroup}

The distinction between the meridians is central to the argument.
In the first knot the meridian $\mu$ belongs to a trefoil block.
In the final knot this whole block lies in the commutator group,
and a new meridian $t$ carries $u$ to $u\mu$ by conjugation.
Here are the three steps.
\begin{enumerate}
\item To insert a finitely presented group $B$, use four ordered
families and an involution between them. Mixed commutators provide
an action on the group generated by the last two families. Two
explicit lifts across central kernels turn this action into a
homomorphism on $B$ (Section~\ref{sec:four}).
\item Realize all required commutations by controlling the order
of factors in one surgery word. A representation using a different
attachment point for each successive relation proves injectivity
and keeps a distinguished meridian free from the embedded group.
The representation can also preserve word length in every quotient
of $B$ (Theorem~\ref{thm:block}).
\item Change the meridian by a pair of surgeries. The new relation
conjugates two free generators. Imposing period $d$ places these
generators at two distinct positions of a cycle, even for $d=2$.
Normal form then preserves the \emph{same} copy of $B$.
An interval of $h$ consecutive copies of the original surgery
group survives precisely in degrees $d>h$. For $h\ge2$, at $d=h$ the two
endpoints become identified.
A choice of one commutator ensures that every nontrivial quotient of
the covering group still contains specified subgroups
(Sections~\ref{sec:surgery} and \ref{sec:one}).
\end{enumerate}
Sections~\ref{sec:trefoil}--\ref{sec:one} give the entire proof of
Theorem~\ref{thm:main}.

\subsection{Quotients and what the covers detect}

The remaining results concern three ways of varying the construction.
Except where simultaneous realization is asserted, the knots in
different statements may differ.

First, one may prescribe what survives a quotient.
In Theorem~\ref{thm:marked} the relations may involve several
different translates at once. A second construction extends
arbitrary finite images of the free product to finite images of the
covering group, a property incompatible with part (iii) of the main
theorem when the input group has a nontrivial finite image.
Theorem~\ref{thm:allquot} characterizes the finitely generated
groups that can be required in \emph{every} nontrivial quotient.
Theorem~\ref{thm:spectrum} prescribes a kernel on a common free
subgroup and determines the possible Turing degrees of the
quotients. For another fixed knot the quotient controls
word length, the sharp bound on query size and filling area
(Theorems~\ref{thm:code}--\ref{thm:area}). The double cover has
an additional quadratic contribution to filling area.

Second, one can ask how much of the knot the covering spaces
determine. For a presentation with one cyclic edge and meridional
stable letter, degree four already tests cyclicity of the knot
group, and this threshold is sharp (Theorem~\ref{thm:trichotomy}).
Even for branched covers with universal fundamental group, the
existence of proper finite covers is undecidable (Theorem~\ref{thm:alternatives}).
In the other direction, we construct knots whose exterior groups
encode every computably enumerable equivalence relation under
isomorphism, while all corresponding finite branched covers,
including nonregular ones, have the same unmarked total spaces
(Theorem~\ref{thm:ceer}). Sections~\ref{sec:fill} and
\ref{sec:cost} give consequences for contractible fillings and
the geometry of smooth untying. If the initial cost is bounded by $N$,
the worst cost of untying a smooth unknotted sphere eventually
exceeds every computable function of $N$ (Theorem~\ref{thm:cost}).

Finally, Sections~\ref{sec:surface} and \ref{sec:ribbon} consider
changes of branch surface and the additional ribbon condition.
The ribbon constructions use the two-relator theorem of MacManus
and Vankov \cite{MV}. The topological unknotting assertion for
tori also uses Conway \cite{Conway}. These inputs are confined
to Section~\ref{sec:ribbon}. The sole use of Wagner's embedding
theorem \cite{Wagner} is in Corollary~\ref{cor:Wagner}.

Sections~\ref{sec:square}--\ref{sec:regular} study a different
constraint on the meridian in degree two. They give lower bounds
for normal generation by squared twisted words and an exact
power criterion for tree actions used in those bounds.

\section{Trefoil groups and simultaneous shifts}\label{sec:trefoil}

We write actions on the right, including the action of automorphisms, and use
\[
\mathcopy{ a^b=b^{-1}ab,\qquad [a,b]=a^{-1}a^b,\qquad \nc{S}_G
   =\text{the normal closure of \(S\) in \(G\)} .}
\]
Write $C_n$ for a cyclic group of order $n$ and $C_\infty=\Z$.
An amalgamation in this paper identifies the indicated subgroups, with no
other relations between the factors. We use the normal form theorems for
amalgams and HNN extensions \cite{LS,Serre}. In particular two subgroups
of opposite factors meeting the edge group trivially generate their free
product. We will use this even when the factors have torsion.

\subsection{The meridian and the six-step shift}

The following groups and the two shift arguments below are from
\cite[Section 3]{Claude}. We include the calculations to fix the meridians,
signs and order of multiplication needed for the construction.
Let
\begin{equation}\label{eq:trefoil}
 \copyeq{D(n) = <u_i (i in Z/n) | u_i = u_(i+1) u_(i+2)^(-1)>, P(n) = D(n) semidirect <mu>, u_i^mu = u_(i+1), y = u_0, x = u_0 u_3.}
 {\begin{aligned}
 D(n)&=\langle u_i\ (i\in\Z/n)\mid u_i=u_{i+1}u_{i+2}^{-1}\rangle,\\
 P(n)&=D(n)\rtimes\langle\mu\rangle,\qquad
          u_i^\mu=u_{i+1},\qquad y=u_0,\quad x=u_0u_3 .
 \end{aligned}}
\end{equation}
Here $\mu$ has infinite order. The shift on $D(n)$ is denoted by $\delta$.
Equivalently,
\begin{equation}\label{eq:braid}
 \copyeq{P(n) = <a,a' | aa'a = a'aa', [a^n,a'] = 1>, a = mu, u_0 = (a')^(-1) a.}
 {P(n)=\langle a,a'\mid aa'a=a'aa',\ [a^n,a']=1\rangle,
 \qquad a=\mu,\qquad u_0=(a')^{-1}a .}
\end{equation}
Indeed, putting $\mathcopy{a'=a u_0^{-1}}$ in the braid relation gives
$u_1^{-1}=u_2^{-1}u_0^{-1}$. Its conjugates give the other relations
in \eqref{eq:trefoil}, and the second relator gives periodicity.
Both $a$ and $\mathcopy{a'}$ are meridians. The group is normally generated by $a$.

For the geometric identification, take the $n$-twist spin of the
trefoil \cite{Zeeman}. Remove a ball containing a trivial subarc of
the trefoil. The exterior of the remaining arc has the trefoil group,
since restoring the trivial arc glues along an annulus inducing an
isomorphism on the added side. Undoing the rotation in $B^3\times S^1$
gives the product of the arc exterior with the spinning circle. In the
cap $S^2\times D^2$ minus the two end disks, a meridian survives and
the spinning circle in product coordinates winds $\pm n$ times around
that meridian. Van Kampen identifies the extra central generator with
$a^{\pm n}$, giving \eqref{eq:braid}. The orientation of the meridian
will be fixed by the choice $a=\mu$.

Put $\mathcopy{c=aa'}$. Then $b=ac$ satisfies $b^2=c^3$ and $a=bc^{-1}$.
Consequently $c^3$ is central. In \eqref{eq:trefoil},
\begin{equation}\label{eq:central}
 \copyeq{c^3 = (a^2 u_0^(-1))^3 = a^6 u_4^(-1) u_2^(-1) u_0^(-1) = a^6 x^(-1).}
 {c^3=(a^2u_0^{-1})^3=a^6 u_4^{-1}u_2^{-1}u_0^{-1}=a^6x^{-1}.}
\end{equation}
Here $u_2u_4=u_3$. Thus $x$ commutes with $\mu$ and induces the
six-step shift. In particular $x=u_i u_{i+3}$ for every $i$.
There is an involutory automorphism
\begin{equation}\label{eq:theta}
 \copyeq{theta(mu) = mu^(-1), theta(u_i) = u_(-i-3)^(-1), theta(x) = x^(-1), theta(y)^(-1)y = x.}
 {\theta(\mu)=\mu^{-1},\qquad
 \theta(u_i)=u_{-i-3}^{-1},\qquad
 \theta(x)=x^{-1},\qquad \theta(y)^{-1}y=x .}
\end{equation}
For the recurrence, $u_{-i-4}^{-1}u_{-i-5}=u_{-i-3}^{-1}$, and the
shift is reversed. The last two formulas now follow by multiplication.

For $n=3$ all $u_i^2=x$. The recurrence gives
$u_1u_0u_1^{-1}=u_0^{-1}$, so $x=x^{-1}$ and $D(3)$ has at most
eight elements. The assignment $(u_0,u_1,u_2)=(i,j,-k)$ in the
quaternions gives all eight. Thus $D(3)=Q_8$ with $x$ the central
involution.

\begin{lemma}[Two shift calculations]\label{lem:shift}
Suppose the indicated subgroups are images of the groups $D(n)$, with
the specified action on their named generators.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\rho$ shifts one such group by one step and commutes with
$f$ and $f^y$, then $f$ centralizes the group.
\item Suppose $\tau$ simultaneously shifts $D(n_j)$ by $l_j$ steps,
where the $n_j$ are pairwise coprime and $\gcd(l_j,n_j)=1$.
For $Y=y_1\cdots y_b$, the group $\mathcopy{\langle\tau,\tau^Y\rangle}$
contains all the indicated images. No commutations between the images
are assumed.
\end{enumerate}
\end{lemma}

\begin{proof}
In (i) the conjugates $f^{u_i}$ are constant. Thus $f$ commutes
with $u_{i+1}u_{i+2}^{-1}=u_i$. For (ii) choose a power $\rho$ of
$\tau$ moving the last group by one step and fixing the others.
Since $\rho^Y=\rho^{y_b}$, we obtain
$(\rho^Y)^{-1}\rho=y_b^{-1}y_b^\rho=u_2$ in the last group.
Shifting gives that entire group. Conjugate $\tau^Y$ by $y_b^{-1}$
and repeat.
\end{proof}

\subsection{Controlling the order in a finite image}\label{sec:voltage}

One can use an infinite central extension to implement the six-step
shift. A finite realization will give extra information about finite
quotients. What matters is equality of two orders when a central
subgroup is factored out.

\begin{lemma}[Prescribed order]\label{lem:period}
Let $p\ge7$ be prime and let $m$ be any positive multiple of $p$.
There is a finite quotient of $D(p)$ in which $x$ has order exactly
$m$ and both $\delta$ and the restriction of $\theta$ act. In
particular $x$ has infinite order in $D(p)$.
\end{lemma}

\begin{proof}
Work with the quotient
\[
\mathcopy{ \langle a,c\mid a^p=1,\ (ac)^2=c^3\rangle}
\]
of \eqref{eq:braid}. First take the classes of
\[
\mathcopy{ a=\begin{pmatrix}1&1\\0&1\end{pmatrix},
 \qquad a'=\begin{pmatrix}1&0\\-1&1\end{pmatrix}
 \qquad\text{in }\PSL_2(\F_p).}
\]
The matrices satisfy $(ac)^2=c^3=-I$ before projection, and
$a,c,b=ac$ have projective orders $p,3,2$. On the right regular set
$X$ of their image, of size $N$, every cycle has the corresponding
length. In particular $6p\mid N$.

We first increase the degree of this transitive action by a factor
$m$ without changing the cycle lengths. On the directed $a,c$ edges
put rational increments, using the negative increment on a reversed
edge. Require zero sum around every $a,c,b$ cycle, reading each
$b$ as $ac$. Also put zero on a spanning tree of the underlying
multigraph. There are $2N$ unknowns and at most
\[
 N/p+N/3+N/2+N-1<2N
\]
equations. Take a nonzero solution and make it integral and primitive.
Each increment is itself a displacement of a based loop, using the
tree to reach and leave its edge. The loop displacements generate
$\Z$. Hence adding these increments modulo $m$ gives a transitive
action on $Y=X\times\Z/m$ with the required cycles. Write $n=Nm$.

On $Y\times\Z/m$ now let
\[
  (y,t)A=(ya,t),\qquad (y,t)C=(yc,t+w(y)).
\]
We want $C^3=(AC)^2$ to translate by $1$ on the last coordinate.
The sum of $w$ must be $1$ on each $c$ orbit and on each right
translate by $a$ of a $b$ orbit. Form a bipartite multigraph with
these two partitions as vertices and the points of $Y$ as edges.
It is connected since $c$ and $a^{-1}ba=ca$ generate the transitive
action. The demands on the two sides differ by $n/2-n/3=n/6$,
zero modulo $m$. Set weights off a spanning tree to zero, solve at a
leaf, subtract that weight at its neighbor and continue. The last
equation holds by the equality of demands. This uses no division
modulo $m$.

Now $A$ has order $p$, and $C^3$ is a translation of order $m$
independent of $A$. By \eqref{eq:central} the image $A^6 C^{-3}$ of
$x$ has order $m$. For the resulting homomorphism $\rho$ take the
image of $D(p)$ under $(\rho,\rho\theta)$. This preserves the order,
admits the shift by conjugation, and admits $\theta$ by interchange
of the two coordinates.
\end{proof}

\section{Lifting a group from four ordered families}\label{sec:four}

We need to encode a presentation with very few geometric relations.
There are two separate issues. We must prove, in the presented group,
that certain words define a homomorphism. Then we must find an image
in which its kernel is trivial. Confusing these two tasks could give a
quotient in place of a subgroup.

\subsection{A formula for lifting across a central kernel}

Use the mitosis construction of Baumslag, Dyer and Heller \cite{BDH},
in the form
\begin{equation}\label{eq:mitosis}
 \copyeq{M(T) = <T x T,s,d | (a,1)^s = (1,a), (a,1)^d = (a,a) for a in T>.}
 {M(T)=\langle T\times T,s,d\mid
          (a,1)^s=(1,a),\ (a,1)^d=(a,a)\quad(a\in T)\rangle .}
\end{equation}
Identify $T$ with the first factor. Both associated maps are isomorphisms
onto their images, so the inclusion is injective. In fact it suffices
to impose the conjugation rules on a generating set, and $M(T)$ is
generated by $T,s,d$. Notice that $[a,d]=a^s$.

\begin{lemma}\label{lem:central}
Let $q:E\to M(M(T))$ be a surjection with central kernel, and let $s,d$
be the outer stable letters. For arbitrary lifts in $E$ the formula
\begin{equation}\label{eq:lift}
 \copyeq{lambda(a) = [a-hat,d-hat]^(s-hat^(-1)), q(lambda(a)) = a}
 {\lambda(a)=[\widehat a,\widehat d]^{\widehat s^{-1}},
                  \qquad q\lambda(a)=a}
 \quad(a\in T)
\end{equation}
defines a homomorphism independent of the lifts.
\end{lemma}

\begin{proof}
Write $R=M(T)$. In $R\times R$ the factors commute. Commutators of
their lifts lie in the central kernel, hence depend only on the two
arguments and are homomorphisms in each. They vanish when either
argument belongs to $\mathcopy{R'}$. The inner mitosis gives $\mathcopy{T\subset R'}$.
For $a,b\in T$ the element $[\widehat a,\widehat d]$ lifts $(1,a)$,
so it commutes with $\widehat b$. Thus
\[
 [\widehat a\widehat b,\widehat d]
   =[\widehat a,\widehat d]^{\widehat b}[\widehat b,\widehat d]
   =[\widehat a,\widehat d][\widehat b,\widehat d].
\]
Changing a lift by a central element makes no difference, and
conjugating by $\widehat s^{-1}$ gives the assertion.
\end{proof}

\subsection{An involutory presentation}

Fix a finitely presented group $B$ with finite generating list $S$.
Put $T_0=B$, $T_i=M(T_{i-1})$ for $1\le i\le4$, writing $s_i,d_i$
for their stable letters. For each generator $p_i$ in the list for
$T_4$ adjoin an involution $f_i$ inverting it. This gives a group $Q$
containing $T_4$, by successive amalgamations with
$\mathcopy{\langle p_i\rangle\rtimes C_2}$ over $\mathcopy{\langle p_i\rangle}$.
This description works also for $p_i=1$. The construction of the
presentation never asks for the orders of the generators. Use
\[
 t_{2i-1}=p_i f_i,\qquad t_{2i}=f_i,\qquad p_i=t_{2i-1}t_{2i}.
\]
Every $t_j$ is a nonidentity involution, and
$\mathcopy{Q=\langle t_j\mid R_\ell(t)\rangle}$ is given by their squares and
the substituted relators of $T_4$.

\subsection{The four families}

Consider letters $x_{\alpha i}$, one for each $t_i$ in each of four
families $X_\alpha$, and a separate involution $z$. Order the families by
\begin{equation}\label{eq:order}
 \copyeq{X_1 < X_2 < z < X_3 < X_4.}
 {X_1<X_2<z<X_3<X_4 .}
\end{equation}
Set $a_{\alpha i}=z^{x_{\alpha i}}z=x_{\alpha i}^{-1}x_{\alpha i}^z$,
$\mathcopy{A_\alpha=\langle a_{\alpha i}\rangle}$ and $\mathcopy{J=\langle A_3,A_4\rangle}$.
For a word $w$ in the $t_i$, let $w(A_\alpha)$ denote substitution of
$a_{\alpha i}$. Make a list $\cR$ of the following words and their
conjugates by $z$:
\begin{equation}\label{eq:list}
 \copyeq{a_(alpha i) a_(beta i)^(-1) (alpha < beta), [z,R_l(A_alpha)], [z^(x_(alpha i)),R_l(A_alpha)] (alpha = 1,2).}
 {\begin{aligned}
  &a_{\alpha i}a_{\beta i}^{-1} &&(\alpha<\beta),\\
  &[z,R_\ell(A_\alpha)],\quad [z^{x_{\alpha i}},R_\ell(A_\alpha)]
       &&(\alpha=1,2).
 \end{aligned}}
\end{equation}
Every entry is $h_i=z^{q_{i1}}z^{q_{i2}}$ after reindexing. For instance
the first type gives $q_{i1}=x_{\alpha j}$, $q_{i2}=x_{\beta j}$ for
the corresponding $j$. The second line uses pairs $(1,R)$ and
$(x_{\alpha j},x_{\alpha j}R)$. Append $z$ to both words for conjugation
by $z$.

\begin{proposition}[Four families]\label{prop:four}
Suppose that in a group containing the indicated elements there is an
$e$ such that
\begin{equation}\label{eq:four}
 \copyeq{[b^e,c] = 1 for letters in strictly increasing families, [e,h] = 1 for h in R.}
 {[b^e,c]=1\quad\text{for letters in strictly increasing families
 of \eqref{eq:order}},\qquad [e,h]=1\quad(h\in\cR),}
\end{equation}
where $b$ is the earlier letter. For $a\in T_4$ choose a word for $a$
in the $t_i$ and denote its evaluations by $W_\alpha(a)$. Then
\begin{equation}\label{eq:twolifts}
 \copyeq{L(a) = [W_1(a),W_2(d_4)]^(W_1(s_4)^(-1)) in J for a in T_2, j(b) = [L(b),L(d_2)]^(L(s_2)^(-1)) in J for b in B}
 {\begin{aligned}
 L(a)&=[W_1(a),W_2(d_4)]^{W_1(s_4)^{-1}}\in J
                    &&(a\in T_2),\\
 j(b)&=[L(b),L(d_2)]^{L(s_2)^{-1}}\in J
                    &&(b\in B)
 \end{aligned}}
\end{equation}
defines a homomorphism $j:B\to J$. Under any representation sending
all four $a_{\alpha i}$ to a common image of $t_i$ under a
homomorphism from $Q$, the value of $j(b)$ is the image of $b$.
\end{proposition}

\begin{proof}
An entry $h$ supported strictly to the left of $X_\beta$, with
$\beta=3,4$, commutes with $X_\beta$, since $h=h^e$. Its conjugate by
$z$ has the same property. Thus $h$ commutes with $X_\beta^z$ and
with $A_\beta$. In the other direction, for $\alpha=1,2$ and an entry
supported strictly to the right of $X_\alpha$, first obtain
$[X_\alpha^e,h]=1$, then $[X_\alpha,h]=1$, and again
$[A_\alpha,h]=1$. In each use of support here we include the middle
letter $z$.

For fixed $i,j$ and $\copyeq{epsilon, eta in (+1, -1)}{\varepsilon,\eta\in\{1,-1\}}$ the commutators
\begin{equation}\label{eq:equalcomm}
 \copyeq{[a_(alpha i)^epsilon,a_(beta j)^eta] (alpha < beta)}
 {[a_{\alpha i}^{\varepsilon},a_{\beta j}^{\eta}]\qquad(\alpha<\beta)}
\end{equation}
are independent of the pair of families. Indeed $uv^{-1}$ centralizing
$w$ gives $w^u=w^v$, and conjugation by $z$ inverts each $a_{\alpha i}$.
Keeping the last family fixed at $4$ we can replace any first index by
$1$, and keeping the first at $1$ we can replace any second index by
$4$. The pair $(2,3)$ compares to $(1,3)$ in the same way. In passing
from one argument to the other we use $[w,u]^{-1}=[u,w]$.

Evaluate \eqref{eq:equalcomm} at $(3,4)$ to see that it belongs to $J$.
Both signs are available, so $A_1$ and $A_2$ normalize $J$ and the
corresponding generators act by the same automorphism $b_i$. Let
$\mathcopy{D=\langle b_i\rangle\le\Aut(J)}$. With $R=R_\ell(A_1)$ we have
\[
 [a_{1i},R]=[z^{x_{1i}},R]^z [z,R].
\]
Both factors centralize $J$ by the support argument. Thus $R_\ell(b)$
lies in $Z(D)$ and $t_i\mapsto b_i Z(D)$ induces a map
$Q\to D/Z(D)$. No injectivity assertion is needed here.

To keep track of the two kernels, write $\alpha$ for conjugation
on $J$ and $\phi:T_4\to D/Z(D)$ for the map just obtained.
All mixed commutators of words from the first two families belong
to $J$, since the two families commute modulo $J$ in their product
with $J$. In particular $L(a)\in J$. Use the two pullbacks
\[
 \copyeq{E_4 = T_4 x_(D/Z(D)) D, E_2 = T_2 x_(Inn(J)) J.}
 {E_4=T_4\times_{D/Z(D)}D,\qquad
 E_2=T_2\times_{\Inn(J)}J.}
\]
In $E_4$ the pairs $(a,\alpha(W_i(a)))$, $i=1,2$, lift $a$,
with ambiguity in $Z(D)$. Lemma~\ref{lem:central} gives a
homomorphism on $T_2$ whose second component is
$a\mapsto\alpha(L(a))$. This takes values in $\Inn(J)$ and defines
the left map in the second pullback. In $E_2$ the pairs $(a,L(a))$
are now lifts with ambiguity in $Z(J)$. The same lemma gives $j$
as the second component of a homomorphism on $B$. Thus we have
never assumed that $a\mapsto L(a)$ is multiplicative in $J$. The assertion about its evaluation follows twice
from $[a,d]=a^s$ in \eqref{eq:mitosis}.
\end{proof}

The two lifts explain the use of both sides of the middle involution.
A calculation only in the automorphism group could lose central
elements of the group to be embedded.

\section{Realizing the relations with twist spins}\label{sec:force}

We now prescribe one additional relation for each trefoil summand
except the last. The order of the factors in a single word enforces
both parts of \eqref{eq:four}. The use of coprime periods and the
recovery of a distinguished shift from two involutions follow
\cite[Sections 3--5]{Claude}. Here the relations must hold
simultaneously for an entire presentation.

\subsection{The presentation}

Use one block $P_I=P(n_I)$ for each $x_{\alpha i}$ and one for $z$.
Call the corresponding indices $J_1,\ldots,J_b$ in the order
\eqref{eq:order}, with any ordering within a family. The middle block
has index $Z$. Use $X$ as a running index for the other blocks in
this list. In any block write $\Gamma_I=D(n_I)$ and use subscripts
$I$ on $\mu,y,x$. Thus $x_{\alpha i}$ is the element $x_X$ of the
corresponding block, and $z=x_Z$. Add indices $C,E,D_1,\ldots,D_m$,
where $m=|\cR|$ counts entries with multiplicity, and a final index $V$.
Use $n_V=n_Z=3$. All remaining periods are pairwise distinct primes
at least $7$. Set
\[
 r=\mu_Z,\qquad s_0=rz,\qquad \sigma=r^2=s_0^2,\qquad v=x_V .
\]
Choose a positive odd integer $k$ satisfying
\begin{equation}\label{eq:crt}
 \copyeq{k = 1 mod product_j n_(J_j), k = 6 mod n_C, k = 0 mod n_(D_i) for 1 <= i <= m.}
 {k\equiv1\pmod{\prod_j n_{J_j}},\qquad
 k\equiv6\pmod{n_C},\qquad
 k\equiv0\pmod{n_{D_i}}\quad(1\le i\le m).}
\end{equation}
There is no condition at $E$. Put $\lambda=r^k$. With $q_{i1},q_{i2}$
as in \eqref{eq:list}, form the words
\begin{equation}\label{eq:word}
 \copyeq{e_0=x_E, eta_i=x_(D_i), e_i=[e_(i-1),eta_i], e=e_m, Y=y_(J_1)...y_(J_b), Q_i=q_(i1)e_(i-1)^(-1)Y, T_i*=Q_i y_(D_i) Q_i^(-1), B_j=y_(J_1)^e ... y_(J_(j-1))^e, U_j=y_(J_j)^(-1) B_j y_(J_j) B_j^(-1) (2 <= j <= b), P=T_1* ... T_m* U_b U_(b-1)...U_2, g=P y_C P^(-1) r^((1-k)/2).}
 {\begin{aligned}
 e_0&=x_E,\qquad \eta_i=x_{D_i},\qquad
       e_i=[e_{i-1},\eta_i],\qquad e=e_m,\\
 Y&=y_{J_1}\cdots y_{J_b},\qquad
 Q_i=q_{i1}e_{i-1}^{-1}Y,\qquad T_i^*=Q_i y_{D_i} Q_i^{-1},\\
 B_j&=y_{J_1}^e\cdots y_{J_{j-1}}^e,\qquad
 U_j=y_{J_j}^{-1}B_j y_{J_j} B_j^{-1}\quad(2\le j\le b),\\
 P&=T_1^*\cdots T_m^*U_b U_{b-1}\cdots U_2,\qquad
 g=P y_C P^{-1} r^{(1-k)/2}.
 \end{aligned}}
\end{equation}
In the free product of the $P_I$ impose just
\begin{equation}\label{eq:mainpres}
 \copyeq{r = v v^g, mu_C = r, mu_X = s_0 for all X, mu_E = s_0, mu_(D_i) = r^(q_(i2) e_(i-1)^(-1)) for 1 <= i <= m.}
 {\boxed{\begin{gathered}
  r=v v^g,\qquad \mu_C=r,\qquad
  \mu_X=s_0\ (\text{all }X),\qquad \mu_E=s_0,\\
  \mu_{D_i}=r^{q_{i2}e_{i-1}^{-1}}\quad(1\le i\le m).
 \end{gathered}}}
\end{equation}
Call the result $\Pi(B)$. Replacing $P_V$ by $\mathcopy{\langle v\mid v^2=1\rangle}$
defines $H(B)$. Often we suppress $B$. Only $v$ from the last block
occurs in \eqref{eq:mainpres}. The word $q_{i1}$ occurs in $P$ while
$q_{i2}$ enters the prescription of a meridian.

\subsection{Consequences of the first relation}

\begin{proposition}\label{prop:enforce}
Relations \eqref{eq:four} hold in $H(B)$ and under the natural
map $H(B)\to\Pi(B)$.
In fact $[\Gamma_{J_i}^e,\Gamma_{J_j}]=1$ for $i<j$.
\end{proposition}

\begin{proof}
We work with the presentation of $H(B)$. The natural map exists
because $x_V^2=1$ in $P_V$. We have not yet shown that $v$ survives
in either presentation.

The element $s_0$ commutes with all the $x_X$ and $z$. The element
$\sigma$ shifts each block other than $V$ by two. For the $D_i$ this
follows inductively by squaring the prescribed meridian, since all
earlier $x$ letters commute with $\sigma$. Thus for each $\mathcopy{I\ne V}$ a
power $\sigma_I$ of $\sigma$ shifts $\Gamma_I$ by one and fixes every
other $\mathcopy{\Gamma_{I'}}$ with $\mathcopy{I'\ne V,I}$. These powers commute with all
$q_{il}$ and $e_i$.

\smallskip\noindent
\emph{Recovering the shift at $C$.}
We claim $\lambda^P=x_C$. Since $v^g=vr$ and $r^v=r^{-1}$,
conjugating $v^g=vr$ by $r^{(k-1)/2}$ gives
$v^{P y_C P^{-1}}=v\lambda$. Write $\iota=v^P$, $\xi=\lambda^P$.
Thus $\iota^{y_C}=\iota\xi$, or $u_0^\iota=u_0\xi^{-1}$ in the
notation for $C$. The power $\sigma_C$ commutes with $P$, so $\iota$
inverts it and $\xi$ commutes with it. Shifting gives
$u_j^\iota=u_{-j}\xi^{-1}$. Conjugating $u_0=u_1u_2^{-1}$ by
$\iota$ gives
\[
 u_0\xi^{-1}=u_{-1}u_{-2}^{-1},\qquad
 \xi=u_{-2}u_{-1}^{-1}u_0=u_{-3}u_0=x_C .
\]
In particular $\lambda^P$ commutes with $\sigma$.

\smallskip\noindent
\emph{Reading the list in forward order.}
At step $i$ the induction assertions are that $e_{i-1}$ centralizes
$h_1,\ldots,h_{i-1}$ and that the remaining word is $T_i^*W$ with
$\lambda^{T_i^*W}=\lambda^P$. The element $\sigma_{D_i}$ commutes
with $Q_i,W,\lambda,\lambda^P$. The occurrence of $\eta_i$ in later
words causes no difficulty, since $y_{D_i}$ no longer occurs there.
Thus $\sigma_{D_i}$ commutes with
\[
 f=\lambda^{Q_i},\qquad
 f^{y_{D_i}}=(\lambda^P)^{W^{-1}Q_i}.
\]
Lemma~\ref{lem:shift}(i) shows that $f$ centralizes $\Gamma_{D_i}$,
so $\lambda^{T_i^*}=\lambda$.

Now $f^2=(\sigma^k)^Y$, and $\sigma^k$ centralizes $\Gamma_{D_i}$
by \eqref{eq:crt}. Apply Lemma~\ref{lem:shift}(ii) to the $J$ blocks
with simultaneous step $2k$. We find that $\Gamma_{D_i}$ commutes
with every $\Gamma_{J_j}$, so we may remove $Y$ in the expression
for $f$ while retaining centralization. In particular $\eta_i$
commutes with $\lambda^{q_{i1}e_{i-1}^{-1}}$. It commutes also with
$\sigma=(r^{q_{i1}e_{i-1}^{-1}})^2$, so oddness of $k$ allows us to
replace $\lambda$ by $r$. The second conjugate, using $q_{i2}$, is
the meridian at $D_i$ and commutes with $\eta_i$ as well. Since $s_0$
commutes with the $q$ words,
\[
 (r^{q_{i1}})^{-1}r^{q_{i2}}=z^{q_{i1}}z^{q_{i2}}=h_i .
\]
Consequently $[\eta_i,h_i^{e_{i-1}^{-1}}]=1$. Moreover $\eta_i$
commutes with \emph{all} entries of $\cR$. Hence
$e_i=(\eta_i^{e_{i-1}})^{-1}\eta_i$ centralizes $h_i$ and continues
to centralize each earlier entry already centralized by $e_{i-1}$.
Proceeding through all the $T_i^*$ gives $[e,h_i]=1$ for every $i$
and $\lambda^{U_b\cdots U_2}=\lambda^P$.

\smallskip\noindent
\emph{Reading the families in reverse order.}
If $U_jW$ remains, $\sigma_{J_j}$ commutes with $W$ and $B_j$.
Take $\tau=\lambda^{2n_{J_j}}=\sigma^{k n_{J_j}}$. This centralizes
$\Gamma_{J_j}$, and $\tau^{U_jW}$ is a power of $x_C$. It follows that
\[
 \tau^{U_j}=(\tau^{B_j})^{y_{J_j}B_j^{-1}}
\]
commutes with $\sigma_{J_j}$. Both $\tau^{B_j}$ and its $y_{J_j}$
conjugate commute with $\sigma_{J_j}$. By the first shift calculation
$\tau^{B_j}$ centralizes $\Gamma_{J_j}$. On each earlier
$\Gamma_{J_i}^e$, the step of $\tau$ is $2kn_{J_j}$, coprime to
$n_{J_i}$, since $e$ commutes with $\sigma$. By the second calculation
$\mathcopy{\langle\tau,\tau^{B_j}\rangle}$ contains all these earlier conjugated
groups. This proves the asserted commutations and gives $U_j=1$,
so the induction continues. In particular \eqref{eq:four} holds.
\end{proof}

\section{An embedding preserving lengths and finite images}\label{sec:witness}

Say that $B\le G$ has the \emph{congruence extension property} if
$\mathcopy{\nc{N}_G\cap B=N}$ for every $N\lhd B$. In word metrics, the bar on
a generating list denotes its image in the quotient. We will prove
the following more precise assertion.

\begin{theorem}\label{thm:block}
In $\copyeq{H = H(B)}{H=H(B)}$ the element $v$ has order two and the map $j$ of
\eqref{eq:twolifts} embeds $B$, with $\copyeq{j(B) intersect <v> = 1}{j(B)\cap\langle v\rangle=1}$.
Consequently
\begin{equation}\label{eq:split}
 \copyeq{Pi = H *_(<v>) P_V, <j(B),mu_V> = j(B) * <mu_V>.}
 {\Pi=H*_{\langle v\rangle}P_V,\qquad
 \langle j(B),\mu_V\rangle=j(B)*\langle\mu_V\rangle .}
\end{equation}
For $\copyeq{G = H, Pi}{G=H,\Pi}$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is one finite generating list $\cS$ containing $j(S)$
such that, for all $N\lhd B$ and all $\copyeq{b in B}{b\in B}$,
\begin{equation}\label{eq:isometry}
 \copyeq{|j(b) mod normal_G(j(N))|_(image of S_G) = |bN|_(image of S)}
 {\big|j(b)\bmod\nc{j(N)}_G\big|_{\overline{\cS}}=|bN|_{\bar S}} .
\end{equation}
In particular the embedding has the congruence extension property.
\item For each homomorphism $\copyeq{phi: B -> F}{\varphi:B\to F}$ to a finite group
there are a finite group $R$, an embedding $\copyeq{iota: F -> R}{\iota:F\to R}$, and a
homomorphism $\copyeq{psi: G -> R}{\psi:G\to R}$ with $\copyeq{psi j = iota phi}{\psi j=\iota\varphi}$. One may require
$\psi(v)$ and $\iota(F)$ to generate the direct product $C_2\times F$.
In particular $\copyeq{completion(B) -> completion(G)}{\widehat B\to\widehat G}$ is injective on profinite
completions.
\end{enumerate}
Both $H$ and $\Pi$ and words for $j(S)$ can be constructed from the
presentation of $B$.
\end{theorem}

\subsection{Two elementary extension rules}\label{sec:length}

A pseudolength is a symmetric subadditive function to the nonnegative
integers vanishing at the identity. We do not require conjugacy
invariance. If two such functions agree on a common subgroup, they
extend over the amalgam by minimizing sums of syllable costs. Indeed
a word representing an element of either factor reduces to that
factor without increasing cost, by multiplying consecutive syllables
or moving a syllable in the edge group across the edge. Similarly, an
HNN extension by a length-preserving isomorphism extends the base
pseudolength, with any nonnegative costs on the stable letters.
Britton reductions do not increase cost. We also use the sum or
maximum on semidirect products when the action preserves the length
on the normal factor.

For finite images, two finite groups amalgamated over a common
subgroup have a finite image faithful on both factors. Take enough
copies of the regular actions to reach a common size and match the
free orbits of the subgroup. Likewise any given isomorphism between
two subgroups of a finite group can be implemented by a permutation
of its regular set, matching the two actions. Several stable letters
can be chosen independently. No assertion about intersections beyond
the common subgroup is used in this finite construction.

\subsection{The representation at a distinguished point}

For the length assertion start with $\bar B=B/N$, equipped with its
word length. Carry out the four mitoses on $\bar B$ using maximum
length on each direct product and cost one on the stable letters.
The first factor and the diagonal are isometric. All the specified
generators still cost at most one. Invert each cyclic subgroup used
in constructing $Q$ as before. Inversion on a cyclic group preserves
any symmetric length, so use maximum length with the discrete
length on its $C_2$. Thus all new involutions have length one, even
when two coincide. Denote the result by $Q_*$, with the evident map
$Q\to Q_*$. We have an isometric copy of $\bar B$ in $Q_*$.

For (ii) instead start with $F$ and the images of the generators
of $B$. At each mitosis embed the direct square of the current finite group
in a permutation group and implement the two associated maps there.
At each inversion use the finite amalgamation rule, including the
case of the trivial cyclic subgroup. This gives a finite $Q_*$ containing
$F$, a map from $Q$ extending $\varphi$ up to the inclusion of $F$,
and nontrivial images of all $t_i$.

In both cases start with $\mathcopy{Q_*\times\langle z\mid z^2=1\rangle}$,
and attach $\Gamma_Z=Q_8$ along its central involution $z$. For an
$X$ block with letter $x_{\alpha i}$, use a finite image $F_X$
of $\Gamma_X$ given by Lemma~\ref{lem:period}, with $x_X$ of
order $n_X$. In $C_2^{F_X}\rtimes F_X$ with the right regular action,
identify the single-coordinate involutions at $1,x_X$ with
$z,\bar t_i z$, respectively. The edge group is $C_2^2$ on both
sides. Use a separate amalgam for every block. It follows that
\begin{equation}\label{eq:value}
 \copyeq{z^(x_(alpha i)) z = bar(t_i), h_i = 1, w_i := z^(q_(i1)) = z^(q_(i2)).}
 {z^{x_{\alpha i}}z=\bar t_i,\qquad
 h_i=1,\qquad w_i:=z^{q_{i1}}=z^{q_{i2}} .}
\end{equation}
In particular the relations enforced by the list hold in this image.
The simultaneous shift $\delta$ on the $J$ blocks fixes $Q_*$ and
$z$ pointwise. On a wreath factor use the shift on $F_X$ and the
same permutation of its coordinates. This fixes both attaching
points and hence gives an automorphism of the amalgam.

In the length construction take maximum with the discrete length on
$\mathcopy{\langle z\rangle}$, use discrete length on $Q_8$, and charge one for a
nonzero function in each wreath factor and zero for a pure translation.
Each nonidentity element of an attaching $C_2^2$ costs one on both
sides. These lengths extend and are invariant under $\delta$.
For the finite construction take a finite image faithful on each
factor by the preceding rule and use the product of the maps obtained
by precomposing with every power of $\delta$. This makes the kernel
invariant under $\delta$, whose order divides $\prod_j n_{J_j}$.
Call the resulting group in either case $L_0$. The element $w_i$ is
fixed by $\delta$ and has order two. In the length construction it
costs one, since it is $z$ or $\bar t_j z$.

\subsection{Moving the attaching point}

Use finite images of $\Gamma_E,\Gamma_{D_i}$ with their shifts and
$x_I$ of order $n_I$, again by Lemma~\ref{lem:period}. We write the
same symbols for these images. On a finite set $\Omega$ we construct
a permutation $\tau$, a function $b:\Omega\to L_0$, and pure permutation
actions of these groups. We work in
\[
\mathcopy{ G_1=L_0^\Omega\rtimes\big(\Sym(\Omega)\times C_l(\Delta)\big),
 \qquad l=2\prod_{I\ne V}n_I.}
\]
Here $\Delta$ induces $\delta$ at all coordinates. A permutation
$\pi$ moves a value at $\omega$ to $\omega\pi$ by conjugation.
Denote by $a[o]$ the function with sole possible nonidentity value
$a$ at $o$. Use the $J$ blocks at the single coordinate $o$, and put
\begin{equation}\label{eq:move}
 \copyeq{s_0 = Delta tau b, r = s_0 z[o].}
 {s_0=\Delta\tau b,\qquad r=s_0 z[o].}
\end{equation}

Start with the right regular set of $\Gamma_E$, identity $o$, let
$\tau$ act by the shift and take $b=1$ there. The point
$p_1=o e_0^{-1}$ is distinct from $o$ and fixed by $\tau$.
Suppose $\mathcopy{p_i=o e_{i-1}^{-1}\ne o}$ is fixed by $\tau$. Attach the
right regular set of $\Gamma_{D_i}$ by identifying its identity alone
with $p_i$. Old pure permutations fix the new points, and the new
regular action is trivial outside the attached set. Extend $\tau$ by
the shift on that set. Put $b=w_i$ on the \emph{new} points, leaving
the old value at $p_i$ unchanged.

The permutation $\eta_i$ fixes $o$ and sends $p_i$ to a fresh
point, which is fixed by $e_{i-1}$. In particular
\[
 o e_i^{-1}
 =o\eta_i^{-1} e_{i-1}^{-1}\eta_i e_{i-1}
 =p_i\eta_i e_{i-1}=p_i\eta_i .
\]
This is a new point fixed by $\tau$. The induction therefore ends
with $\mathcopy{oe^{-1}\ne o}$. The old value $\beta_i=b(p_i)$ need not equal $w_i$.
Overwriting $\beta_i$ could destroy an older meridian relation.
We next check why no such change is required.

We check the meridians. Since $o\tau=o$ and $b(o)=1$, $s_0$ shifts
the $X$ groups and commutes with the $q$ words at $o$. Also $r$
shifts $\Gamma_Z$, since $z$ is central there. The function $b$ is
constant on the original regular set, so $s_0$ shifts $\Gamma_E$.
For the $i$th new group we have
\[
 \mu_{D_i}=(s_0 w_i[o])^{e_{i-1}^{-1}} .
\]
On the attached set its permutation part acts by the shift. Indeed
$e_{i-1}$ sends $p_i$ to $o$ and fixes the new points, and $\tau$
fixes both $p_i$ and $o$. The function part is constant there,
including at $p_i$, to which the value $b(o)w_i=w_i$ is transported.
Thus conjugation gives exactly the required shift of the regular
action. The value at the attaching point is why a new point was
needed at each step.

Every $U_j$ is now trivial, since conjugation by $e$ moves the support
of the $J$ groups away from $o$. Each $\Gamma_{D_i}$ fixes $o$ and
commutes with $Y$. By \eqref{eq:value},
$\lambda^{Q_i}=(\mu_{D_i}^{\,k})^Y$ centralizes $\Gamma_{D_i}$.
Therefore $P$ centralizes $\lambda$. This conclusion uses only the relations
already verified in the permutation group. In particular it does not
use the relation $r=vv^g$ that is still to be realized.
The factors $\Delta,\tau,b,z[o]$
in $r$ commute pairwise, since the values of $b$ are fixed by $\delta$
and constant on $\tau$ orbits. Hence $r^l=1$. The projection
$\copyeq{epsilon: G_1 -> Z/l}{\varepsilon:G_1\to\Z/l}$ recording the exponent of $\Delta$ gives
\[
\mathcopy{ |r|_{\rm ord}=l,\qquad \varepsilon(r)=1,\qquad
 \varepsilon(P)=0,\qquad
 \langle r,P,Q_*[o]\rangle\le C_{G_1}(\lambda)=:\Lambda ,}
\]
and in fact $r$ centralizes $Q_*[o]$.

\subsection{Closing the first relation}

The order $h=l/\gcd(l,k)$ of $\lambda$ is divisible by $n_C$.
Choose the finite image $D_*$ of $\Gamma_C$ from
Lemma~\ref{lem:period} with $x_C$ of order $h$. Form
\begin{equation}\label{eq:centralquot}
 \copyeq{Lambda_+ = (D_* semidirect Lambda)/<x_C^(-1) lambda>, f in Lambda acts by delta^(epsilon(f)) on D_*.}
 {\Lambda_+=(D_*\rtimes\Lambda)/\langle x_C^{-1}\lambda\rangle ,
 \qquad f\in\Lambda\ \text{acts by }\delta^{\varepsilon(f)}
                 \text{ on }D_* .}
\end{equation}
Both $x_C$ and $\lambda$ commute with $\Lambda$ and shift $D_*$ by
six steps. The indicated subgroup is central. Since the orders are
equal it meets each factor trivially. In $G_2=G_1*_\Lambda\Lambda_+$
we have $\mu_C=r$ acting as required and $P$ centralizing $D_*$.
In particular $g=y_Cr^{(1-k)/2}$. The subgroup generated by
$D_*,r,Q_*[o]$ is
\[
\mathcopy{ L_C\times Q_*[o],\qquad
 L_C=(D_*\rtimes\langle r\rangle)/\langle x_C^{-1}r^k\rangle .}
\]
Indeed, before the central quotient, $\mathcopy{\langle r\rangle}$ meets
$Q_*[o]$ trivially by $\copyeq{epsilon}{\varepsilon}$, and $Q_*[o]$ fixes $D_*$ pointwise.
The entire subgroup being divided out lies in the first factor.

Extend this direct product by an involution $v$ acting by $\theta$ on
$D_*$, inverting $r$, and fixing $Q_*[o]$ pointwise. Equation
\eqref{eq:theta} shows that this action descends to the quotient.
Amalgamate the extension with $G_2$ over the direct product. Then
\[
 v^{y_C}=v\theta(y_C)^{-1}y_C=v x_C=v r^k,
 \qquad v^g=v r.
\]
This proves $r=vv^g$. All relations of $H$ have been checked. By
Propositions~\ref{prop:four} and~\ref{prop:enforce}, $j$ is a homomorphism
and its image in this representation is the prescribed map of $B$
into $Q_*[o]$. Taking $N=1$ proves injectivity and disjointness
from $\mathcopy{\langle v\rangle}$. The presentation now gives
\eqref{eq:split}, since $\mathcopy{\langle\mu_V\rangle}$ meets the edge group
trivially. For finite images, at each of the last two amalgamations
take a finite image faithful on both factors, retaining the direct
product inside the second factor. One more such amalgamation with
$Q_8\rtimes C_3$, the quotient of $P_V$ by $\mu_V^3$, gives (ii) for
$\Pi$ as well. A nonidentity coordinate of any element of
$\widehat B$ survives by (ii), proving the assertion on completions.

\subsection{The metric verification}

In the representation for $B/N$ use maximum coordinate length on
$L_0^\Omega$ and zero cost on both acting factors. This is invariant
under permutations and the shift. If $\ell_1$ is the resulting
pseudolength, then for $q\in Q_*$,
\begin{equation}\label{eq:parity}
 \copyeq{ell_1(r^i q[o]) = max(ell_(Q_*)(q), i mod 2).}
 {\ell_1(r^i q[o])=\max\{\ell_{Q_*}(q),\,i\bmod 2\}.}
\end{equation}
Indeed the function part of $r^2$ is trivial. For odd $i$ the value
at $o$ is $zq$, and all other values cost at most one.
Give $D_*$ discrete length. On $D_*\rtimes\Lambda$ use the sum
and take the minimum over representatives in \eqref{eq:centralquot}.
This does not shorten any $f\in\Lambda$, since
\[
 \ell_{D_*}(x_C^{-a})+\ell_1(f\lambda^a)\ \ge\ \ell_1(f).
\]
If $\mathcopy{h\nmid a}$ the first term is one, and otherwise $\lambda^a=1$.
Consequently the lengths extend to $G_2$. On the direct product
$L_C\times Q_*[o]$ the length of $u r^i q[o]$ is
\[
\mathcopy{ \min_{a\in\Z}\left(
 {\bf1}_{u x_C^{-a}\ne1}+\max\{\ell_{Q_*}(q),(i+ka)\bmod 2\}\right).}
\]
It is invariant under the prescribed involution, by replacing $a$
with $-a$. Use maximum with the discrete length on $\mathcopy{\langle v\rangle}$,
then the amalgam rule, and finally discrete length on $P_V$ to
extend over the last edge. These lengths never shorten $B/N$.

For $H$ use as $\cS$ all $u_i$ in the blocks other than $V$, together
with $v,r,j(S)$. All meridians in $H$ are words in this list, and each
listed element maps to cost at most one. For $\Pi$ add the generators
of $P_V$. Since the representation kills $j(N)$ it gives the lower
bound in \eqref{eq:isometry}. The upper bound follows from
$j(S)\subseteq\cS$. This finishes the proof of Theorem~\ref{thm:block}.

\begin{remark}\label{rem:charges}
The cost zero assigned to some nonidentity elements is used only to
prove a lower bound. Equality \eqref{eq:isometry} concerns ordinary
word metrics, and the same choice of generators works even for
noncomputable normal subgroups.
\end{remark}

\begin{lemma}[Control at the attaching subgroup]\label{lem:edgecontrol}
Let $B\to D$ be onto and give $D$ any length at most one
on the images of $S$. There is a homomorphism of $H(B)$ to a
group with a pseudolength, costing at most one on $\cS$, in which
$j$ induces the given map to $D$ and the subgroup generated by
$v$ and $D$ is
\begin{equation}\label{eq:edgecost}
 \copyeq{C_2(v) x D, length(v^a x) = max(a mod 2, length_D(x)).}
 {C_2(v)\times D,\qquad
  \ell(v^a x)=\max\{a\bmod 2,\ell_D(x)\}.}
\end{equation}
\end{lemma}
\begin{proof}
Start the construction with this length on $\bar B=D$.
The only bound used on the input is the generator bound. In
particular inversion on each cyclic subgroup is still isometric
and each attaching involution in \eqref{eq:value} still costs one.
At the last extension by $v$, the copy of $D$ lies in $Q_*[o]$
and is fixed pointwise. The maximum used at this extension gives
\eqref{eq:edgecost}.
\end{proof}
The usefulness of the lemma is that restricting a word metric to a
subgroup need not give the intrinsic word metric of that subgroup.

\subsection{Size of the presentation}\label{sec:size}

Let $N$ be one plus the number of generators, number of relators and
total relator length in the given finite presentation. One can
output a presentation of $\Pi(B)$ with relators of length at most
three, using $O(N^3\log(2N))$ letters and relators in total, in
polynomial bit time. Moreover every input generator has an image
word of unreduced length $2880$ in the two-meridian alphabets
of the blocks.

Indeed eliminate the second copy at each mitosis, using the rules
$[p_i,p_j^s]=1$, $[p_i,d]=p_i^s$ on the current generators.
The relators in the second copy follow by conjugation. This uses
only two extra generators per stage, and after four stages the
total relator length and count are $O(N^2)$. The involution
substitution doubles the generator count. The list \eqref{eq:list}
has $O(N^3)$ entries. Reuse substituted relator words, prefix
products and the successive $e_i$. The primes have size
$O(N^3\log(2N))$ by the prime number theorem, and a solution $k$
of \eqref{eq:crt} needs at most that many bits. Use repeated
squaring for powers, the two-generator presentation \eqref{eq:braid}
for each block, and one defining relator per binary multiplication.
These are Tietze extensions. Counting generators and relators gives
the stated bound, with logarithmically many bits per index. Each
$x$ and $z$ has a ten-letter spelling, each $a_{\alpha i}$ uses
four such words and each $p_i$ two of these. Each lift
in \eqref{eq:twolifts} multiplies the unreduced length by six.
Thus the length is $10\cdot4\cdot2\cdot6^2$. The short
presentation is for recording the group. The metric in
\eqref{eq:isometry} uses the original listed generators, and the
size estimate does not bound the cost of triangulating expanded
surgery curves.

\section{Surgery in the standard four-sphere}\label{sec:surgery}

By a $2$-knot we mean a smoothly embedded $\copyeq{S^2}{S^2}$ in the standard $\copyeq{S^4}{S^4}$.
Its group is the fundamental group of its exterior. We call a
meridian \emph{marked} when we specify a based representative and an
orientation. The arguments also apply to the corresponding locally
flat PL pairs.

\subsection{Cancelling the summands}

Replace $S^2\times D^2$ around each twist spin by $D^3\times S^1$
to obtain a closed manifold $M_I$. The boundary induces an
isomorphism on fundamental groups on the added side, so
$\pi_1 M_I=P_I$, and the core represents $\mu_I$. Surgery on the
core with either framing gives the standard $\copyeq{S^4}{S^4}$. One choice
reverses the operation. The other gives the Gluck twist
\cite{Gluck}, standard by Naylor and Schwartz \cite{NS}, since a
trefoil has unknotting number one. The analogous statement for the
generator of $S^1\times S^3$ follows directly by writing the two
hemispheres of $S^3$ as balls. A change of framing extends over the
complementary $S^1\times D^3$ by rotating each ball.

Here are details of how we use cancellation, following the
circle-surgery method of \cite[Section 7]{Claude}. In an oriented
four-manifold, a finite list of free homotopy classes is represented
by disjoint framed circles. The normal bundles are trivial and each
has two orientation-preserving framing classes. Any two realizations
of the underlying circles are ambient isotopic. In a homotopy in
general position a same-time coincidence has three parameters and
codimension four, and a zero tangent along a circle is avoided as well.
Isotopy extension applies \cite{Hirsch}. Removing the circles does not affect
$\pi_1$, by transversality for loops and homotopy disks. Surgery adds
the indicated relators. Thus when the class in a connected sum has
become a meridian in a single surviving summand, its surgery removes
that summand. The remaining free homotopy classes are read in the free
product with this factor deleted. This last statement follows also
by placing the circle in that summand and applying van Kampen before
and after surgery. The other circles move along with the isotopy.
This uses actual cancellation of summands and requires no smooth
four-dimensional Poincar\'e assertion.

\begin{proposition}\label{prop:realize}
There is a $2$-knot with group $\Pi(B)$, meridian $\mu=\mu_V$ and
standard Gluck twist. Several groups $H(B_i)$ can be attached along
the same $\mathcopy{\langle v\rangle}$ to one $P_V$, with the same conclusions.
\end{proposition}

\begin{proof}
Take the connected sum of all the $M_I$. For each equality in
\eqref{eq:mainpres} use one circle spelling the inverse of the left
side times the right side. Take a final circle spelling $\mu_V$.
Before surgery on the last circle, the group is $\Pi(B)$. To
identify the result of all surgeries perform them in a different
order. First surger $\mu_V$, removing $M_V$. Then $v=1$ and the
first relation in \eqref{eq:mainpres} gives the circle $r^{-1}$,
which removes $M_Z$. Now $r=z=s_0=1$, so every remaining circle
is an inverse meridian, regardless of its conjugating words.
All summands disappear. The same order works for several lists
with a single shared $V$.

Return to the original order. The belt sphere of the last surgery
has exterior the complement of an open tube of the last circle in the
penultimate manifold. Its group is therefore $\Pi(B)$ with meridian
$\mu_V$. The cancellation worked for both choices of the last framing.
\end{proof}

\begin{corollary}\label{cor:rank}
The group $\Pi(B)$ can be generated by four elements or by eight
conjugates of a meridian. The respective bounds for the knot
in Theorem~\ref{thm:main} can be taken to be five and sixteen
using one list of blocks. With the additional attachment of
Section~\ref{sec:independent} one can take seven and twenty-eight.
\end{corollary}

\begin{proof}
Let $\cY$ be an ordered product of all $y_I$ for $\mathcopy{I\ne V}$.
Lemma~\ref{lem:shift}(ii) applied to $\sigma,\sigma^{\cY}$ recovers
all $\Gamma_I$ for $\mathcopy{I\ne V}$. Hence $\mu_V,y_V,r,\cY$ suffice.
Moreover $\mu_V,\mu_V^{y_V}$ generate $P_V$ by the same calculation.
Conjugate these two meridians by $1,g,\cY,g\cY$. This gives
$v,v^g,v^{\cY},v^{g\cY}$ and therefore $r,r^{\cY}$. Apply the shift
calculation again. The last assertion follows from the next construction,
where $\mu=(t^u)^{-1}t$ and one of the eight meridians is $\mu$ itself.
For two lists, share the two generators of $P_V$ and repeat
the argument separately. This gives six generators or fourteen
meridians before changing the meridian. Afterwards one adds $t$
or doubles the number of meridians.
\end{proof}

\subsection{A change of meridian}\label{sec:meridian}

Write $\Pi$ for the group just constructed, $M$ for the penultimate
manifold and $\mu$ for its distinguished circle. In particular
$\mathcopy{\nc{\mu}_\Pi=\Pi}$. The same argument below applies to any such
pair for which both surgeries give $\copyeq{S^4}{S^4}$. For a word $u$ in $\Pi$
take two disjoint circles in $M\#(S^1\times S^3)$ spelling
\begin{equation}\label{eq:surgwords}
 \copyeq{mu^(-1)[u,t], t,}
 {\mu^{-1}[u,t],\qquad t ,}
\end{equation}
where $t$ generates the new factor. Surgery on $t$ first leaves
$\mu^{-1}$, so the outcome is standard. The belt sphere $K(u)$
of the $t$ surgery, taken last, has meridian $t$ and group
\begin{equation}\label{eq:K}
 \copyeq{G(u) = <Pi,t | t^(-1) u t = u mu>}
 {G(u)=\langle\Pi,t\mid u^t=u\mu\rangle}.
\end{equation}
If $u=1$, doing the first surgery first leaves $S^1\times S^3$ with
its generator. The resulting sphere is unknotted for either framing,
as seen from the complementary product above. If $u,u\mu$ freely
generate, then \eqref{eq:K} is an HNN extension containing $\Pi$.
The use of a commutator in a final surgery has antecedents in
\cite[Theorem 7.1]{GGS} and \cite[Section 7]{Claude}. We need the
following control after imposing the additional power relation.

For any knot $K$ with group $G$ and meridian $t$ put
\begin{equation}\label{eq:orbi}
 \copyeq{O_d = G / normal_G(t^d), N_d = ker(O_d -> C_d), N_infty = G', O_infty = G.}
 {O_d=G/\nc{t^d}_G,\qquad
 N_d=\ker(O_d\longrightarrow C_d),\qquad
 N_\infty=G',\quad O_\infty=G .}
\end{equation}
Here and below finite indices $d$ for cyclic branched covers range
over $d\ge2$ unless specified. The arrow sends the meridian to the
standard generator. The cyclic branched cover $\copyeq{X_d(K)}{X_d(K)}$ has fundamental
group $N_d$. Indeed the exterior cover corresponds to the kernel of
$G\to C_d$, and filling the connected lifted boundary kills $t^d$.
Its normal closure in that kernel is already normal in $G$ since
$t$ commutes with $t^d$. For $d=\infty$ we refer to the infinite
cyclic cover of the exterior.

\begin{lemma}\label{lem:freepair}
Suppose that $u,u\mu$ freely generate in $\Pi$. Put
$I_d=\Z/d$ for finite $d$ and $I_\infty=\Z$. For every
$d\in\{2,3,\ldots,\infty\}$ we have
\begin{equation}\label{eq:cyclicamalgam}
 \copyeq{O_d = Pi *_(u=b_0, u mu=b_1) (F(b_i | i in I_d) semidirect C_d(t)), b_i^t = b_(i+1).}
 {O_d=\Pi*_{\,u=b_0,\ u\mu=b_1}
   \big(F(b_i\mid i\in I_d)\rtimes C_d(t)\big),
 \qquad b_i^t=b_{i+1}.}
\end{equation}
Hence $\Pi\le N_d$ compatibly under reduction of the degree.
For finite or infinite $d$, $N_d$ is generated by $\Pi^{t^i}$ with
$i\in\Z/d$ or $i\in\Z$, respectively. In any nontrivial quotient of
$N_d$ some $u^{t^i}$ survives. If $\mathcopy{u\in\Pi'}$ then $N_d$ is perfect
and $X_d(K(u))$ is an integral homology four-sphere for each finite $d$.
\end{lemma}

\begin{proof}
Eliminate the $b_i$ by $b_i=u^{t^i}$. The remaining relations give
\eqref{eq:K}, with the extra relation $t^d=1$ only in finite degree. The two specified elements are a free basis
of the edge group on both sides, also at $d=2$, so both factors
inject. Since $[u,t]=\mu$ and $\mu$ normally generates $\Pi$,
the abelianization of $G(u)$ is generated freely by $t$. Its reduction to
$C_d$ kills $\Pi$, and for $d\mid e$ the reduction
$O_e\to O_d$ fixes $\Pi$ pointwise. Moving powers of $t$ to the end
of a word gives the generators. In these generators
\begin{equation}\label{eq:diff}
 \copyeq{mu^(t^i) = (u^(t^i))^(-1) u^(t^(i+1)).}
 {\mu^{t^i}=(u^{t^i})^{-1}u^{t^{i+1}}.}
\end{equation}
If every $u^{t^i}$ dies, all the meridians of the copies of $\Pi$
die, hence the quotient is trivial. This works for a quotient of
$N_d$ without assuming its kernel invariant under $t$. It applies
to abelianization if $\mathcopy{u\in\Pi'}$. Finally
$\chi(X_d)=2d-2(d-1)=2$. Duality and the integral universal
coefficient theorem give $H_3=0$ and torsion-free $H_2$ of rank zero
when $H_1=0$.
\end{proof}

\subsection{Exactly which consecutive subgroups survive?}\label{sec:intervals}
Write $\Pi_i=\Pi^{t^i}$, $u_i^*=u^{t^i}$ and
$\mu_i^*=\mu^{t^i}$. The following argument uses only the free
pair in Lemma~\ref{lem:freepair}. In particular it needs no
hypothesis on the finite quotients of $\Pi$.
\begin{proposition}[Reduction of an interval]\label{prop:interval}
In $N_\infty$ let $P_{a,h}$ be generated by $\Pi_i$ for
$a\le i<a+h$, where $h\ge1$. For each finite $d\ge2$ the
restriction of $N_\infty\to N_d$ to $P_{a,h}$ is injective
if and only if $h<d$. At $h=d$ it is surjective and its kernel
is the normal closure in $P_{a,d}$ of the single nonidentity element
$(u_a^*)^{-1}u_{a+d}^*$.
\end{proposition}
\begin{proof}
There is a convenient tree of groups for $N_d$, also for
$d=\infty$. The central vertex carries
$F_d=F(b_i\mid i\in I_d)$. At each $i$ attach $\Pi_i$ by
identifying its free pair as follows:
\begin{equation}\label{eq:star}
 \copyeq{u_i* = b_i, u_i* mu_i* = b_(i+1) for i in I_d.}
 {u_i^*=b_i,\qquad u_i^*\mu_i^*=b_{i+1}\qquad(i\in I_d).}
\end{equation}
To check the presentation, form the indicated iterated amalgam.
The simultaneous index shift is an automorphism, of period
dividing $d$ in finite degree. In its semidirect product with
$C_d(t)$, eliminate all copies other than $\Pi_0$ using the
shift. This gives exactly \eqref{eq:cyclicamalgam}, including the
map to $C_d$. Thus the iterated amalgam itself is the kernel.
In infinite degree use the union over finite sets of attachments.

For $P_{a,h}$ start with the free group on $b_a,\ldots,b_{a+h}$
and attach only the $h$ indicated leaves. This is an embedded
subgroup of the full amalgam. Indeed one can first enlarge the
central group by a free factor and then attach all remaining
leaves, with injectivity at every step by normal form. All
$h+1$ central generators occur in the chosen leaves, so this
is precisely $P_{a,h}$.

If $h<d$ the $h+1$ central indices are still distinct after
reduction. The same enlargement argument gives injectivity in
$N_d$. With $h=d$ all leaves occur and imposing $b_{a+d}=b_a$
gives exactly the finite presentation by vertex groups and
\eqref{eq:star}. The two generators are distinct in the original
free group, and $b_{a+d}=u_{a+d}^*$ already lies in the last
chosen leaf. This proves the kernel assertion. A longer interval
contains one of length $d$.
\end{proof}
In particular, any finitely generated subgroup of $N_\infty$
lies in one such interval and survives in all sufficiently high
degrees. In degree two the central group equals each incident
edge group. Thus $N_2$ is the amalgam of two copies of $\Pi$
identifying the free pairs in \emph{opposite} order.
\subsection{Effectivity of the surgery families}\label{sec:PL}

We specify how to interpret the algorithmic assertions below. We use
finite triangulations, with the branch set given as a subcomplex.
When the starting manifold, the generators and their representing
loops are fixed, a list of surgery words is effective input. Here is
the PL realization argument of \cite[Sections 7.2--7.3]{Claude}
in the form we need.

In subdivisions, enumerate disjoint PL embeddings of the required
copies of $S^1\times D^3$ and finite witnesses that their cores are
freely homotopic to the edge words. One may use rational barycentric
coordinates, since a finite geometric subdivision can be perturbed
to such coordinates preserving its incidences and orientations.
One may also use edge-path moves, allowing cyclic changes of basepoint.
This is a search for positive witnesses only. A simultaneous smooth
realization has a compatible triangulation, and the uniqueness of
smooth triangulations up to PL equivalence homotopic to the identity
gives existence of the witnesses \cite{Munkres}. In codimension three
the core links are ambient isotopic by PL general position and
isotopy extension. These tubes are regular neighborhoods, by collapse
onto the cores, so uniqueness of regular neighborhoods applies
\cite{RS}. The remaining freedom in a boundary gluing of
$S^1\times S^2$ consists, up to isotopy, of reflections of the two
factors and the framing twist \cite{Gluck}. The reflections extend
over $D^2\times S^2$ preserving the belt sphere. Thus when either
framing is allowed the search returns the required type of pair.
Glue the new pieces by subdivision. If an identification with a
subdivision of the standard $\copyeq{S^4}{S^4}$ is requested, enumerate common
subdivisions and isomorphisms. The cancellation proof ensures
termination. Finite covers with specified permutations are obtained
by lifting the cells of the exterior and filling the prescribed
cycles over the meridian.

\section{One sphere and all the covering groups}\label{sec:one}

\subsection{Groups used in the final relation}

By a recursively presented group we mean a group on an effective
finite or countable alphabet with computably enumerable relators.
The following standard reduction is useful for keeping track of
specific words. Given such a group $A$ with generators $p_i$, work in
$A*F(c,d)$ and put $s_i=c^{-i}dc^i$. The $s_i$ freely generate, by
free reduction. So do $s_i p_i$, by projection killing $A$. Adjoin
an HNN letter $f$ with $s_i^f=s_i p_i$ for all $i$. Now
$p_i=s_i^{-1}s_i^f$, so the group has a three-generator recursive
presentation. Higman's theorem \cite{Hig} embeds it in a finitely
presented group. For a fixed input the final three generator images
can be fixed once and for all, and the words for all $p_i$ are
computable. Applying this argument to the free product of all finite
presentations gives a finitely presented group $U$ containing every
recursively presented group. Conversely a subgroup specified by a
computable list of words in a finitely presented group has a recursive
presentation, by enumerating proofs of equality.

Choose a finitely presented group $W$ by applying this reduction
to the group with letters $z_i$ and relations $z_i=1$ for indices
of machines halting on empty input. This group on the $z_i$ is
free on the remaining letters. Thus $W$ has undecidable word
problem, and we have a computable substitution reducing the halting
set to its identity words. We use this stronger property in
Section~\ref{sec:cost}. Given a group $B_0$ with a finite
or effective countable list of generators and decidable word problem,
form
\begin{equation}\label{eq:guard}
 \copyeq{<B_0 * <s> * <b>, f_a (1 != a in B_0) | [a,s]^(f_a) = b>.}
 {\left\langle B_0*\langle s\rangle*\langle b\rangle,\ f_a\
 (1\ne a\in B_0)\ \middle|\ [a,s]^{f_a}=b\right\rangle .}
\end{equation}
We may use one letter for each nonidentity word. Both associated
elements have infinite order, so this is a multiple HNN extension.
It is recursively presented and hence embeds in a finitely presented
group $E$. In any image of $E$ in which $b$ survives, $B_0$ embeds.

Take $B_0$ to contain Thompson's group $V_{\rm Th}$, $F_2$ and any
prescribed finite list of finitely generated groups with decidable word
problem as free factors. This works since $V_{\rm Th}$ acts by finite
prefix replacements on the binary Cantor space \cite{BQ}. One can
enumerate the tables, refine partitions to multiply and test for the
identity. Permutations of cylinders at a common level include every
finite group. In particular $B_0$ contains elementary abelian groups
of arbitrarily high rank at every prime.

\subsection{Proof of the universal covering assertion}

Apply Theorem~\ref{thm:block} to
$B=W*E*U$, and identify $B$ with its image. Set
\begin{equation}\label{eq:wordw}
 \copyeq{u = [w,b] for w in W}
 {u=[w,b]\quad (w\in W)}
\end{equation}
and use \eqref{eq:K}. If $w=1$ the knot is trivial. Otherwise $u$ has
infinite order by free reduction. By \eqref{eq:split}, $u,\mu$ are a
free basis of their subgroup and so are $u,u\mu$. Thus $G$ and all
$N_d$, including $N_\infty$, contain the very same copy of $\Pi(B)$
in the sense of Lemma~\ref{lem:freepair}. In particular they all
contain $U$.

We spell out what happens to the different translates.
The edge subgroup in \eqref{eq:cyclicamalgam} on the $\Pi$ side
is $\langle u,\mu\rangle$. By \eqref{eq:split} it meets $B$
in $\langle u\rangle$, and this cyclic group lies in the free
factor $W*E$ of $B=(W*E)*U$. Hence it meets $U$ trivially.
On the other side $\langle t\rangle$ meets the edge group
trivially by the cyclic projection. Normal form therefore gives
$U*C_d(t)\le O_d$, including $d=\infty$.
In this free product, a reduced product of nonidentity elements
in successive distinct $U_i$ remains reduced after combining
adjacent powers of $t$. This proves \eqref{eq:orbitproduct}.
A reduction of degrees carries the word $t^{-i}a t^i$, $a\in U$,
to the same word with its index reduced. On the displayed free
products this imposes only the identifications of the factors
with equal residues, by the universal property. The assertion about finitely generated subgroups
in part (ii) follows from Proposition~\ref{prop:interval}.

Any nontrivial quotient of $N_d$ retains some $u^{t^i}$ and hence the
corresponding $b^{t^i}$. By \eqref{eq:guard} it contains a copy of
$B_0$. In particular there is no nontrivial finite quotient. There
is no nontrivial finite-dimensional linear image over any field,
either. Choose a prime $p$ different from the characteristic. Over
an algebraic closure the image of an elementary abelian $p$-group in
$\GL_n$ is simultaneously diagonalizable and thus has order at most
$p^n$. The asserted copies would violate this bound.

Applying this conclusion to $\mathcopy{G'=N_\infty}$ shows that every linear
representation of $G$ factors through $\Z$, and
$\widehat G=\widehat{\Z}$. By Lemma~\ref{lem:freepair}, the Alexander
module $\copyeq{G'/G''}{G'/G''}$ vanishes and the finite branched covers are integral
homology four-spheres. This proves Theorem~\ref{thm:main}. It also
gives an undecidable alternative between the unknot and this
simultaneous conclusion for a computable family of pairs, by
Section~\ref{sec:PL}. All these statements about the universal
knot follow by fixing any nonidentity $w$. The basic construction
uses neither a universal group with two relators nor a strengthened
embedding theorem.

\subsection{What must be in every nontrivial quotient?}

\begin{theorem}\label{thm:allquot}
For a finitely generated group $A$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A$ has decidable word problem.
\item In Theorem~\ref{thm:main} the knot can be chosen so that $A$
embeds in every nontrivial quotient of every $N_d$.
\item $A$ embeds in every nontrivial quotient of some nontrivial
finitely presented group.
\end{enumerate}
Equivalently, in any one fixed universal finite-degree cover group
of Theorem~\ref{thm:main}, there is a nonidentity element $b$ such
that $A$ embeds in every quotient in which $b$ survives.
\end{theorem}

\begin{proof}
Use $A$ as a factor of $B_0$ for (i) to (ii), and take $d=2$ for
(ii) to (iii). For (iii) let $\Gamma$ be the finitely presented group.
Its proper normal subgroups form a nonempty compact subspace of
$\{0,1\}^\Gamma$. Normality is closed and being the whole group is
detected by finitely many generators. For each tuple $\mathbf g$ in
$\Gamma$ of length the size of a fixed generating list of $A$, the
condition
\[
  w(\mathbf g)\in N \ \Longleftrightarrow\ w=1\text{ in }A
  \qquad\text{for all words }w
\]
on $N$ is closed. By hypothesis these countably many closed sets
cover the space. By Baire's theorem there are a fixed tuple and
finite lists $R,D$ such that the condition holds on the nonempty
set of $N$ containing $R$ and avoiding $D$. We may include in $D$
a generator missing at one such point.

In $\mathcopy{L=\Gamma/\nc{R}}$ all members of $D$ survive. Search in parallel
for a proof of $w(\mathbf g)=1$ in $L$ and a proof that some member
of $D$ dies in $\mathcopy{L/\nc{w(\mathbf g)}}$. The first search terminates
exactly for identity words by applying the condition to $\mathcopy{\nc{R}}$.
For other words the second must terminate, since otherwise the larger
kernel satisfies the condition while killing $w(\mathbf g)$. This
gives a decision procedure. The tuple and lists are constants and
need not be found uniformly.

For the last assertion use the embedded group $E$ in the forward
direction and restrict the compact space to the clopen condition
$\mathcopy{b\notin N}$ in the converse. Include $b$ in $D$.
\end{proof}

This complements the Boone--Higman criterion \cite{BH}, which uses
containment in a simple subgroup of a finitely presented group.
Here the embedding in (iii) can vary arbitrarily with the quotient.
In Section~\ref{sec:PA} we turn to the complexity of the quotient
itself. First we show how to impose relations among different
translates of a subgroup.

\subsection{Adding an independent factor}\label{sec:independent}

For any finitely presented $P$ use a second
$H(P)$ attached at $v$ as in Proposition~\ref{prop:realize}.
Fix $w\ne1$ and keep $u=[w,b]$ in the original factor. Write
$O_d^0$ for the groups before
this change. The new groups are
\begin{equation}\label{eq:attach}
 \copyeq{O_d^0 *_(<v>) H(P), H(P) -> C_d trivial.}
 {O_d^0*_{\langle v\rangle} H(P),\qquad H(P)\longrightarrow C_d
                 \ \text{trivial}.}
\end{equation}
Indeed $v$ retains order two in $O_d^0$, and the presentations agree.
Every nontrivial quotient of the new $N_d$ still retains one
$u^{t^i}$. Indeed, if all these elements die then each original
$\Pi^{t^i}$ dies by \eqref{eq:diff}, including its $v^{t^i}$.
The new factor $H(P)$ is normally generated by $v$: killing $v$
kills $r$ and then all its prescribed meridians in
\eqref{eq:mainpres}. Its conjugates therefore die as well.
The original $U_i$ still generate their free product by normal
form. The original quotient argument, the homology conclusions
and the restriction on linear images thus remain valid. The
enlarged construction still has standard Gluck twist by
Proposition~\ref{prop:realize} and \eqref{eq:surgwords}. The free pair remains free in
the enlarged $\Pi$, so Proposition~\ref{prop:interval} still applies.

\begin{theorem}[Quotients of a full orbit]\label{thm:marked}
Let $P$ be finitely presented with generating list $S$. For
$G$ use one copy $\copyeq{Pstar = P}{\cP=P}$, and for each $N_d$, including $N_\infty$, use the
free product
\begin{equation}\label{eq:crossproduct}
 \copyeq{Pstar = free product of P_i for i in I_d, with P_i mapped by x -> j(x)^(t^i).}
 {\cP=\mathop{*}_{i\in I_d}P_i,\qquad
      P_i\ni x\longmapsto j(x)^{t^i}.}
\end{equation}
Write $J$ for the indicated map to $\copyeq{Y = G}{Y=G}$ or $\copyeq{Y = N_d}{Y=N_d}$, and
$S_*$ for the union of the corresponding copies of $S$. Here
$\copyeq{I_d = Z/d}{I_d=\Z/d}$ in finite degree and $\copyeq{I_infty = Z}{I_\infty=\Z}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For the knot of \eqref{eq:attach}, $J$ embeds $\cP$.
There is a generating list $\mathcal T$ of $Y$, fixed independently
of $L\lhd\cP$ and finite except for $N_\infty$, for which
\begin{equation}\label{eq:crossiso}
 \copyeq{Pstar/L -> Y/normal_Y(J(L)) is isometric for the two quotient metrics.}
 {(\cP/L,\overline{S_*})\longrightarrow
     (Y/\nc{J(L)}_Y,\overline{\mathcal T})}
\end{equation}
is an isometric embedding for every $L\lhd\cP$.
\item An alternative knot, obtained from $\Pi(P*\langle u\rangle)$
by \eqref{eq:K} using the extra free generator, has the same
isometry property. In addition, every homomorphism $\copyeq{Pstar -> F}{\cP\to F}$
to a finite group extends to $Y$ after embedding $F$ in a finite
overgroup. In particular $\copyeq{completion(Pstar) -> completion(Y)}{\widehat{\cP}\to\widehat Y}$ is injective.
The finite cyclic branched covers of this knot are integral homology four-spheres.
\end{enumerate}
\end{theorem}

\begin{proof}
In (i), $Y$ is a central vertex group $A$ with a copy of $H(P)$
attached at each $v_i=v^{t^i}$ along its order-two subgroup.
For $G$ take $A=O_\infty^0$ and $i=0$ only. For $N_d$ take $A=N_d^0$
and $i\in I_d$. Indeed, adjoining the cyclic shift to the latter
tree of groups recovers \eqref{eq:attach}, just as for
\eqref{eq:star}. Choose generators of $A$ and all the marked
lists of the attached groups from Theorem~\ref{thm:block}.

Put $D=\cP/L$, with the quotient word length. Let $D_i$ be
the image of $P_i$ with the \emph{restricted} length. Replace the
central vertex by $A\times D$ with the maximum of the discrete
length on $A$ and the length on $D$. For each $i$ use
Lemma~\ref{lem:edgecontrol} for $P_i\to D_i$ and amalgamate its
target with the central vertex along
$\langle v_i\rangle\times D_i$. These lengths agree by
\eqref{eq:edgecost}. Even if two such subgroups overlap in the
central vertex, each successive amalgam preserves the length on
the whole previous group. For infinitely many leaves take the
increasing union of the finite stages. The lengths agree on
overlaps, and any finite word lies in one stage.

The homomorphism from $Y$ uses $a\mapsto(a,1)$ on $A$ and the
chosen homomorphisms on the other vertices. It sends $J$ to the
quotient map into the single copy of $D$. It therefore kills
$\nc{J(L)}_Y$, and every marked generator costs at most one.
This gives the lower bound in \eqref{eq:crossiso}. The upper
bound follows from $J(S_*)\subseteq\mathcal T$. Take $L=1$
for injectivity.

For (ii) write $u$ also for its image under $j$. It belongs
to $\Pi'$ by the commutator formula \eqref{eq:twolifts}.
The pair $u,u\mu$ is free by \eqref{eq:split}, so
Lemma~\ref{lem:freepair} applies. For finite $d\ge2$ we first
construct a finite group $A$ containing copies of
\begin{equation}\label{eq:twoactions}
 \copyeq{T = C_3(u) x (Q_8 semidirect C_3(mu)), V_d = F_3^d semidirect C_d(t).}
 {T=C_3(u)\times(Q_8\rtimes C_3(\mu)),\qquad
   V_d=\F_3^d\rtimes C_d(t).}
\end{equation}
Use the action of $\mu$ from $P_V$ and let conjugation by
$t$ shift the basis $e_i$ forward. Identify the subgroup
$\langle u,\mu\rangle$ of $T$ with the span of $e_0,e_1-e_0$
in that order. These vectors are independent even for $d=2$.
Explicitly, take
\begin{equation}\label{eq:smallwreath}
 \copyeq{A = (Q_8 semidirect C_3)^d semidirect C_d, |A| = d times 24^d.}
 {A=(Q_8\rtimes C_3)^d\rtimes C_d,\qquad |A|=d\,24^d.}
\end{equation}
Use the $d$ cyclic complements for the $e_i$ and take $Q_8$ from
coordinate $1$, numbering from $0$. Thus $u=e_0$ commutes with
that $Q_8$, $\mu=e_1-e_0$ acts on it by the required shift,
and $u^t=u\mu$. This realizes $T$ and $V_d$ with their common
subgroup as stated. The central involution of this $Q_8$ is $v$.
For $G$ and $N_\infty$ use this finite model with $d=2$. In the
latter case its indices alternate with parity. The source still
has a distinct leaf for each integer.

Use the lists of Theorem~\ref{thm:block} for each copy of
$\Pi(P*\langle u\rangle)$, adding $t$ for $G$. As above, form
$A\times D$. In the $i$th copy use Lemma~\ref{lem:edgecontrol}
on the map
\[
 \copyeq{P_i * <u_i> -> D_i x C_3(u_i), u_i = u^(t^i) in A.}
 {P_i*\langle u_i\rangle\longrightarrow D_i\times C_3(u_i),
                 \qquad u_i=u^{t^i}\ \text{in } A,}
\]
using the maximum with discrete length on the cyclic factor.
Amalgamate its target along
$\langle v_i\rangle\times D_i\times C_3(u_i)$ inside $A\times D$.
The lengths agree since the maximum of discrete lengths on
two factors is discrete on their product. Map each copy of
$P_V$ into the corresponding conjugate of $T$ in $A$. This
agrees on $v_i$. For $N_d$ send $b_i$ in \eqref{eq:star} to
$u_i$ in $A$. All joins hold, including the last one, because
$u_i\mu^{t^i}=u_{i+1}$ in $A$. For $G$ use just the zeroth
copy and send $t$ to $t$ in $A$. The same length argument proves
\eqref{eq:crossiso}.

For a prescribed map to $F$ replace $D$ by $F$ and $D_i$ by
the respective images. Use part (ii) of Theorem~\ref{thm:block}
for the maps to $D_i\times C_3(u_i)$, keeping the direct product
with $\langle v_i\rangle$. Replace each successive amalgam by a
finite group containing the two factors with the indicated
subgroups identified. For $N_\infty$ use just one target for
each pair consisting of the parity of $i$ and the map
$P_i\cong P\to F$. There are only finitely many pairs since
$P$ is finitely generated. Equal pairs give the very same
requirements on $u_i,v_i$ and the map to $F$, so their
homomorphisms can be reused on arbitrarily many leaves.
No shift invariance of the prescribed map is necessary.
This keeps the original $F$ embedded and gives the required
extension. The claim about completions follows
as in Theorem~\ref{thm:block}.
\end{proof}

For example, take $P$ universal in (i) and use this independent
copy as $U$ in Theorem~\ref{thm:main}. Identifying two translates
or imposing commutations between them introduces no other relations
on the free product. This does not produce finite images of $N_d$:
the amalgams used for length control in (i) need not be finite.

\section{A common subgroup and prescribed quotient complexity}\label{sec:PA}

There are three different questions about a finitely generated group.
It may embed in the original cover group, in a quotient that we choose,
or in every nontrivial quotient. The third question was answered by
Theorem~\ref{thm:allquot}. We treat the first two while keeping the
knot fixed over all covering degrees.

\subsection{Two generators and countably many specified elements}

For a group $\mathcopy{A=\langle a_1,a_2,\ldots\rangle}$ let
$D=M(A)$, with stable letters $s,d$. Make a sequence $(z_i)$ out of
the generators and infinitely many repetitions of $s,d$. In
$\mathcopy{D^\Z\rtimes\langle t_0\rangle}$ let conjugation by $t_0$ move a value
one place to the right. Define
\[
\mathcopy{ f(2^i)=z_i\quad(i\ge1),\qquad f(n)=1\text{ elsewhere},\qquad
 f_i=f^{t_0^{-2^i}},\qquad E_A=\langle f,t_0\rangle .}
\]
The possible supports of $f_i,f_j$ for $\mathcopy{i\ne j}$ meet only at zero,
by uniqueness of a nonzero ordered difference of two powers of two.
Its sign and its $2$-adic valuation determine the order and the smaller
exponent. Hence whenever $z_i=a$, $z_j=d$ and $z_h=s$, with $a$ a
listed generator of $A$, one has
\begin{equation}\label{eq:sparse}
 \copyeq{[f_i,f_j]^(f_h^(-1)) = delta_0(a)}
 {[f_i,f_j]^{f_h^{-1}}=\delta_0(a)},
\end{equation}
where $\delta_0$ places a value at zero. This embeds $A$ into $E_A$.

Keep the positions even when a generator dies. Every quotient of $A$
induces a quotient of $E_A$ with the prescribed restriction. A length
on $A$ bounded by one on its generators extends over $M(A)$ as in
Section~\ref{sec:witness}. The value at each coordinate of a word
of length $n$ in $f,t_0$ costs at most $n$. In particular
$\delta_0$ does not decrease the original length.

If $A$ is recursively presented with its effective list, $E_A$ is
recursively presented. To see this, first test the $t_0$ exponent.
At exponent zero write the word in order as a product of translates
of $f^{\pm1}$. If any translate occurs with nonzero exponent sum,
there are infinitely many places where it alone contributes a power
of a stable letter of infinite order. Otherwise only overlaps of
distinct translates matter, and their finitely many candidate
positions are computable by the difference calculation. Enumerate
proofs of triviality in $D$ at all these positions. With an oracle
for the word problem of $A$ this becomes a decision procedure:
membership and transfer in the factors and the diagonal of $A^2$
use just equality tests in $A$, followed by Britton reductions.

\begin{corollary}\label{cor:Wagner}
One may arrange in Theorem~\ref{thm:main} that the free product of
all finitely generated recursively presented groups, one factor for
each enumerated presentation, embeds with the congruence extension
property in $G$ and in $N_d$ for every finite degree $d$, by the
same words. Every
finite subproduct is undistorted and has the same extension property.
\end{corollary}

\begin{proof}
Take that effective free product for $A$, with unit cost on each
generator. Each finite subproduct is a retract by a length-nonincreasing
map. Equation \eqref{eq:sparse} gives the other length bound there
by taking the maximum of finitely many word lengths. Use Wagner's
embedding theorem \cite[Theorem A, parts (1), (3), (4)]{Wagner}
to embed the finitely generated recursively presented group $E_A$
undistorted and with the congruence extension property in a finitely
presented $P$. Apply Theorem~\ref{thm:marked}(i) and restrict
to the factor of index zero, a retract of the free product by a
length-nonincreasing map. The extension property is
transitive, as is undistortion for finitely generated groups.
\end{proof}

This application of the strengthened Higman embedding theorem is
confined to Corollary~\ref{cor:Wagner}. We next obtain exact information
about the word problems of quotients using only the ordinary theorem.

\subsection{A lower bound for all quotients}

For a finitely generated group let $\deg$ denote the Turing degree
of its identity words. A change of finite generators uses finite word
substitutions. A PA degree is one computing a path through every
infinite computable binary tree, equivalently one computing a binary
diagonally noncomputable function \cite[Proposition 6.1.4]{Scott}.
Miller \cite{Miller} studied finitely presented groups with unsolvable
word problem in every nontrivial quotient. Here we will specify the
whole spectrum and the restriction of the quotient map.

Let $(\varphi_e)$ be a standard effective enumeration of partial
computable functions. Form the recursively presented group
\begin{equation}\label{eq:diag}
 \copyeq{L = <l, y_e (e >= 0) | y_e = 1 if phi_e(e) = 0, y_e = l if phi_e(e) = 1>.}
 {L=\langle l,y_e\ (e\ge0)\mid
   y_e=1\ \text{if }\varphi_e(e)=0,\quad
   y_e=l\ \text{if }\varphi_e(e)=1\rangle .}
\end{equation}
The two conditions are disjoint, so $l$ has infinite order. Embed $L$
in a finitely presented group $L^+$ with computable words for $y_e$.
Now enlarge $B$ in Section~\ref{sec:one} by the free factor $L^+$
and replace \eqref{eq:wordw} by
\[
                    u=[[w,b],l].
\]
For $\mathcopy{w\ne1}$ all previous conclusions remain true by free reduction
and the survival of $b^{t^i}$ whenever $u^{t^i}$ survives.

In any nontrivial quotient of $N_d$ for $d<\infty$ some $l^{t^i}$ survives.
The same is true with $i=0$ in any nonabelian quotient of $G$, since
$u=1$ would kill $\mu$. In that copy of \eqref{eq:diag} the function
$e\mapsto{\bf1}_{y_e=1}$ is binary and differs from $\varphi_e(e)$
whenever the latter is defined. Given an infinite computable binary
tree and a prefix admitting an infinite continuation, use an index
of a program reporting the first child found to have finite subtree,
if any. On that index the function chooses a child with infinite
subtree. Iteration proves the PA lower bound directly.

If the quotient word problem is computably enumerable, it is even
many-one complete. Given a computably enumerable set $C$ and input
$x$, take an index $e$ of a program which on argument $n$ races
$x\in C$ against $y_n=1$ in this quotient, returning $0$ for the
first event and $1$ for the second, with ties going to the first.
At $n=e$ the second event cannot win, since then $\mathcopy{y_e=l\ne1}$.
Thus $x\in C$ if and only if $y_e=1$. Here the fixed surviving copy
and the enumeration procedure may be built into the reduction.

\subsection{Recording an arbitrary marked group}

A convenient group to attach at $v$ is
\begin{equation}\label{eq:R}
 \copyeq{R = (C_3 * C_3 * C_3) semidirect C_2(v), v inverts each of the three displayed generators.}
 {R=(C_3*C_3*C_3)\rtimes C_2(v),
 \qquad v\text{ inverts each of the three displayed generators}.}
\end{equation}
For this purpose add three $P(2)$ summands with their meridians set
equal to $v$, one circle per summand. Indeed $D(2)=C_3$, since
$u_1=u_0^2$ and $u_0=u_1^2$, and $\mathcopy{P(2)/\nc{\mu^2}}$ is
$C_3\rtimes C_2$ with inversion action. All three new summands cancel
after $\mu_V$ is killed. This is an attachment \emph{after} the proof
using coprime odd periods. Denoting the groups prior to this attachment
by $F_d^0$, we get $\mathcopy{F_d^0*_{\langle v\rangle}R}$ for every $O_d$.
Normal generation and the lower bound above persist.

Put $\mathcal F=F(x_i\mid i\ge1)$. For $L_0\lhd\mathcal F$ write
$B_*=\mathcal F/L_0$ with marked list $a_i=x_i L_0$. Write $\deg L_0$
for the degree of membership in $L_0$ on this list of words.

\begin{lemma}\label{lem:RA}
There are computable sequences of words $w_i,c_i$ in $R$ such that
for each $L_0$ and binary sequence $A$ there is a quotient
$R(L_0,A)$ retaining $v$, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The kernel on $x_i\mapsto w_i$ is $L_0$, and $c_i=1$ exactly
when $A(i)=0$.
\item Its word problem is truth-table equivalent to $L_0\oplus A$.
\item The word length of any element of this copy of $B_*$ is at
least its length for the generating list $(a_i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the construction of \eqref{eq:sparse} for $B_*\times C_2(h)$
with the successive five-letter lists
\[
            a_i,\ h,\ h^{A(i)},\ s,\ d \qquad(i=1,2,\ldots).
\]
Write $E_*$ for the two-generator group obtained. In
$E_*^3\rtimes S_3$ let $\sigma$ move positions by $0\to1\to2\to0$,
and take $v$ to interchange $1,2$. For $g\in E_*$ put
$\widetilde g=(g,g^{-1},1)$. Map the three generators of order
three in \eqref{eq:R} to
\[
             \sigma,\qquad \sigma\widetilde f,\qquad
             \sigma\widetilde {t_0}.
\]
Indeed $\widetilde g^{\sigma^2}\widetilde g^\sigma\widetilde g=1$
and $(\sigma\widetilde g)^v=\sigma^{-1}(g,1,g^{-1})
=(\sigma\widetilde g)^{-1}$. Take the image as $R(L_0,A)$.

For a free word $X$ in $f,t_0$, let $U(X)$ substitute the respective
tilded letters, obtained by left multiplication by $\sigma^{-1}$.
Let $X^\natural$ reverse all individual signs while keeping the order
of the letters. Then $U(X)=(X,X^\natural,1)$ upon evaluation, so
\begin{equation}\label{eq:oneplace}
 \copyeq{[U(X),U(Y^natural)^(sigma^(-1))]^(U(Z)) = ([X,Y]^Z,1,1).}
 {[U(X),U(Y^\natural)^{\sigma^{-1}}]^{U(Z)}
                       =([X,Y]^Z,1,1).}
\end{equation}
This avoids treating $g\mapsto\widetilde g$ as multiplicative.
Use $X=f_{5i-4}$ or $f_{5i-2}$, $Y=f_{5i}$ and
$Z=f_{5i-1}^{-1}$. These expressions define $w_i,c_i$ independently
of $L_0,A$, and recover $a_i,h^{A(i)}$ in one coordinate by
\eqref{eq:sparse}.

Thus the two oracles are readable from the word problem. Conversely,
the coordinate calculation for $E_*$ and Britton reductions decide the
word problem from these oracles. For a truth-table reduction all
questions can be prepared before the answers arrive. Explore both
answers to each query. Each Britton removal shortens the stable-letter
list, and the possible overlap coordinates are determined by the
original word. Even a branch with inconsistent answers can be stopped
after that finite number of removals. This yields a finite decision
tree. Finally use maximum coordinate length for the three coordinates,
and the lower bound following \eqref{eq:sparse}. Each displayed
generator and $v$ costs at most one.
\end{proof}

\begin{theorem}[Spectrum with prescribed kernel]\label{thm:spectrum}
There is a knot as in Theorem~\ref{thm:main} with the following
additional property. Let $\mathscr H$ be its group $G$ or $N_d$
for any $\copyeq{2 <= d < infinity}{2\le d<\infty}$. Use nonabelian quotients of $G$ and nontrivial quotients of
$N_d$. Call just these quotient maps admissible. There is a common
computably marked copy of $\mathcal F$ such
that for every $L_0\lhd\mathcal F$,
\begin{equation}\label{eq:spectrum}
 \copyeq{degrees of admissible quotients with kernel on F equal to L_0 = PA degrees a with deg(L_0) <= a}
 {\{\deg Q\mid p:\mathscr H\twoheadrightarrow Q\text{ admissible},\
                  \ker(p|_{\mathcal F})=L_0\}
 =\{\mathbf a\mid\mathbf a\text{ is PA},\ \deg L_0\le\mathbf a\}} .
\end{equation}
A single choice on the right can be realized simultaneously for all
these groups with the maps of cyclic covers and the deck actions.
\end{theorem}

\begin{proof}
Use the preceding attachment with $\mathcopy{w\ne1}$. The $w_i$ freely generate
in $R$ by Lemma~\ref{lem:RA} with $L_0=1$. Their images give the
membership lower bound, and the PA lower bound was proved using
\eqref{eq:diag}. To prove the upper bound, fix a set $A$ in the given
degree computing $L_0$. On a common finite-rank free group $F$ on
generators for the $F_d^0$, choose normal subgroups $L_d$, including
$d=\infty$, satisfying
\begin{equation}\label{eq:tree}
 \copyeq{ker(F -> F_d^0) contained in L_d contained in ker(F -> C_d), v not in L_d, L_e contained in L_d for d dividing e.}
 {\ker(F\to F_d^0)\subseteq L_d\subseteq\ker(F\to C_d),\qquad
 v\notin L_d,\qquad L_e\subseteq L_d\quad(d\mid e).}
\end{equation}
All finite $d$ divide $\infty$. This is a nonempty effectively closed
class of bit sequences. The original kernels are a witness. Violations
of normality, relator membership, exclusion of $v$, the cyclic condition
or nesting are enumerable finite patterns. Avoiding the patterns
detected up to stage $n$ on prefixes of length $n$ gives a computable
binary tree of the desired paths.

The tree is computable without either $L_0$ or $A$. Use $A$ to select
a path. Set
\[
\mathcopy{ V_d=F/L_d,\qquad Q_d=V_d*_{\langle v\rangle}R(L_0,A),\qquad
 Z_d=\ker(Q_d\to C_d).}
\]
The maps $O_d\to Q_d$ commute with the cyclic projections and hence
restrict onto $Z_d$. The word problem of $Q_d$ is decidable in $A$
by normal form, since the edge has only two elements. The same holds
for $Z_d$ for finite $d$, by rewriting in finite-index generators.
The attached group embeds in $Z_d$ and recovers $A$ by $c_i$. Thus
$Q_\infty$ and the $Z_d$ for $d<\infty$ have degree exactly $\deg A$, and
the kernel on the marked subgroup is $L_0$. The permutation quotient
of the attached group ensures noncommutativity. For $d\mid e$ the
map $Q_e\to Q_d$ is the identity on the attached group and sends
$t$ to $t$. A lift of an element of $Z_d$ has cyclic exponent a
multiple of $d$, removable by a power of $t^d$, which is trivial in
$Q_d$. Thus $Z_e\to Z_d$ is onto and respects conjugation by $t$.
\end{proof}

\begin{corollary}\label{cor:PA}
The degrees of the indicated quotients containing a given finitely
generated group $Y$, even if required to contain it undistorted, are
exactly the PA degrees above or equal to $\deg Y$.
\end{corollary}

\begin{proof}
Substitution gives necessity. Repeat a finite list of generators of
$Y$ periodically, so $\deg L_0=\deg Y$. Use Lemma~\ref{lem:RA}.
The length lower bound passes through amalgamation over $\{1,v\}$,
using discrete length on $V_d$, since $v$ has word length one in
the attached group. The opposite bound uses just the finitely many
words for the chosen generators. Restriction to a finite-index
subgroup preserves undistortion.
\end{proof}

Two refinements follow from the proof. For truth-table degrees replace
the PA condition by truth-table computation of a binary diagonally
noncomputable function. In the lower bound one can test $l^{t^i}$ and
$y_e^{t^i}$ at all $d$ positions in parallel, using the answer
for the first surviving $l^{t^i}$. For $G$ the zeroth position
suffices. In the upper bound prepare the child-selection
queries for all prefixes up to the bit in question. Normal form has a
finite tree of possible reductions with strictly decreasing syllable
count. This proves the truth-table version of both statements.

Finally, view kernels as points of the product of two-point spaces
indexed by words. Restriction of kernels to $\mathcal F$ is a continuous
surjection. Fix any path in \eqref{eq:tree} independently of $L_0,A$.
The construction with that path continuously embeds the product of
the space of normal subgroups of $\mathcal F$ and the Cantor space
of binary sequences into the kernel space. Each output bit needs
only finitely many input bits, and $w_i,c_i$ recover both inputs.
Compactness makes the image closed. Every fiber therefore contains
a Cantor set. No computable choice of a path is required.

\section{A fixed knot for quantitative embeddings in quotients}\label{sec:code}

There is a reason to change knots here. In Theorem~\ref{thm:spectrum}
even the simplest marked group must sit in a quotient of high
computational complexity. We now require the ambient quotient to have
exactly the complexity of its prescribed subgroup, even for the
trivial set of relators.

Give the letters $a_i$ of $\mathcal F$ cost
$\beta_i=1+\lfloor\log_2 i\rfloor$, $i\ge1$. Write $\|w\|$ for the
reduced cost and $\ell_L$ for its quotient length on $B_L=\mathcal F/L$,
$L\lhd\mathcal F$. The input format uses signed binary indices with
separators. Its size before reduction is comparable to the sum of
the digit counts.

\begin{theorem}\label{thm:code}
There is a single smooth $2$-knot $K_0$ with integral homology
four-spheres as its cyclic branched covers, with the following
properties. Let $\mathscr H$ be $G(K_0)$ or $N_d(K_0)$
with $\copyeq{2 <= d < infinity}{2\le d<\infty}$.
There are fixed finite generating lists and, for each integer $k\ge3$,
words $W_{k,i}$ on six common letters. Set $\copyeq{W_k(a_i) = W_(k,i)}{W_k(a_i)=W_{k,i}}$ and
\[
 \copyeq{J_k(L) = normal_H(W_k(L)), H_L = H / J_k(L).}
 {J_k(L)=\nc{W_k(L)}_{\mathscr H},\qquad H_L=\mathscr H/J_k(L).}
\]
For every $L$, substitution induces an embedding $\copyeq{B_L -> H_L}{B_L\to H_L}$ satisfying
\begin{equation}\label{eq:code}
 \copyeq{4(k-1) ell_L(b) <= |W_k(b)|_(H_L) <= 4k ell_L(b)}
 {4(k-1)\ell_L(b)\le |W_k(b)|_{H_L}\le4k\ell_L(b)} .
\end{equation}
Membership in $L$ reduces to the word problem of $H_L$ by a linear-time
substitution. The reverse reduction is adaptive polynomial time, and
on length $n$ it needs only questions of weight at most
$\lfloor n/(4(k-1))\rfloor$. The problems are also truth-table
equivalent. These time bounds are for fixed $k,\mathscr H$. The
statements hold also when the relations in a finite cover are imposed
at every deck translate. For these words the two constants in
\eqref{eq:code} are optimal already for $\copyeq{L = 1}{L=1}$. The query bound is
attained for arbitrarily large input lengths, for a single oracle
algorithm required to work for all $L$.
\end{theorem}

\subsection{A binary code in a free product}

Let $D=C_3(x)*C_3(y)*C_3(z)$, with syllable length on the three
generators and their inverses. Write $\theta$ for simultaneous
inversion of the generators, preserving word order. If the bits of
$i$ from left to right are represented by signs $\copyeq{epsilon_j}{\varepsilon_j}$
($1$ for a one and $-1$ for a zero), let
\begin{equation}\label{eq:binary}
 \copyeq{U_i = product_(j=1 to beta_i) (x y^(epsilon_j)), V_i = U_i (zy)^((k-2) beta_i) U_i, V_(i,delta) = theta^delta(V_i) (delta = 0,1).}
 {\begin{aligned}
 U_i&=\prod_{j=1}^{\beta_i} xy^{\varepsilon_j},&
 V_i&=U_i(zy)^{(k-2)\beta_i}U_i,& V_{i,\delta}&=\theta^\delta(V_i)
             \quad(\delta=0,1).
 \end{aligned}}
\end{equation}
For $J=\{(i,\delta)\}$ put $\beta(j)=\beta_i$ if $j=(i,\delta)$. Use two
copies $D_X,D_Y$ of $D$ and write
\begin{equation}\label{eq:RX}
 \copyeq{R_6 = (D_X * D_Y) semidirect C_2(v), W_(k,i) = V_i(X)^(-1) V_i(Y),}
 {R_6=(D_X*D_Y)\rtimes C_2(v),\qquad
 W_{k,i}=V_i(X)^{-1}V_i(Y),}
\end{equation}
where $v$ acts by $\theta$ on both. The letters of the code do not
include $v$.

\begin{lemma}\label{lem:binary}
The $V_j$ freely generate. For each freely reduced product in these
letters,
\[
 \copyeq{2(k-2) sum beta(j) <= |product V_j^(+/-1)|_D <= 2k sum beta(j).}{2(k-2)\sum \beta(j)\ \le\ \left|\prod V_j^{\pm1}\right|_D
            \ \le\ 2k\sum \beta(j).}
\]
Membership in their subgroup, including recovery of the basis word,
is decidable in polynomial time.
\end{lemma}

\begin{proof}
At a junction of the same orientation the end and beginning belong
to different free factors. At an opposite junction compare prefixes
or suffixes of the positive blocks, allowing the sign change $\theta$.
Let $b$ be the smaller digit count. Matching prefixes cannot pass
$2b$ syllables, since the next types are $z,x$ for unequal lengths.
Matching suffixes can extend one syllable farther, to a $y$,
after which the types are again $z,x$. At equal lengths a complete
match of the end codes forces identical indices and signs, excluded
by free reduction. A mismatch in the same cyclic factor can change
one further syllable but then stops, since the product there is
nonidentity. In the unequal-length case a match of $2b+1$ ended
at distinct next types. Thus at most $2b+1$ original syllables on
either side are deleted or changed. At the prefix end the bound
is $2b$. No central $z$ syllable is lost, even when $k=3$ and
$\beta_i=1$. Thus reductions at opposite ends do not interact.

For digit counts $b,b'$ let $D(b,b')$ bound the total loss of
length at their junction. We can take
\begin{equation}\label{eq:seam}
 \copyeq{D(b,b') = 4b-1 for b=b', 4 min(b,b')+2 otherwise. D(b,b') <= 2(b+b').}
 {D(b,b')=\begin{cases}
 4b-1 & b=b',\\
 4\min(b,b')+2 & b\ne b'
 \end{cases}
 \qquad\text{so}\quad D(b,b')\le2(b+b').}
\end{equation}
At equal counts, at most $2b-1$ inverse pairs can disappear
before a possible multiplication of two syllables into one.
Summing the last bound proves the lemma's length inequalities.
In addition the length cannot decrease when an end block is added
without basis cancellation, since $D(b,b')\le 2k\min(b,b')$.
Consequently a product has at least the length of any contiguous
subproduct. For one block or two consecutive blocks the lower
bound on that subproduct is $2(k-1)$ times its digit weight.
It is this last estimate that will enter \eqref{eq:code}.

At the exposed left end the first $z$-type syllable is preceded by
$2\beta_i$ syllables for a positive block and $2\beta_i+1$ for an inverse
block, starting with type $x$ and $y$, respectively. The first
$2\beta_i$ recover $U_i$ and the choice of $\theta$, after inverting this
segment in the second case. Check the format, multiply on the left by
the inverse of the decoded block, reduce and repeat. Reject a missing
marker, invalid format or a total decoded weight exceeding the bound
from the original length. For a member, each step removes exactly
its first basis letter. Success certifies membership by multiplication.
The weight bound keeps intermediate lengths linear.
\end{proof}

\subsection{Two edge groups and their joint metric}

Write $B=B_L^{(0)}*B_L^{(1)}$ and denote the corresponding elements
by $a_j$ for $j\in J$. Form
\[
\mathcopy{ E=B*F(c_j\mid j\in J),\qquad h_j=c_j a_j,\qquad
 C=\langle c_j\rangle,\qquad C'=\langle h_j\rangle .}
\]
The projection $p:E\to C$ killing $B$ restricts to an isomorphism
$\mathcopy{C'\to C}$. By Lemma~\ref{lem:binary} the following is a tree of
injective amalgamations:
\begin{equation}\label{eq:S}
 \copyeq{S_L = D_X *_(V_j(X)=c_j) E *_(h_j=V_j(Y)) D_Y.}
 {S_L=D_X*_{V_j(X)=c_j}E*_{h_j=V_j(Y)}D_Y .}
\end{equation}
The exchange of superscripts $0,1$ and $\theta$ on the two leaves
give an involution. Eliminating $c_j$ and $a_j$ gives
\[
\mathcopy{ R_L:=R_6/\nc{W_k(L)}_{R_6}=S_L\rtimes C_2(v).}
\]
Indeed the remaining relations are precisely the two substitutions
of $L$, exchanged by $v$, and conversely the two products
$V_j(X)^{-1}V_j(Y)$ give the $a_j$. In particular $W_k$ embeds the
first copy of $B_L$.

Give $C$ the length $\omega$ induced by $c_j\mapsto V_j$ in $D$, and
$\mathcopy{C'}$ the same length via $p$. On $B$ use $\lambda$, the free product
of the two lengths $\ell_L$ multiplied by $A=4(k-1)$. On $E$ minimize
the cost of factoring into elements of the three subgroups. Projection
$p$ proves that both edge lengths are unchanged. We verify the same
for $B$, where the factor two in the estimate is important.

\begin{lemma}[Reading at one vertex]\label{lem:read}
Consider a list of elements of $C,C'$ with total $\omega$ cost $n$,
possibly interspersed with elements of $B$. Suppose the product
projects to $1$ under $p$. There is a decomposition
\[
 \copyeq{ker(p) = free product over q in C of g_q B g_q^(-1), p(g_q)=q, g_1=1.}
 {\ker p=\mathop{*}_{q\in C}g_q B g_q^{-1},
             \qquad p(g_q)=q,\quad g_1=1,}
\]
in which the product has a spelling with the following bounds.
Each inserted $B$-element occurs once, in the factor at its current
vertex. At each vertex separately, the total digit weight of all
other $B$-letters is at most $n/(4(k-1))$. The choices and the
spelling are computable in polynomial time from the reduced edge
lists, without testing any equality in $B$.
\end{lemma}

\begin{proof}
Read the projected list as a closed walk from $1$ on the Cayley
tree of $C$. An edge from $q c_j^{-1}$ to $q$ is oriented towards
$q$ and has weight $\beta(j)$. Count a traversal in \emph{either}
direction at its positive endpoint $q$. Use a separate count $m_0(q)$
for steps from the $c$-alphabet and $m_1(q)$ for steps from the
$h$-alphabet, summing weights.

Each single reduced edge word projects to a geodesic. At $q$
it therefore contributes at most two letters, consecutive when
there are two. By \eqref{eq:seam} and the subproduct estimate,
the $\omega$ cost of the word is at least $2(k-1)$ times
the sum of their weights. Summing over the list for this one vertex gives
\begin{equation}\label{eq:vertexcost}
 \copyeq{2(k-1)(m_0(q)+m_1(q)) <= n, min(m_0(q),m_1(q)) <= n/(4(k-1)).}
 {2(k-1)\big(m_0(q)+m_1(q)\big)\le n,\qquad
  \min\{m_0(q),m_1(q)\}\le\frac{n}{4(k-1)}.}
\end{equation}

Choose $\eta(q)\in\{0,1\}$ to be the heavier alphabet at $q$,
breaking ties in favor of $0$. Label the oriented edge by
$c_j a_j^{\eta(q)}$ and the reverse edge by its inverse.
Take $g_q$ to be the product of labels on the unique simple path
from $1$ to $q$. Thus
\begin{equation}\label{eq:pairs}
 \copyeq{g_(q c_j^(-1)) c_j a_j^delta g_q^(-1) = g_q a_j^(delta-eta(q)) g_q^(-1) for delta=0,1.}
 {g_{q c_j^{-1}}\,c_j a_j^\delta\,g_q^{-1}
       =g_q a_j^{\delta-\eta(q)}g_q^{-1}\qquad(\delta=0,1).}
\end{equation}
Use its inverse for a reverse step. Multiplication telescopes along
the walk. Only the lighter alphabet contributes at $q$, and an
inserted element $b$ contributes $g_q b g_q^{-1}$ where it occurs.

To verify the free product assertion, the usual free product
normal form for $E=B*C$ first gives $\ker p=*_{q\in C}qBq^{-1}$.
On an outward step from the parent of $q$, the change
$g_q q^{-1}$ is the corresponding change for the parent,
multiplied by an element of the old factor at $q$ if the step is
positive and at the parent if it is negative. Thus
$g_q B g_q^{-1}$ is the old factor at $q$ conjugated by a word
in factors strictly nearer the root. The factor at $q$ itself,
if used on the right, does not change that subgroup.
On each finite subtree containing $1$ this change of factors is
invertible by increasing distance from the root. Taking the union
proves the assertion. Only vertices visited by the list matter,
and their names, counts and contributions are obtained by free
reduction and two passes along the walk.
\end{proof}

For a list representing an element of $B$, project the decomposition
in Lemma~\ref{lem:read} onto its root factor. Its cost in $\lambda$
is at most the sum of the costs of the inserted elements plus
$A\,n/(4(k-1))=n$. This proves the required isometry on $B$.
The two edge metrics now agree in \eqref{eq:S}. Extend over the tree by the
length rule in Section~\ref{sec:length}, then over $v$ with cost
zero, since its action preserves length. Every ordinary generator
has cost at most one. This proves the lower bound of \eqref{eq:code}
in $R_L$. The written word has length $4k\beta_i$ for the upper bound.

\subsection{A knot with an effective normal form}\label{sec:small}

Use $\mathcopy{P_3=P(3)=Q_8\rtimes\langle\nu\rangle}$, with $v=-1\in Q_8$.
Attach two copies of $P(2)$ as for \eqref{eq:R}, then six more for
$R_6$. Write
\[
\mathcopy{ D_0=(C_3(x)*C_3(y))\rtimes C_2(v),\qquad
 \Pi_0=P_3*_{\langle v\rangle}D_0,\qquad u=xy ,}
\]
where $x,y$ are separate from the code. In $\Pi_0$ the elements
$u,\nu$ freely generate by normal form. Use \eqref{eq:surgwords}
with $\nu$ in place of $\mu$. This gives a fixed knot $K_0$,
independent of $k,L$. Since inverting an element of order three
kills it in abelianization, $u$ is in the derived group, so the
covers are integral homology four-spheres by Lemma~\ref{lem:freepair}.

For this construction put
\begin{equation}\label{eq:Fd}
 \copyeq{F_infty = <Pi_0,t | u^t = u nu>, T_d = F(b_i | i in Z/d) semidirect C_d(t), b_i^t = b_(i+1), F_d = Pi_0 *_(u=b_0, u nu=b_1) T_d, O_d = F_d *_(<v>) R_6.}
 {\begin{aligned}
 F_\infty&=\langle\Pi_0,t\mid u^t=u\nu\rangle,\\
 T_d&=F(b_i\mid i\in\Z/d)\rtimes C_d(t),\quad b_i^t=b_{i+1},\\
 F_d&=\Pi_0*_{u=b_0,\ u\nu=b_1}T_d,\qquad
 O_d=F_d*_{\langle v\rangle}R_6 .
 \end{aligned}}
\end{equation}
The last formula includes $d=\infty$ with $F_\infty$ as above.
For finite $d$ the kernel $N_d$ is a star with center
$B_d=\ker(F_d\to C_d)$ and $d$ leaves $R_6^{t^i}$, attached at
$v^{t^i}$. Indeed the orbit sets in the amalgam tree have one
central vertex, $d$ leaf vertices and $d$ edges, since just the first
factor maps onto $C_d$ and the others map trivially. In $G(K_0)$ use
the single leaf at $F_\infty$. Replacing the chosen leaf by $R_L$
gives exactly the quotient in the theorem, since $v$ still has
order two. The same applies to simultaneous replacement. Equip the
chosen leaf with the pseudolength just constructed, and all other
vertex groups with zero cost. The edge costs match. Using the
union of fixed finite generating lists at the vertices, including
the edge elements, proves \eqref{eq:code} in all groups. The same
words correspond under reduction of degree, including for the
simultaneous replacement.

\subsection{Polynomial reduction in the central group}

We give details to control possible growth while moving between
infinite edge groups. Write $\bar u=u^v=x^{-1}y^{-1}$. There is a
decomposition
\begin{equation}\label{eq:S3}
 \copyeq{D_0 = F(u,bar(u)) semidirect S_3(x,v), u^x = bar(u)^(-1), bar(u)^x = u bar(u)^(-1), u^v = bar(u), bar(u)^v = u.}
 {D_0=F(u,\bar u)\rtimes S_3(x,v),\qquad
 u^x=\bar u^{-1},\quad \bar u^x=u\bar u^{-1},\quad
 u^v=\bar u,\quad\bar u^v=u.}
\end{equation}
The displayed substitutions give an order-three action reversed by
$v$. Direct substitution proves the formulas in $D_0$, and conversely
$y=x^{-1}u$ satisfies
$y^3=u^{x^{-2}}u^{x^{-1}}u=\bar u^{-1}(\bar u u^{-1})u=1$
and $y^v=x\bar u=u^{-1}x$. Give the free group the generators
$u,\bar u,u\bar u^{-1}$, invariant up to sign under the finite action,
and add the discrete length of the finite component. On
$\mathcopy{L_0=\langle u,v\rangle=\langle u\rangle*\langle v\rangle}$ this
uses just those generators and $v$. The free product assertion follows
from freeness of $u,\bar u$, by moving $v$ to the right.

Insert the intermediate vertex
\[
\mathcopy{ S=(\langle\nu\rangle\times\langle v\rangle)*\langle u\rangle,\qquad
 \Pi_0=P_3*_{\langle\nu,v\rangle}S*_{L_0}D_0 .}
\]
Eliminating this vertex gives the original amalgam. In $P_3$ use the
absolute $\nu$ exponent plus the discrete quaternion length.
In $S$ take $\nu,v,u,\bar u,u\bar u^{-1},u\nu$ as generators.
Killing $\nu,u,v$ in turn gives nonexpanding retractions onto
\[
\mathcopy{ L_0,\qquad \langle\nu,v\rangle,\qquad
 \langle u,\nu\rangle=F(u,\nu)}
\]
with respective generating lists
$(u,\bar u,u\bar u^{-1},v)$, $(\nu,v)$, $(u,\nu,u\nu)$.
Each list already occurs in $S$, so the induced lengths are exact.
In particular $u^j,(u\nu)^j$ both have length $|j|$, by taking
the exponent of $u$ in the free group. For finite $d$ use the free generators $b_i$ in $T_d$ together
with $b_i^{-1}b_{i+1}$ and add discrete length for the cyclic
factor. In the free kernel, erasing the other $b_i$ retracts
nonexpansively onto the subgroup with generators $b_0,b_1,b_0^{-1}b_1$.
For $d=2$ the extra difference is just the inverse. Thus all edge
lengths match, including those of the HNN extension at infinity.

These length comparisons give a polynomial algorithm without computing
geodesics. In $P_3$ and $D_0$ test the finite component for membership
in the respective edge by testing whether it is in $\{1,v\}$. In $S$
compare with the three retractions using free product normal form.
In $T_d$ test the cyclic component and the support of the reduced free
word. Repeatedly absorb a leaf syllable in an edge, or transfer an
intervening central word belonging to that edge to combine consecutive
visits to the same leaf. When no move is possible, a remaining visit
is reduced in the tree normal form. This tests membership in $S$ and
therefore in the free edge group and the two cyclic associated
subgroups. Use the free basis $u,u\nu$ for the latter tests.

At each level the sum of true syllable lengths does not increase.
Ordinary reduced words for the free groups, the free product at
$S$, and the finite and cyclic components have length at most a
fixed multiple of their true lengths, by bounded substitution of
each generator and isometric finite actions. To apply the same
argument one level higher in $\Pi_0$, record a transferred edge word
in the central vertex and expand it there. The true cost of this
entry is its edge length, regardless of the chosen spelling.
Equivalently, for a computation with several nested reductions one
can retain the three-vertex tree for $\Pi_0$ and attach $T_d$
directly at $S$, or put the HNN loop at $S$. For the loop remove
two stable letters at each Britton reduction, transferring the
same exponent. Hence there are linearly many successful reductions
on this fixed graph, with polynomial-time tests on lists of linear
length. This gives polynomial word problems in $F_d,F_\infty$ and,
by fixed substitution, in $B_d$.

\subsection{The first differing relation and the cost of a query}

For subsets $\mathcopy{L,L'}$ of $\mathcal F$ put
$\mathcopy{s(L,L')=\min_{w\in L\setminus L'}\|w\|}$, with $\min\varnothing=\infty$.
Use $s_{\mathscr H}$ with ordinary length in $\mathscr H$.
We prove the algorithmic assertion of Theorem~\ref{thm:code} together
with a one-sided bound.
\begin{proposition}\label{prop:first}
For normal subgroups $\mathcopy{L,L'}$,
\begin{equation}\label{eq:first}
 \copyeq{4(k-1)s(L,L') <= s_H(J_k(L),J_k(L')) <= 4k s(L,L')}
 {4(k-1)s(L,L')\le s_{\mathscr H}(J_k(L),J_k(L'))\le4k s(L,L')}.
\end{equation}
\end{proposition}

\begin{proof}
Substitution gives the upper bound. Put $A=4(k-1)$ again.
We show that an identity of length $n$ in $H_L$ can be verified
using only affirmative membership facts in $L$ of weight at most
$n/A$. We also bound all queries, including the negative ones, of
a deterministic test.

First consider a word in $B$ of total digit weight at most $n/A$.
Free product reduction only needs tests on subwords of that budget.
When it succeeds, the sequence of deletions gives an affirmative
witness, still valid if all used memberships persist in $\mathcopy{L'}$.

Next test a list in $E$ consisting of edge words of total
$\omega$ cost at most $n$. Reject a nonidentity projection under
$p$. Otherwise use Lemma~\ref{lem:read} without inserted elements.
Reduce in the free product indexed by the vertices of the walk.
Only words at the same vertex can combine. Hence each $B$ test
uses at most $n/A$ digits, even if a whole vertex list coalesces.
The labels, including all choices of $\eta(q)$, are independent
of $L$. If the product dies, the deletions still prove triviality
over $L'$ whenever their affirmative membership facts persist.
No test of nonidentity needs to be preserved.

In $R_L$ first move $v$ to the end. To test equality to $1$ or $v$
check that component and use \eqref{eq:S} on the remaining word.
Map both leaves to the same $D$ and the center by $p$ followed by
$c_j\mapsto V_j$. If the whole word has nontrivial image, reject.
Otherwise reduce in the tree. Charge leaf syllables their $D$ lengths.
Store central words as lists of reduced edge words, charged the sum
of their $\omega$ costs. Transfers from the leaves use
Lemma~\ref{lem:binary} and preserve cost. A central sublist $P$ of
cost $h$ can transfer to a given edge only as the unique element
there projecting to $p(P)$. This has length at most $h$ by the
triangle inequality. More importantly,
\[
                          \omega(p(P))\le n-h .
\]
Indeed the cyclic complement of the sublist represents its inverse
in $D$. Append to $P$ the proposed inverse in that edge, and apply
the central test with total cost at most $n$. This works even if the
proposed transfer is invalid. A successful transfer never increases
the stored cost. Hence every successful identity proof can be
repeated with $\mathcopy{L'}$ if the affirmative facts through weight $n/A$
persist. This argument concerns all ambient words, including those
outside the image of the code.

There are linearly many leaf removals or mergers. The weight estimate
in Lemma~\ref{lem:binary} keeps all stored edge lists of linear binary
size. Temporary expansions for tests have the same bound and are
discarded after the test. The free product
tests take polynomial time even if one scans the list again after
every deletion. Finally
at the outside star the edge group has just two elements. A transfer
uses at most a single letter, and testing for $v$ costs no extra code
letters. The central calculation above and the algorithm for $F_d$
therefore suffice also for the full group.

This proves the lower bound of \eqref{eq:first} and the polynomial
adaptive reduction with the stated queries. Expanding its finite
query tree, cutting inconsistent branches at the polynomial bound,
gives a truth-table reduction without a polynomial bound on its
size. The converse is the substitution \eqref{eq:RX}, linear for
fixed $k$.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{thm:code}]
When $L=1$, the code lies in the free product $D_X*D_Y$.
Its syllable length is its ambient length. Indeed the involution
preserves that length, so it can be given zero cost and all the
other vertices zero cost. This gives the lower bound and the six
letters give the upper bound. A single $a_i$ attains the upper
constant $4k$.

For the lower constant take $i=2^b-1$, $j=2^{b+1}-1$ with $b\ge1$.
The two headers consist entirely of $xy$ pairs. The common
suffix of $V_i,V_j$ is exactly $y(xy)^b$, preceded by $z$ in one
and $x$ in the other. Write $s=2b+1$. Each junction of
$W_{k,i},W_{k,j}^{-1}$, in either order, therefore loses exactly
$2s$ syllables. The junctions lie on alternating sides $X,Y$, so
the reductions are disjoint. For $m\ge1$ this gives
\begin{equation}\label{eq:attain}
 \copyeq{|W_k((a_i a_j^(-1))^m)| = 4k m s - (2m-1) 2s = 4(k-1) m s + 2s.}
 {|W_k((a_i a_j^{-1})^m)|=4kms-(2m-1)2s=4(k-1)ms+2s.}
\end{equation}
The input weight is $ms$, so the ratios tend to the lower constant.

Now cyclically reduce the output for $m=1$, also using the last
junction. The resulting word of length $4(k-1)s$ is nontrivial
for $L'=1$ and trivial for $L=\nc{a_i a_j^{-1}}_{\mathcal F}$.
The two oracles agree below weight $s$, since deleting either of
the two basis letters leaves a free basis in $\mathcal F/L$.
Thus equality holds in the lower bound of \eqref{eq:first}.
Any deterministic membership-oracle procedure deciding this word
uniformly for the two kernels must query at least weight $s$.
This proves sharpness for unbounded lengths. All these examples
also work with the longer markers of Section~\ref{sec:area}.
\end{proof}

\begin{corollary}\label{cor:metric}
For the ultrametrics defined by
$\mathcopy{d(L,L')=2^{-\min\{s(L,L'),s(L',L)\}}}$ and similarly on the target,
\[
\mathcopy{ d(L,L')^{4k}\le d_{\mathscr H}(J_k(L),J_k(L'))
                         \le d(L,L')^{4(k-1)} .}
\]
The map $J_k$ preserves inclusion in both directions and arbitrary
joins. Its image is closed with continuous left inverse on the
ambient space of normal subgroups.
\end{corollary}

\begin{proof}
Apply \eqref{eq:first} in both directions. Each weight ball is finite,
so these are the product topologies. The source is compact.
Restriction via $W_k$ gives the continuous left inverse. Normal
closure commutes with forming the join of any family.
\end{proof}

\subsection{How close to an isometry?}

Let a group carry a symmetric subadditive integral length $\ell$
vanishing only at the identity. It embeds after rescaling with ratio
of upper to lower constants at most $1+\varepsilon$, for each
$\varepsilon>0$, in quotients of all the groups of
Theorem~\ref{thm:code} if and only if
$\#\{b:\ell(b)\le r\}\le D^r$ for some $D$ and all integers $r\ge1$.
Necessity is word counting. Choose $c$ with $2^{c-1}\ge D$, and
assign to every element of length $r>0$ a distinct index of exactly
$cr$ bits. Set unused letters equal to the identity. The resulting
length is $c\ell$ by subadditivity, so take $k\ge\max\{3,1+1/\varepsilon\}$.
For a finite list of generators one can instead use indices of one
common bit length and leave all unused indices free. Retraction killing
the extra letters preserves the induced metric and finite normal
generation of the required relations suffices for finite presentations.
The exponential growth criterion for embeddings up to bounded
distortion is classical \cite{OS,OO}. Here the ambient knot, its
covers and the lists of generators are fixed.

There is a necessary scale loss. If an embedding of the weighted free
group at $\copyeq{L = 1}{L=1}$ into a group on $r\ge2$ generators has lower and upper
constants $\alpha,\beta$, respectively, then
\begin{equation}\label{eq:loss}
 \copyeq{beta - alpha >= 1/log_2(2r-1).}
 {\beta-\alpha\ge\frac{1}{\log_2(2r-1)} .}
\end{equation}
Indeed the $2^{s-1}$ letters of bit length $s$ are pairwise at distance
$2s$. Geodesics to their images cannot share a prefix of length
$h=\lfloor(\beta-\alpha)s\rfloor+1$ since the distance would be at
most $2\beta s-2h$. Truncating at $h$, retaining shorter words whole,
there are only $O_r((2r-1)^h)$ possibilities. Let $s$ tend to infinity.
Thus the order $1/\varepsilon$ of the necessary scaling for relative
error $\varepsilon$ is attained.

\section{The relation kernel, area and a homological obstruction}\label{sec:kernel}

\subsection{A free product indexed by cosets}
Identify $\mathcal F$ with its image in one leaf by $W_k$. In this
section write $J_L$ for $J_k(L)$, suppressing the scale. By
\emph{relative area} over a set $\mathcal R\subset\mathcal F$
we mean the minimum total cost of expressing an element as a product
of conjugates of members of $\mathcal R^{\pm1}$, allowing all
equalities in the initial group for free. Give each relator and its
inverse the same positive integral cost.

\begin{proposition}\label{prop:CL}
For a single modified leaf the subgroup $B_L$ is malnormal in $H_L$,
and, for some set $T$ of lifts to $\mathscr H$ of representatives of
the left cosets $H_L/B_L$, with $1\in T$,
\begin{equation}\label{eq:CL}
 \copyeq{J_L = free product over t in T of t L t^(-1).}
 {J_L=\mathop{*}_{t\in T} tLt^{-1}.}
\end{equation}
With several modified leaves take one such family per leaf in the
same free product. For $\mathcopy{L=\nc{\mathcal R}_{\mathcal F}}$ the relative
area of $W_k(w)$ over the substituted relators is exactly the area
of $w\in L$ over $\mathcal R$ in $\mathcal F$. The same conclusions
about decomposition and relative area hold starting with $L_0\subset L$
already killed, using $L/L_0$ inside $B_{L_0}$.
\end{proposition}
\begin{proof}
In the tree of \eqref{eq:S} a nonidentity element of $B_L^{(0)}$
fixes the $E$-vertex and no adjacent edge. Indeed $p$ kills this
subgroup and is injective on each conjugate in $E$ of either incident
edge group. The same holds for the second copy. A conjugation between
nonidentity elements of the two copies, or of one copy into itself,
would therefore have to preserve this vertex. In $E$ the copies are
distinct free factors, hence malnormal and conjugately disjoint.
Conjugation by $v$ exchanges them, so the first copy is malnormal
even in $R_L$. In the outer tree it again fixes just its vertex,
as projection onto $\mathcopy{\langle v\rangle}$ kills both copies and is
injective on all conjugates of the incident edge group.

For clarity, the kernel calculation is the tree case of the
Cohen--Lyndon property, cf.\ Sun \cite[Corollary 6.9]{Sun}.
In a tree of groups suppose that quotients on the vertices still
embed each edge group. The kernel acts on the original Bass--Serre
tree with trivial edge stabilizers and with quotient the tree for
the new graph of groups. This follows on vertices and edges by
passing to the cosets of their images. Lifting this quotient tree,
starting at a specified vertex, expresses the kernel as the free
product of the stabilizers over its vertices. Each stabilizer is the
corresponding conjugate of a vertex kernel. There is no extra free
factor.

Apply this first to the free product defining $E$, then to
\eqref{eq:S}, where injectivity survives by $p$. The two copies of
the relation subgroup correspond in $R_6$ to representatives in
$S_1$ and to representatives followed on the right by $v$.
Here $S_1$ denotes $S_L$ for $\copyeq{L = 1}{L=1}$. Passing to the outer star
multiplies representatives on the left by lifts of the cosets
of the leaf. This gives precisely \eqref{eq:CL}, since representatives
in a chain of subgroups multiply in this order. The construction
works with any initial kernel $L_0$ as well.

Project \eqref{eq:CL} onto its factor at $1$. For a conjugating
element $g$ write $g=z t f$, with $z\in J_L$, $t\in T$ and
$f\in\mathcal F$. The factor projection of $grg^{-1}$ for
$r\in\mathcal R^{\pm1}$ is trivial if $\mathcopy{t\ne1}$. Otherwise it is
an $\mathcal F$-conjugate of $r$. Terms from other leaves vanish.
Thus projection gives an internal proof using each relator at most
as often as the given proof. Substitution gives the reverse bound.
\end{proof}

\subsection{Homology of the quotients}
Related excision statements for sufficiently deep fillings appear
in Petrosyan and Sun \cite[Theorem A]{PS}. The decompositions here
apply to every $L$. Write $B\Gamma$ for a classifying space, using
$B(B_L)$ when the group itself has a letter $B$ in its name.

\begin{theorem}\label{thm:obstruction}
For a single modified leaf the square
\[
 \copyeq{B(F) -> B(H) above B(B_L) -> B(H_L) with maps down both columns}
 {\begin{array}{ccc}
 B\mathcal F&\longrightarrow&B\mathscr H\\
 \downarrow&&\downarrow\\
 B(B_L)&\longrightarrow&BH_L
 \end{array}}
\]
is a homotopy pushout. With integral coefficients,
\begin{equation}\label{eq:H2}
 \copyeq{H_i(H_L) isomorphic to H_i(H) direct sum H_i(B_L) for i >= 3, H_2(H_L) isomorphic to L/[F,L], H_1(H_L) isomorphic to H_1(H).}
 {\begin{aligned}
 H_i(H_L)&\cong H_i(\mathscr H)\oplus H_i(B_L) &&(i\ge3),\\
 H_2(H_L)&\cong L/[\mathcal F,L],&
 H_1(H_L)&\cong H_1(\mathscr H).
 \end{aligned}}
\end{equation}
For several modified leaves sum the contributions from the leaves.
If $\mathcopy{L\ne1}$ then $\mathcopy{H_2(H_L;\Q)\ne0}$. In particular the indicated
quotient of the knot group can itself be a $2$-knot group only
for $\copyeq{L = 1}{L=1}$. The same condition is necessary for an indicated quotient
of a cover group to be the fundamental group of a rational homology
four-sphere.
\end{theorem}
\begin{proof}
Form the double mapping cylinder from the other three spaces.
Its fundamental group is $H_L$. In the universal cover the inverse
image of $B\mathscr H$ is connected of type $BJ_L$. Over $B(B_L)$
there is a contractible component per coset in $H_L/B_L$, joined
to the first space through a cylinder with cross-section of type
$BL$. Base paths lifted using $T$ identify the induced inclusions
with those of \eqref{eq:CL}. Consequently $\bigvee_T BL\to BJ_L$
is a homotopy equivalence. Both spaces are aspherical, by the tree
of spaces for a free product, and the map induces an isomorphism
on fundamental groups. Coning off the individual summands now gives
a simply connected acyclic space by Mayer--Vietoris. This proves
the pushout assertion.

Since $\mathcal F$ is free, Mayer--Vietoris gives the higher groups.
We have $H_2(\mathscr H)=0$ by the epimorphism from the second
homology of the exterior or the homology sphere onto group homology.
Also $H_1(\mathscr H)$ is torsion-free and $W_{k,i}$ is a product
of elements of order three, so the map from $H_1(\mathcal F)$
to this group vanishes. Its map to $H_1(B_L)$ is onto. This proves
the degree-one assertion and identifies $H_2(H_L)$ with the relative
second homology of $(B(B_L),B\mathcal F)$, using mapping cylinders.
Build $B(B_L)$ from a bouquet for $\mathcal F$ with cells of
dimension at least two. Upstairs the inverse image of the bouquet
is connected of type $BL$. The relative second homology is
$L/[L,L]$ by the exact sequence. It is a cokernel since the relative
complex has no cells below dimension two. Passing to coinvariants
preserves that cokernel and acts on $L/[L,L]$ by conjugation.
This proves \eqref{eq:H2}. The argument adds disjoint cylinders
for any other modified leaves.

Finally substitute $a_i\mapsto 1+X_i$ in noncommuting integral
power series. For a nonempty reduced word with consecutive runs
$a_{i_1}^{m_1}\cdots a_{i_l}^{m_l}$ the coefficient of
$X_{i_1}\cdots X_{i_l}$ is $\mathcopy{\prod m_j\ne0}$. A run contributing
twice would give adjacent equal indices. Choose the least positive
degree occurring with a nonzero coefficient anywhere on $\mathcopy{L\ne1}$.
Such a coefficient defines a nonzero homomorphism $L\to\Z$
invariant under conjugation by $\mathcal F$, by multiplication of
series to this degree. This proves the rational obstruction. The
degree-two epimorphism used above applies also over $\Q$.
\end{proof}

This obstruction concerns adding relations inside this particular
free subgroup. The embedding in Theorem~\ref{thm:main} imposes no
such restriction on the surrounding relations.

\section{Ordinary filling area and the double cover}\label{sec:area}
Let $\delta_P(n)$ be the maximum over null words of length at most
$n$ of the fewest defining faces needed in a van Kampen diagram over
a finite presentation $P$. Write
$\bar\delta(n)=\max_{\sum n_i\le n}\sum\delta(n_i)$ with $n_i>0$.
Use $\copyeq{f preceq g}{f\preceq g}$ for $f(n)\le Cg(Cn)+Cn+C$ with an integer $C>0$
and $\simeq$ for comparison both ways. Changing finite presentations
preserves this equivalence by replacing letters, filling each
substituted relator and filling the bounded words for a round trip
on each generator. It also preserves equivalence of the closures.

\begin{theorem}\label{thm:area}
For $k\ge706$ there is a choice of words of the same lengths in
Theorem~\ref{thm:code}, retaining all the conclusions of
Sections~\ref{sec:code} and \ref{sec:kernel}, with the following
additional property. Given a finite presentation
$\copyeq{P = <p_1,...,p_m | R>}{P=\langle p_1,\ldots,p_m\mid\mathcal R\rangle}$, assign distinct
indices to its generators and impose just the substituted relators.
Denote the resulting quotients by $G(P),N_d(P)$, using one or all
leaves in the cover. Then
\begin{equation}\label{eq:area}
 \copyeq{delta_(G(P))(n) equivalent to n + bar(delta_P)(n), delta_(N_d(P))(n) equivalent to n + bar(delta_P)(n) for d >= 3, delta_(N_2(P))(n) equivalent to n^2 + bar(delta_P)(n).}
 {\begin{aligned}
 \delta_{G(P)}(n)&\simeq n+\bar\delta_P(n),\\
 \delta_{N_d(P)}(n)&\simeq n+\bar\delta_P(n) &&(d\ge3),\\
 \delta_{N_2(P)}(n)&\simeq n^2+\bar\delta_P(n).
 \end{aligned}}
\end{equation}
\end{theorem}
The comparison constants may depend on the presentation, indices,
$k$ and degree. The closure in \eqref{eq:area} will come from placing
independent diagrams at distinct cosets. We make no assumption of
superadditivity for arbitrary Dehn functions.

\subsection{Markers of known orientation}
Number the $64$ sign strings of length eight beginning with $+$ and
ending with $-$ by their six middle bits, in increasing order. Put
\[
 M_l=(z x^{\sigma_1(l)})\cdots(z x^{\sigma_8(l)})z y .
\]
For $b=\beta_i$ divide $(k-66)b-576$ as evenly as possible into
$64$ parts $r_l$, giving any extra units to the first parts.
Every part is at least one. Replace just $V_i$ in \eqref{eq:binary} by
\begin{equation}\label{eq:marker}
 \copyeq{V_i = U_i (product_(l=1 to 64) (M_l U_i (zy)^(r_l))) U_i.}
 {V_i=U_i\left(\prod_{l=1}^{64} M_l U_i(zy)^{r_l}\right)U_i .}
\end{equation}
Its length is $2kb$, since the $66$ headers use $132b$
syllables and the $64$ markers use $1152$. The initial and terminal $U_i$ still have
$z$ following and $zy$ preceding them, respectively. Thus the
cancellation and decoding proof of Lemma~\ref{lem:binary} and
everything depending on it still apply.

In the modified leaf use \eqref{eq:S} with just the chosen indices.
Eliminating the $c_j$ gives a quotient of a free product of six
cyclic groups of order three and two copies of the group presented
by $P$, with new relators
\begin{equation}\label{eq:markerrel}
 \copyeq{D_j = V_j(X) a_j V_j(Y)^(-1).}
 {\mathcal D_j=V_j(X)\,a_j\,V_j(Y)^{-1}.}
\end{equation}
If $a_j$ represents the identity omit it. The factors embed by
\eqref{eq:S}. Measure lengths here in nontrivial free-product
syllables. Each relator is cyclically reduced of length $4kb$
or $4kb+1$.

\begin{lemma}\label{lem:pieces}
Two cyclic readings of \eqref{eq:markerrel}, including inverse
readings, agree syllable by syllable for less than $1/40$ of
each perimeter unless the relator, starting position and direction
are identical.
\end{lemma}
\begin{proof}
Each section $M_l U_i(zy)^{r_l}$ has length at most
$\Delta=(k-2)b/32+2$ by the choice of $r_l$. Between successive
sections there are at most $4b+1$ intervening letters even at the
joins. An arc longer than $2\Delta+4b+1$ therefore contains a whole
section, and $2\Delta+4b+1<4kb/40$ for $k\ge706$.

The run of nine $z$-types alternating with eight $x$-types occurs
only in a marker and is bounded by $y$-types. The alphabet specifies
the side of the relator. The first $x$ sign divided by the common
$z$ sign is positive in forward block order and negative in reverse
order. Thus one recovers the direction and then the simultaneous
sign change. The eight signs specify $l$. In forward order the part
after the terminal $y$ of the marker and before the next $z$ is
exactly $U_i$, with that next $z$ present since $r_l\ge1$.
It determines the index. This recovers the relator and a specified
position in it, hence the original starting position.
\end{proof}

\subsection{Controlling the sum of perimeters}
We give the diagram argument to keep track of the cost inside the
factors. In particular only exact syllable agreement is used in the
piece estimate. Compare small cancellation over free products as in
\cite[Section 1.1]{Steenbock}.

\begin{lemma}\label{lem:perimeters}
A null boundary of syllable length $n$ admits a proof in which the
sum of the perimeters of the faces \eqref{eq:markerrel} is at most
$3n$. For the remaining factor equalities each occurrence of a
syllable on the original boundary and on these faces need be used
at most once.
\end{lemma}
\begin{proof}
Connect a presentation space for each factor by its own interval to
a common point. A syllable goes out along the interval, around a
loop and back. Cyclically reduce the boundary in the free product.
The empty case is immediate and a single nonidentity syllable is
excluded by injectivity. Otherwise span it by a disc with $r$ holes
mapping to this space, each inner circle reading a relator or its
inverse. This is possible by cutting along conjugating paths in a
product of conjugates. Take $r$ minimal. We may assume $r\ge1$.

\emph{The incidence graph.}
Cut along transverse inverse images of the interval midpoints.
A circular cut either lets us discard holes or can itself be removed
by replacing the disc on the inside by a map into the interval.
Every remaining region is a disc. Indeed a region with several
boundary components would contain a simple closed curve separating
original boundary circles, since cut arcs have ends on those circles.
Its image lies in one factor space with a half interval or in the
central tree. The curve dies after imposing the relators, hence
already in the free product by injectivity of the factor. Capping
would discard holes, a contradiction.

Cap the $p=r+1$ boundary circles on a sphere and put a vertex
in each cap. Join each such vertex once per syllable to the vertex
of the corresponding factor region, in cyclic order. The remaining
central regions are discs, giving a connected bipartite plane graph.
Each factor vertex reads an identity in its factor and has degree at
least two. Consecutive syllables at a cap have different types, so
there are no digons. If $b$ factor vertices have degree two and $h$
have higher degrees with sum $D$, Euler's formula gives
\[
 2b+D\le2(p+b+h)-4,\qquad h\le2p-4,\qquad D\le6p-12.
\]

\emph{Exact matches.}
Suppress the bivalent factor vertices. Each suppressed vertex pairs
two inverse syllables. Collapse parallel edges bounding digons into
bands of consecutive matches. There are no monogons. A digon
involving a higher factor vertex would require adjacent syllables
of the same type, and collapsing a digon preserves the other face
lengths. For $p\ge3$ there are at most
$3(p+h)-6-D\le3p-6$ bands. For $p=2$ the boundary is conjugate to
one cyclically reduced relator or its inverse in the free product,
so the lengths agree and this case is immediate.

A band between two inner circles gives an agreement read in opposite
directions, as does a returning band on one circle. In the first case
a match at identical oriented positions of the same relator would
cancel the two holes. Indeed a path along the cutting arc at the
start of the matched syllable, extended at both ends back to the
central point, has trivial image relative to its endpoints. The
boundary of a neighborhood of the two holes and this path is then
null in the free product. In a returning band the two occurrences
are distinct. Thus each such band has length less than $1/40$
of each incident perimeter by Lemma~\ref{lem:pieces}.

\emph{Removing one circle.}
Over the inner circles count all incidences with higher vertices
and both ends of every inner-to-inner band. There are at most
$6p-12+2(3p-6)=12(r-1)$. Some circle of perimeter $s$ has at most
eleven. Its number $a$ of bivalent matches directly to the outside
therefore satisfies
\[
                 a\ge s-11s/40-11>2s/3,\qquad s\ge2824 .
\]
Use \emph{all} these matches, which need not be consecutive.
Each is a strip between inverse syllables whose two short sides
map to the central point after retracing the half intervals. Cut
off the strips and this inner circle. The first strip joins the
two boundary circles and the subsequent disjoint strips separate
the resulting planar surface. Each remaining piece has an outer
boundary and possibly holes. Counting also empty gaps, the sum of
its new outer lengths over all pieces is at most
$n+s-2a<n-s/3$ before reduction. Each outer boundary dies in the
quotient. Induction on $n$ and reinsertion of this face give total
perimeter at most $s+3(n-s/3)=3n$.

For the cost assertion retain a syllable formed by multiplication
as a concatenation of the original subwords until it vanishes.
Check a factor equality only on disappearance, including at the
cyclic seam. Each removed strip uses its two occurrences once, and
the remaining occurrences pass to disjoint new boundaries. Cutting
paths introduce no factor letters. This also handles initial
reduction and the single-hole case.
\end{proof}

With the finite presentations restored, even if a trivial $a_j$ has
been omitted it costs a fixed number of faces per use to put it back.
For initial length $n$ the total input length for all factor tests is
at most $4n$, since each new face carries at most one $P$-letter.
The order-three factors have linear filling cost. Thus the quotient
of the leaf before adjoining $v$ has Dehn function bounded by
$n+\bar\delta_P(n)$ up to $\copyeq{preceq}{\preceq}$. Adjoining $v$ preserves the
bound. We use here and below invariance under finite index. A
finite cover of a presentation complex has a finite maximal tree
to collapse. Lifting or projecting a disc preserves the number of
faces and the tree paths cost bounded length per letter.

\subsection{Adding areas at different positions}
For the reverse bound take $z_0$ the product of two generators
from different cyclic factors in $D_X$. Its distinct powers lie in
distinct left cosets of $B_L$, as is seen inside the leaf by folding
$X,Y$ onto $D$ and killing both copies of $B_L$. Take null words
$w_1,\ldots,w_q$ for $P$ and consider
\begin{equation}\label{eq:sumarea}
 \copyeq{product_(i=1 to q) (z_0^i W_k(w_i) z_0^(-i)).}
 {\prod_{i=1}^q z_0^i W_k(w_i) z_0^{-i}.}
\end{equation}
Combining adjacent powers gives length $O(q+\sum |w_i|)$.
In \eqref{eq:CL} write $z_0^i=z_i t_i f_i$ with distinct $t_i$.
Projection to the factor at $t_i$, transported back to $L$, gives
just an $\mathcal F$-conjugate of $w_i$. Each substituted face can
contribute to at most one such projection. Unused free letters can
be killed by a retraction. Thus even relative area is at least
$\sum_i\operatorname{Area}_{P}(w_i)$. Taking maximizing words of
length at most $n_i$ for every partition $\sum n_i\le n$ gives
$\copyeq{bar(delta_P) preceq delta_(H(P))}{\bar\delta_P\preceq\delta_{\mathscr H(P)}}$, where $\mathscr H(P)$
stands for the indicated quotient.

Let $A$ be the central vertex of the star. The upper bound for
the whole group is the sum of the superadditive closures for the
vertices, plus a linear function, up to comparison. Indeed include
each incident involution among the generators. Reduce along the
tree by replacing a syllable in an edge group by the identity or
one involution and moving it across. A length-$l$ replacement costs
at most the vertex Dehn function at $l+1$ plus a constant. At each
move a syllable disappears or two merge. Original letters are
consumed only once and at most one new letter is produced per move.
Hence the total length charged is linear. Projection of each leaf
onto its incident involution retracts the whole group to $A$, so
$\copyeq{delta_A preceq delta_(H(P))}{\delta_A\preceq\delta_{\mathscr H(P)}}$ by substituting in diagrams.
The center bounds proved next are linear or quadratic, so no
closure on this last lower bound is needed.

In fact $\bar\delta_A$ is a lower bound up to comparison for such
a star with an infinite-order element in a leaf. To see this,
project the Cayley graph separately onto each coset $V=gA$.
Fix the points of that coset. For $\mathcopy{hA\ne V}$, the initial edge of
the tree geodesic from $V$ to $hA$ specifies a two-point coset in
$V$. Send $h$ to a point chosen once for that edge. A central
letter projects to itself at its own vertex and to constant paths
elsewhere. For a leaf letter $h\to hs$, the two central vertices
coincide or are separated by just one leaf. The projections therefore
agree except possibly at those two vertices, where the difference
is at most one edge involution. Choose inverse paths on reversed
edges. Each defining face has bounded total area after all
projections, since a length-$l$ loop projects nontrivially at most
$2l$ times and each projected perimeter is at most $l$. Now use
\eqref{eq:sumarea} with central words in place of $W_k(w_i)$ and an
infinite-order leaf element for $z_0$. At $z_0^i A$ just the $i$th
word survives up to a retraced path. Summing gives the claim.

\subsection{Crossing the central edges}
We check hyperbolicity of $F_\infty$ and $F_d$ for $d\ge3$.
The vertex groups $\Pi_0$ and $T_d$ are virtually free.
Indeed $P_3$ is an HNN extension of $Q_8$ by an automorphism,
$\mathcopy{D_0=S_3*_{\langle v\rangle}S_3}$, and
$\mathcopy{T_d=\langle b_0\rangle*C_d}$. For a finite graph of finite groups
one can act freely at each vertex on a common finite set of size
divisible by all vertex orders. Match the free restrictions to
each edge along a spanning tree and use conjugating permutations
on the remaining edges. The kernel acts freely on the tree.
These vertex groups are hyperbolic with quasiconvex finitely
generated subgroups. For the latter assertion, in a finite-index
free subgroup the translates of a finite tree spanning the subgroup
generators give an invariant subtree with bounded orbit distance.

We apply the tree case of Martin--Osajda \cite[Theorem A]{MO}.
It suffices here that segments fixed pointwise by infinite groups
have bounded length. The actions are cocompact without inversions,
intervals in the tree are finite, and nonempty fixed sets are
subtrees. The small angle condition holds because each component
off a convex subtree has a single exit edge from that subtree.
All edge groups are finitely generated and quasiconvex at both ends.

Put $\mathcopy{H=\langle u,\nu\rangle}$. We first claim that for
$g\in\Pi_0\setminus H$ every nontrivial element of
$H\cap gHg^{-1}$ is conjugate in $H$ into $\mathcopy{\langle u\rangle}$ or
$\mathcopy{\langle\nu\rangle}$. In the tree of
$\mathcopy{P_3*_{\langle v\rangle}D_0}$ the orbit of the standard edge $e$
under $H$ is a subtree $Y$, since the two generators fix opposite
endpoints. Elements outside conjugates of the two cyclic factors
translate on this tree by the alternating normal form. An axis
in $Y\cap gY$ would give a common edge, reducing $g$ by multiplication
on the left and right by $H$ to $v$. At the $D_0$-end of $e$ the
incident edges in $Y,vY$ are respectively $u^j e,\bar u^j e$.
Only $e$ is common, by \eqref{eq:S3}. The axis cannot pass that
endpoint.

In the HNN tree for $F_\infty$ the two inclusions use $u$ and $u\nu$.
Nonzero powers of $u\nu$ translate in the preceding tree and cannot
be conjugated back into $H$ from outside $H$. Inside $H$ the pair
$u,u\nu$ is a free basis. Thus at the $u\nu$ end of an edge no
nontrivial stabilizer persists on passing to a different edge.
This rules out nontrivial pointwise stabilizers of three-edge paths.

For $d\ge3$, at the $T_d$ end the edge subgroup is
$\mathcopy{\langle b_0,b_1\rangle}$. A nonidentity element fixing two distinct
incident edges must be conjugate within their respective coordinates
to a power of $b_0$ in one and of $b_1$ in the other. Indeed
conjugation is a cyclic shift followed by free conjugation.
A zero shift is excluded by malnormality of the free factor.
Distinct shifts of $\{0,1\}$ intersect in at most one index.
Cyclically reduced conjugates agree up to cyclic permutation, so
only that shared letter can occur, with opposite index roles.
At the $\Pi_0$ end only the $b_0$ case can continue to another
edge by the claim, since $b_1=u\nu$ and its powers are distinguished
from the allowed powers already in $H_{\ab}$. No nonidentity
element can therefore persist across three successive internal
vertices of types $\Pi_0,T_d,\Pi_0$. A path of five edges contains
such a triple. This proves hyperbolicity in both cases. The resulting
linear filling bound also holds in the finite-index centers $B_d$.

\subsection{The plane in degree two}
In $T_2$ the shift interchanges $b_0,b_1$. The kernel has the form
\begin{equation}\label{eq:double}
 \copyeq{B_2 = Pi_0 *_H Pi_0^t, u^t = u nu, nu^t = nu^(-1).}
 {B_2=\Pi_0*_{H}\Pi_0^t,\qquad u^t=u\nu,\qquad \nu^t=\nu^{-1}.}
\end{equation}
The two formulas specify the gluing. The kernel tree quotient has
two copies of the $\Pi_0$ vertex joined through the free group
$\mathcopy{\langle b_0,b_1\rangle}$, and both edge maps to this middle group
are isomorphisms. The gluing preserves the symmetric generating list
$u,\nu,u\nu$ up to inversion. With the lengths of
Section~\ref{sec:small}, reductions of null words across the edge
need never increase length. Rewriting a syllable as a shortest edge
word and transferring it costs $O(n)$ per step by linear filling
in the vertex and bounded cost per edge letter. At most $n$ steps
are needed. This gives the quadratic upper bound.

For the lower bound let $w=v v^t$. Both involutions lie outside
the free group $H$ and commute with $\nu$, by \eqref{eq:double}.
The element $w$ translates by two on the tree, whereas $\nu$ fixes
the standard edge and its powers have length $|i|$ for $\nu^i$
by isometric amalgamation. Hence
\[
                         \copyeq{|nu^i w^j| comparable to |i|+|j|.}{|\nu^i w^j|\asymp |i|+|j|.}
\]
Tree displacement controls $|j|$, then the triangle inequality
controls $|i|$. Extend each coordinate $f$ of this lattice to the
Cayley graph by $\inf_p(f(p)+C\,d(p,\cdot))$ on vertices for a
Lipschitz constant $C$, and interpolate linearly on edges. For the
two resulting coordinates $X,Y$, the integral $\int X\,dY$ is
uniformly bounded in absolute value around each defining face,
by subtracting the initial value of $X$. Around a square of side
$l$ in the lattice the integral is $l^2+O(l)$ in positive
orientation. Replacing each generator path for one step of $\nu$
or $w$ by a straight segment costs bounded error with endpoints
fixed. Interior integrals cancel, giving the quadratic lower bound.
Together with the preceding estimates this proves
Theorem~\ref{thm:area}.

\section{Which degrees can kill the fundamental group?}\label{sec:trichotomy}

For the knots constructed by \eqref{eq:K}, killing the $d$th power
of the meridian does not kill the base when the two specified
elements freely generate. There is a general degree test even
without this freedom. Here and only in this section write $C_0=\Z$.

\begin{theorem}\label{thm:trichotomy}
Suppose a smooth $2$-knot has a presentation
\begin{equation}\label{eq:singleedge}
 \copyeq{G = <P,t | a^t = b>}
 {G=\langle P,t\mid a^t=b\rangle}
\end{equation}
with $t$ an actual meridian. Replace $P$ by its image and let $q$ be
the common order of $a,b$, writing $\copyeq{q = 0}{q=0}$ for infinite order.
Exactly one of the following occurs.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\copyeq{G = Z}{G=\Z}$ and $\copyeq{N_d = 1}{N_d=1}$ for all $d\ge2$.
\item $\copyeq{G != Z}{G\ne\Z}$ and $\copyeq{N_d = 1}{N_d=1}$ exactly for odd $d\ge2$. Here $\copyeq{q > 1}{q>1}$
is finite and $\copyeq{G'/G''}{G'/G''}$ is a nontrivial cyclic group of odd order
dividing $q$, with the meridian acting by inversion.
\item $\copyeq{G != Z}{G\ne\Z}$ and $\copyeq{N_d != 1}{N_d\ne1}$ for every $d\ge4$.
\end{enumerate}
In particular, for any fixed even $d\ge4$,
\begin{equation}\label{eq:even}
 \copyeq{pi_1 X_d(K) = 1 iff G(K) is infinite cyclic, for even d >= 4}
 {\pi_1 X_d(K)=1\quad\Longleftrightarrow\quad G(K)\cong\Z}.
\end{equation}
The threshold four is sharp even when the Alexander module vanishes.
\end{theorem}

The replacement in the statement is legitimate. With the image
as base the cyclic edge maps are injective, and the original and
new presentations give inverse maps on the generators. Being a
meridian in \eqref{eq:singleedge} is essential. A generator of
abelianization need not impose the right filling relation.

\subsection{Two arithmetic tests}
The homology sequence of the HNN extension, obtained by joining
the ends of an edge cylinder to $BP$, contains
\[
 0=H_2(G)\longrightarrow C_q
 \xrightarrow{\,b_*-a_*\,}P_{\ab}\longrightarrow
 G_{\ab}\longrightarrow\Z\longrightarrow0 .
\]
The last surjection is an isomorphism. Thus $P_{\ab}=C_q$ with
$[a]=r,[b]=r+1$ in a suitable coordinate. Also $ba^{-1}$ normally
generates $P$ since $t$ normally generates $G$. From the meridional
filling,
\begin{equation}\label{eq:ring}
 \copyeq{N_d = <P_i (i in Z/d) | b_i = a_(i+1)>, (N_d)_ab = C_(gcd(q,D_d)), D_d = |(r+1)^d - r^d|.}
 {N_d=\langle P_i\ (i\in\Z/d)\mid b_i=a_{i+1}\rangle,\qquad
 (N_d)_{\ab}=C_{\gcd(q,D_d)},\quad D_d=|(r+1)^d-r^d|.}
\end{equation}
Indeed adjoining the cyclic shift to this presentation recovers
$\mathcopy{G/\nc{t^d}}$. Before imposing $q$-torsion the cyclic relation
matrix has determinant of absolute value $D_d$ and cofactors of
absolute values $|r|^{d-1}, |r+1|^{d-1}$. The latter are coprime,
so only the final Smith factor can be nontrivial.

For finite $\copyeq{q > 1}{q>1}$ let $Q$ be the largest divisor of $q$ coprime to
$r(r+1)$. With $s$ denoting the shift and
$\Lambda=\Z[s,s^{-1}]$ the infinite chain gives
\[
\mathcopy{ G'/G''=\Lambda/(q,rs-(r+1))\cong C_Q.}
\]
On each primary component whose prime divides $r(r+1)$,
one coefficient is a unit and the other nilpotent,
so the relation is a Laurent unit. On the remaining components
$s$ acts by $\lambda=(r+1)/r$. If $Q>1$, the Farber--Levine pairing
\cite[p.~277, Theorem 14.3]{Hillman} is a nondegenerate invariant pairing
on this finite group. In the notation of that theorem the Alexander
module of the knot surgery equals that of the exterior by lifting
the attached $D^3\times S^1$ and its boundary to the infinite cyclic
cover and applying Mayer--Vietoris. Pairing a generator with itself
gives a value of order $Q$ in $\Q/\Z$, hence $\lambda^2=1$
modulo $Q$. As $\lambda-1$ is a unit, $\lambda=-1$. In particular
$Q$ is odd, and in all finite cases
\begin{equation}\label{eq:paritydegree}
 \copyeq{gcd(q,D_d) = 1 for odd d and Q for even d.}
 {\gcd(q,D_d)=
 \begin{cases}1 & d\text{ odd},\\ Q & d\text{ even}.\end{cases}}
\end{equation}

\subsection{The nonabelian test}
\begin{lemma}\label{lem:polygon}
If $\mathcopy{\langle a\rangle\cap\langle b\rangle=1}$ and the orders agree,
then for $d\ge4$ each vertex group in \eqref{eq:ring} embeds.
In fact the amalgam along any path of between two and $d-2$
consecutive vertices embeds.
\end{lemma}
\begin{proof}
For a path from $i$ to $j$ of at least two vertices the outside
groups $\mathcopy{\langle a_i\rangle,\langle b_j\rangle}$ generate their free
product inside the path amalgam. This follows for two vertices
from the intersection assumption and normal form. When adding a
vertex on the right, the old left group misses the old right group
by the result for the shorter path. The same normal form applies.
Now cut the cycle into the given path and its complementary path.
Identifying the two pairs of outside groups is a single
amalgamation over their free product. This gives \eqref{eq:ring}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trichotomy}, classification]
For $q=1$ normal generation gives $P=1$. For $\copyeq{q = 0}{q=0}$ and
$\mathcopy{r\notin\{0,-1\}}$ we have $D_d>1$ for every $d\ge2$.
For $r=0,-1$ one cyclic subgroup maps injectively into
abelianization and the other maps trivially. Apply
Lemma~\ref{lem:polygon}.

Suppose now that $\copyeq{q > 1}{q>1}$ is finite. We can ignore degrees with
$\gcd(q,D_d)>1$. The following process preserves the group
\eqref{eq:ring} simultaneously at all other degrees. Put
$\mathcopy{C=\langle a\rangle\cap\langle b\rangle}$, $c=|C|$, $f=q/c$.
If $c>1$, write $b^f=a^{fj}$ with $(j,c)=1$. Abelianization gives
$r+1\equiv jr\pmod c$, whence both $r,r+1$ are units modulo $c$.
For each degree under consideration $j^d-1$ is therefore a unit
modulo $c$. But $a_{i+1}^f=(a_i^f)^j$ in \eqref{eq:ring}, so all
$a_i^f$ die on going around the cycle.

Replace $P$ by $\mathcopy{P/\nc C}$. Its abelianization is exactly $C_f$
since $r$ is a unit modulo $c$. The two new orders divide $f$
but could differ. If their gcd is $e<f$, impose $a^e=b^e=1$.
These relations already hold in the cyclic presentation, since
each glued element is killed by both orders. The abelianization
becomes $C_e$ since $\gcd(f,er,e(r+1))=e$. Repeat with this reduced
bound until both orders equal the bound. Now return to the
intersection test. At each change the positive bound strictly
decreases, always dividing the original $q$. Normal generation
persists and $r,r+1$ still describe the images modulo the current
bound. Thus the initial coprimality test suffices throughout.
In particular the reductions of the base and its two orders depend
only on that base and the marked pair. One uses the same terminal
base for \emph{all} degrees passing the original test, including
$2$ and $3$ when applicable.

At termination either the two nontrivial cyclic groups intersect
trivially, so Lemma~\ref{lem:polygon} applies, or the base is
trivial. In the latter case the first intersection was nontrivial,
with $c\mid Q$, hence the original $Q>1$. Triviality of $N_d$ is
then equivalent to the original coprimality test for every $d\ge2$.
Equation~\eqref{eq:paritydegree} completes the classification.
\end{proof}

\subsection{Sharpness}
The unknot realizes (i). The two-twist spun trefoil realizes (ii)
by $P(2)=C_3\rtimes\Z$ with the meridian inverting a generator.
For (iii) take the Baumslag group \cite{Baumslag}
\begin{equation}\label{eq:Baum}
 \copyeq{G_B = <x,t | x^(x^t) = x^2>, P = <x,y | x^y = x^2>, (a,b) = (x,y).}
 {G_B=\langle x,t\mid x^{x^t}=x^2\rangle,\qquad
 P=\langle x,y\mid x^y=x^2\rangle,\quad (a,b)=(x,y).}
\end{equation}
In the connected sum of two copies of $S^1\times S^3$ do surgery
on $x^{-2}x^{x^t}$ and $t$, retaining the belt sphere for $t$.
Doing $t$ first leaves $x^{-1}$, giving the standard $\copyeq{S^4}{S^4}$ for
both framings by Section~\ref{sec:surgery}. The maps $x:z\mapsto z+1$,
$y:z\mapsto z/2$ show infinite orders and trivial intersection
of the cyclic subgroups. The base embeds and the group is nonabelian.
Here $r=0$ and the Alexander module is zero.

The groups \eqref{eq:ring} are the Higman groups
\[
\mathcopy{        H_d=\langle x_i\ (i\bmod d)\mid x_i^{x_{i+1}}=x_i^2\rangle .}
\]
They are nontrivial for $d\ge4$ by Lemma~\ref{lem:polygon}.
There are no nontrivial finite images \cite{Higman51}. Indeed in
such an image all generator orders $n_i$ are odd. For the smallest
prime $p$ dividing any order, say $p\mid n_i$, the order of $2$
modulo $p$ exceeds one and divides both $p-1$ and $n_{i+1}$,
an impossibility. For $d=2$ the two letters are opposite
commutators, hence inverse and then trivial.

For completeness the triangle collapse of Hirsch
\cite[p.~1]{Allcock} is short in these conventions. Write $u,v,w$
for the letters in order. Then $u^w=u w^{-1}$ and
\[
          (u^v)^w=(u^w)^{v^2}=u^4 v^2 w^{-1},\qquad
          (u^2)^w=u^2 w^{-3}.
\]
Thus $u^2v^2w^2=1$, and
$u^4=u^{v^2}=u^{w^{-2}}=u w^2$.
Now $u^3=w^2$ commutes with $w$, so $w=w^{u^3}=w^8$.
Cyclically all three seventh powers vanish, and
$u=u^{v^7}=u^{128}$ forces $u=1$ since $(7,127)=1$.
Hence $\copyeq{N_2 = N_3 = 1}{N_2=N_3=1}$ but $\copyeq{N_4 != 1}{N_4\ne1}$, proving sharpness. Simple
connectivity here does not assert smooth standardness.

If the actual base is supplied by a finite presentation, its
abelianization detects $q=1$. The promise that a decomposition
\eqref{eq:singleedge} exists is much weaker. The family of
Section~\ref{sec:one} always has one, using the trivial base in
the unknotted case. Deciding simple connectivity in degree four
on that family would decide the word problem in $W$.

\section{Ordinary covers of the branched covers}\label{sec:finiteimages}

Here the question is whether the closed manifold $X_d$ itself
has connected finite unbranched covers of degree greater than one.
Universality and integral homology do not decide this question.

\begin{theorem}\label{thm:alternatives}
There is a computable family of $2$-knots indexed by words $w$
such that $\copyeq{G' = G''}{G'=G''}$ and, for all finite $d\ge2$, $X_d$ is an integral
homology four-sphere with universal fundamental group. It is
undecidable which of the following two alternatives holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every $X_d$ has no proper connected finite cover. All finite
images of $G$ are cyclic.
\item Every $N_d$ maps onto a non-elementary virtually free group.
In particular the first Betti numbers of connected finite covers of
each $X_d$ are unbounded. The same quotient and unboundedness
conclusions hold for the knot exterior.
\end{enumerate}
For every computable positive integer bound $f(w)$ there is a word
in \textup{(ii)} for which, simultaneously for all $\copyeq{2 <= d <= infinity}{2\le d\le\infty}$,
\begin{equation}\label{eq:noGL}
 \copyeq{Hom(N_d,GL_j(R)) = {1} for 1 <= j <= f(w)}
 {\Hom(N_d,\GL_j(R))=\{1\}\qquad(1\le j\le f(w))}
\end{equation}
over every unital commutative ring $R$. Yet each of these groups
has an infinite image in integral matrices in some dimension.
\end{theorem}

\begin{proof}
By Bridson and Wilton \cite[Theorem 2.1]{BW} there is a fixed finitely
presented $P_*$ for which survival of an input word in some finite
image is undecidable. Take a finitely presented universal group $U_*$
with no proper finite-index subgroups by Bridson \cite[Theorem A]{Bri}.
Fix $\mathcopy{1\ne h\in U_*}$ and use
\[
\mathcopy{            B=P_* *U_* *\langle l\rangle,\qquad u=[wh,l].}
\]
Whatever $w$ represents, $\mathcopy{wh\ne1}$ in the free product. Thus $u$
has infinite order. Apply Theorem~\ref{thm:block} and
Lemma~\ref{lem:freepair} with $j(u)$, again denoted by $u$.
All $N_d$ are perfect and contain $U_*$, including when $w=1$.

If $w$ dies in every finite image, so do $u$ and then $\mu$ in
every finite image of $G$. Only $t$ remains. In fact a finite
image of any $N_d$, including $N_\infty$, kills $w,h$ in
\emph{each} copy and hence all the $u^{t^i}$. Apply \eqref{eq:diff}. A proper finite-index subgroup would yield a nontrivial finite
permutation image.
Thus (i) holds.

Otherwise take the regular action of a finite image detecting $w$,
extend by a fixed point, send $U_*$ to the identity and let $l$
exchange the new point with one moved by $w$. The element $u=l^w l$
becomes a three-cycle. Extend this representation to $H(B)$ by
Theorem~\ref{thm:block}. Choose the direct product option of that theorem. In the resulting
finite image $A$ we have
$\mathcopy{D=\langle u,v\rangle=C_3\times C_2}$. Form
\[
\mathcopy{ T=C_3(u)\times(Q_8\rtimes C_3(\mu)),\qquad
 V_d=\F_3^d\rtimes C_d(t),\qquad
 Y_d=A*_{D}T*_{\langle u,\mu\rangle} V_d .}
\]
Use the actions in \eqref{eq:twoactions}, with $v$ the central
quaternion involution. Keep the amalgam itself this time. In $V_d$
send $u,\mu$ to $e_0,e_1-e_0$, independent even for $d=2$ or
$3\mid d$. Then $u^t=u\mu$ and these maps give an epimorphism
$O_d\to Y_d$. Indeed $H(B)$ supplies $A$ and $P_V$ supplies
$Q_8\rtimes C_3$ in $T$, agreeing on $v$. The remaining factor
of $T$ is already supplied by $u$ in $A$, and $u,t$ generate
$V_d$. It respects projection
to $C_d$, so $N_d$ maps onto the index-$d$ kernel.

As in Section~\ref{sec:area}, let the vertex groups act freely on
one finite set, agreeing on the edges. For the free kernel $F$ of index
$I$, the quotient tree calculation gives
\[
 \frac{1-\rank F}{I}
  =\frac1{|A|}+\frac1{72}+\frac1{d3^d}-\frac16-\frac19
  \le\frac1{72}+\frac1{18}-\frac19=-\frac1{24}.
\]
Indeed each vertex or edge of order $m$ contributes $I/m$ lifts.
Thus $Y_d$ and its index-$d$ subgroup are non-elementary virtually
free. Pulling back finite-index free subgroups of arbitrarily high
rank proves (ii) and the undecidability assertion.

For the stronger statement, detection of a word of $P_*$ in
dimension $j$ over \emph{some} field is decidable. Introduce entries
of the generator matrices and their inverses, impose the defining
relations, and require an inverse for one entry of $w-I_j$,
trying the finitely many choices. For each integral polynomial
system search in parallel for a combination giving $1$ and for
a solution over a finite field. A proper ideal lies in a maximal
ideal with finite residue field. Indeed a field finitely generated
as a ring is finite by the weak Nullstellensatz in positive
characteristic. In characteristic zero it would be a number field
by the same lemma over $\Q$, whereas its ring generators lie in
the integers of that field with only finitely many primes inverted.
This also proves that detection over a field implies finite
detection for a finitely presented group.

If every finitely detectable $w$ could be detected within $f(w)$
dimensions, this finite list of tests would contradict
\cite[Theorem 2.1]{BW}. Choose a counterexample to that bound.
All field representations within the bound kill each conjugate
of $w$ and $h$ in its own copy of $P_*$ or $U_*$. Thus the
$u^{t^i}$ die and \eqref{eq:diff} proves triviality. For a general
$R$ reduce modulo each prime ideal and pass to the fraction field.
On each finitely generated copy of $\Pi$, the entries of the
generator matrices minus the identity generate a nilpotent ideal
$\mathfrak a$, since they are finitely many nilpotents.
The group $1+M_j(\mathfrak a)$ is nilpotent by the filtration by
powers of $\mathfrak a$. A nilpotent group with cyclic abelianization
is cyclic, since its second and third lower central terms coincide.
Consequently $u$ dies in each such copy as a commutator.
This argument uses no finite generation of $N_\infty$.

Finally induce an integral representation from a finite-index free
subgroup of the virtually free quotient, using an epimorphism to
$\Z$ followed by integral unipotent two-by-two matrices. Restriction
contains the original representation, so the image is infinite.
Use $N_\infty\twoheadrightarrow N_2$ in the infinite case.
\end{proof}

In particular a nontrivial connected finite cover would give
permutation matrices of its degree, so its least possible degree in
case (ii) also escapes any computable bound in the input,
simultaneously over all $X_d$. For one fixed degree one may take the
input bound to be any computable function of the size of the output
triangulation. Another consequence of Theorem~\ref{thm:block} alone
is that the group $\Pi(P_*)$ of a single $2$-knot has undecidable
membership in its finite residual. Apply the finite extension
assertion to the words of $P_*$.

\section{Prescribing standard covers and recognizing rotations}\label{sec:roots}

For any $K$ with standard Gluck twist, let $M(K)$ denote the
manifold obtained by replacing its tube by $S^1\times D^3$,
with core $t$. In $M(K)\#(S^1\times S^3)$, with new generator $s$,
use the two framed circles
\begin{equation}\label{eq:root}
 \copyeq{t^(-1) s^m, s.}
 {t^{-1}s^m,\qquad s .}
\end{equation}
Doing $s$ first gives the standard $\copyeq{S^4}{S^4}$ after the second surgery
in that order. Denote the belt sphere for $s$ by $K[m]$, $m\ge2$,
and use $K[1]=K$. This gives a marked meridian $s$ with
\[
\mathcopy{               G(K[m])=G(K)*_{t=s^m}\langle s\rangle .}
\]
If $K$ is unknotted, the words in \eqref{eq:root} form a basis
in the free group of rank two. Slides, inversion and exchange of
the two one-handles of a five-dimensional one-handlebody realize
the corresponding basis change on its boundary. Thus surgery on
the first leaves $S^1\times S^3$ with a generator for the second,
and $K[m]$ is unknotted.

\begin{proposition}\label{prop:root}
With $X_1=S^4$, $g=\gcd(m,d)$ and $\copyeq{e = d/g}{e=d/g}$,
\begin{equation}\label{eq:gcd}
 \copyeq{N_d(K[m]) = free product of gcd(m,d) copies of N_(d/gcd(m,d))(K)}
 {N_d(K[m])\cong\mathop{*}_{i=1}^g N_e(K)} .
\end{equation}
For $d\mid m$ the cover is diffeomorphic to the standard $\copyeq{S^4}{S^4}$.
\end{proposition}
\begin{proof}
After imposing $s^d=1$ we obtain
$\mathcopy{(G(K)/\nc{t^e})*_{C_e} C_d}$, since $t$ still has order $e$ by
its cyclic projection. The kernel of projection to $C_d$ has
quotient graph a star, one central vertex corresponding to $C_d$
and both the leaves and edges indexed by $\mathcopy{C_d/\langle s^m\rangle}$.
Its edge and central groups are trivial and its leaf groups are
copies of $N_e(K)$. This gives \eqref{eq:gcd}.

For smooth standardness when $d\mid m$, take the unbranched cover
after the first surgery of \eqref{eq:root}, then surger the single
lift of the second circle. This is the branched cover, by covering
the $S^1$ direction of its tube before filling with $D^2\times S^2$.
Before either surgery, the map to $C_d$ kills $G(K)$, so the cover
is a connected sum of the cyclic cover of $S^1\times S^3$ with
$d$ copies of $M(K)$ at the lifts of the sum ball. The first circle
has $d$ lifts of classes $t_i^{-1}S^{m/d}$ using the paths
$1,s,\ldots,s^{d-1}$, where $S=s^d$ is the lifted generator and
$t_i$ is in copy $i$. Surger $S$ first. This removes the cyclic
summand, leaving one inverse meridian per copy. Both meridional
framings give the standard sphere. This proves the smooth conclusion
directly.
\end{proof}

For \eqref{eq:Baum} this gives exactly the divisors of $2m$ or
$3m$ as the simply connected degrees, since $d/\gcd(m,d)$ must
be $1,2$ or $3$. Thus no finite collection of degrees gives the
test \eqref{eq:even} without the splitting hypothesis. On the
nontrivial side of Section~\ref{sec:one}, the standard degrees are
exactly the divisors of $m$. At every remaining degree each
nontrivial quotient has a nontrivial image of some free factor,
and the copy of $U$ is present in the full group. For the variant
of Theorem~\ref{thm:spectrum}, the unmarked spectrum is unchanged
at every such degree. Restriction to a surviving factor gives the
PA lower bound and retraction to one factor gives realization.

\begin{corollary}\label{cor:rotation}
For every fixed $d\ge2$ it is undecidable whether a semifree
orientation-preserving PL $C_d$-action on the standard $\copyeq{S^4}{S^4}$
is conjugate to the usual rotation, for PL or topological
conjugacy. This holds with standard quotient, a locally flat fixed
two-sphere, prescribed normal rotation and smooth models.
\end{corollary}
\begin{proof}
Use the family of Section~\ref{sec:one} and $m=d$. Take the deck
action. If $w=1$ this is the ordinary rotation. Otherwise the
complement of the fixed sphere has group
$\ker(G(K[d])\to C_d)$, before meridional filling. This group
contains $G(K)$, since the map kills it. More precisely there are
$d$ copies of $G(K)$ with their meridians identified to the same
$S=s^d$ by the star calculation before filling. Thus the complement
group contains a universal group although all its linear images are
cyclic. A linear action with this fixed set dimension would have
complement group $\Z$.

To obtain finite PL inputs, lift the triangulated exterior by
meridional exponent and extend over the tube by coning the circle
cover on every normal disc. Use a common subdivision for all the
finite translates and subdivide barycentrically. An identification
with a subdivision of the standard sphere can be found by enumeration
by Proposition~\ref{prop:root}. After transport take a common
invariant subdivision again. The construction does not require a
decision on $w$.
\end{proof}

Taking $m$ a common multiple works simultaneously for any prescribed
finite list of degrees. In particular even promising the standard
sphere at all those degrees does not make recognition of the
unknotted pair decidable.

\section{A criterion for preserving every finite branched cover}\label{sec:invisible}

We now allow nonregular covers. By a finite branched cover of a
$2$-knot we mean the completion of a finite cover of the exterior,
filling each boundary component by $S^2\times D^2$ with the local
degree specified by the meridian cycle. Cycles of length one are
allowed. The data to be preserved are the finite monodromies and
the oriented diffeomorphism types of the \emph{unmarked} total spaces.
Preserving the action or the embedded inverse image of the branch
set is a different assertion.

\subsection{A test knot}
Let $K_B$ have group and marked word
\begin{equation}\label{eq:BS}
 \copyeq{B = <a,t | (a^2)^t = a^3>, gamma = [a^t,a].}
 {B=\langle a,t\mid(a^2)^t=a^3\rangle,\qquad
        \gamma=[a^t,a].}
\end{equation}
In the connected sum of two copies of $S^1\times S^3$ use circles
$(a^2)^t a^{-3}$ and $t$, retaining the belt sphere for $t$.
Surgery on $t$ first leaves $a^{-1}$, so the knot and its standard
Gluck twist are realized as asserted. Also $a=(t^{a^2})^{-1}t$.
Normal form in this HNN extension shows that $B$ is torsion-free
and that $\gamma$ has translation length four in the tree. Indeed
$t^{-1}a^{-1}t a^{-1}t^{-1}at a$ is cyclically reduced as neither
pinch can involve exponent $\pm1$.

For every $d\ge1$,
\begin{equation}\label{eq:BSperiod}
 \copyeq{B / normal(t^d) = C_(3^d - 2^d) semidirect C_d, gamma maps to 1.}
 {B/\nc{t^d}=C_{3^d-2^d}\rtimes C_d,\qquad \gamma\mapsto1 .}
\end{equation}
The case $d=1$ gives the trivial group. Iteration gives
$(a^{2^d})^{t^d}=a^{3^d}$. Since $3^d-2^d$ is prime to six,
$t$ acts on $\mathcopy{\langle a\rangle}$ by the multiplier $3/2$. Conversely
this multiplier has $d$th power one modulo $3^d-2^d$, so the
semidirect product satisfies the presentation with the indicated
orders.

\subsection{Replacing a tube}
Let $A=G(K)$ with meridian $t$, and let $\alpha$ be represented by
a circle in the interior of the exterior $E(K)$. Remove its
$S^1\times D^3$ neighborhood and insert the exterior of a $2$-knot
$J$ with group $P$, matching the circle to the meridian $\mu$ of
$J$. Use the boundary identification from the product coordinates
with compatible orientations. This is the satellite operation of
\cite[Section 5]{HillmanSat}, see also \cite[Section 3]{BudHill}.
Suppose throughout that the Gluck twist of $J$ is standard.

In any smooth four-manifold a disjoint family of null-homotopic
circles can be moved into disjoint balls as standard circles, by
Section~\ref{sec:surgery}. In each ball the replacement returns a
ball relative to the boundary. Indeed cap by an outside standard
ball. The complement of the standard tube in $\copyeq{S^4}{S^4}$ is
$D^2\times S^2$, so the capped result is $\copyeq{S^4}{S^4}$ or the Gluck twist
according to the framing. In a standard sphere the parametrized
outside ball can be aligned with the original by an ambient isotopy,
shrinking its parametrization inside itself, straightening near an
interior point and using isotopy extension. Thus no assertion about
an arbitrary embedded $S^3$ in $\copyeq{S^4}{S^4}$ is required.

Consequently the ambient sphere stays standard since $\alpha$ dies
in $\copyeq{S^4}{S^4}$. This isotopy may cross $K$. The new pair, written
$K_\alpha[J]$, has group
\[
          A*_{\alpha=\mu} P\quad\text{if $\alpha$ has infinite order}.
\]
In general use the pushout, replacing $P$ by $\mathcopy{P/\nc{\mu^q}}$ for
finite order $q$ before amalgamating. There is a natural retraction
$p$ to $A$ by meridional exponent on $P$. In particular $A$ embeds, even in the finite-order case.
The retraction is induced by a map of pairs $f$, the identity
off the replaced piece. Extend the
prescribed circle coordinate over $E(J)$ using its integral
cohomology generator and a boundary collar, and extend the ball
coordinate by contractibility.

\begin{theorem}\label{thm:test}
For a fixed circle in $E(K)$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\copyeq{alpha in I(K) := intersection_(d>=1) normal_A(t^d)}{\alpha\in I(K):=\bigcap_{d\ge1}\nc{t^d}_A}$.
\item For every $J$ as above, restriction and pullback by $p$
identify the finite monodromies, and the natural lifts of $f$
on all corresponding finite branched covers are homotopic to
orientation-preserving diffeomorphisms.
\item With $\copyeq{J = K_B}{J=K_B}$ alone, the lifts to all cyclic branched covers
induce isomorphisms on fundamental groups.
\end{enumerate}
Use the pullback labeling in \textup{(ii)}. The resulting maps
between total spaces commute with maps of covers and deck
transformations. The homotopies to diffeomorphisms are individual.
No equivariant diffeomorphism is asserted.
\end{theorem}
\begin{proof}
Assume (i). In a finite image of the new knot group let $d$ be the order of $t$.
Then $\alpha$ dies, so $\mu$ dies and $P$ has trivial image.
Thus maps to all finite groups factor through $p$, respecting
transitivity, conjugation and maps of finite sets with action.

In the original cover the tube has trivial monodromy. Each lifted
core becomes null-homotopic after filling. In fact each conjugate
of $t^d$ lifts from every sheet to a closed path killed by filling,
since the local degree at the end of the conjugating path divides
$d$. This proves the assertion for the whole normal closure in
$A$, even for nonregular covers. The new total space is obtained
by replacing these tubes one sheet at a time. By the disjoint ball
argument it is diffeomorphic to the old one. The lift equal to the
canonical identification outside the tubes uses the same map $f$
on each copy, proving compatibility. After localizing the tubes,
the lifted map on each replacement ball agrees on the boundary
with the diffeomorphism and maps into the corresponding ball.
The two maps are homotopic relative to the boundary.

Condition (ii) implies (iii). If (i) fails, choose $d$ for which
$\alpha$ has order $\copyeq{q > 1}{q>1}$ or infinite order in $\mathcopy{A_d=A/\nc{t^d}}$.
With $s$ the meridian of the inserted $K_B$, the group after
imposing $t^d$ is
\[
\mathcopy{               A_d*_{\alpha=s}\big(B/\nc{s^q}\big),}
\]
omitting the extra relation if $q$ is infinite. The edge embeds
by the cyclic projection. The inserted $a$ survives, by
\eqref{eq:BSperiod} or by normal form, has cyclic exponent zero
and is killed by the retraction. Thus (iii) fails.
\end{proof}

\subsection{Computing the intersection}
Consider the affine image $\beta$ of $B$ with $a$ the unit
translation and right conjugation by $t$ multiplying translations
by $3/2$. Let $\psi(a)=a^2,\ \psi(t)=t$, the usual non-Hopfian
map \cite{Kaiser}. Then
\begin{equation}\label{eq:I}
 \copyeq{I(K_B) = intersection of all finite-index H in B = B'' = ker(beta) = union_(n>=1) ker(psi^n).}
 {I(K_B)=\bigcap_{[B:H]<\infty} H
        =B''=\ker\beta=\bigcup_{n\ge1}\ker\psi^n .}
\end{equation}
Indeed \eqref{eq:BSperiod} consists of finite metabelian groups,
and every finite image factors through one. The affine image is
residually finite. Separate a nonzero exponent cyclically or reduce
a nonzero translation modulo a prime avoiding six and the numerator.
In $\ker\beta$ shift a word by conjugation until it uses
$a_i=a^{t^i}$ with $0\le i\le l$. Its exponent sums satisfy
$\sum n_i(3/2)^i=0$. Multiplication by $2^l$ shows $n_l$ even if
$l>0$. Eliminate $n_l$ by $2a_l=3a_{l-1}$ in $\mathcopy{B'/B''}$ and iterate.
Thus the word belongs to $\mathcopy{B''}$. Also $\psi^l(a_i)=a^{2^{l-i}3^i}$
for these indices, so it is killed by this iterate. The reverse
inclusion follows since $\psi$ induces an injection of the affine
image. The map $\psi$ is onto since its image contains $a^2,a^3$,
and kills $\mathcopy{\gamma\ne1}$. Thus the kernels increase strictly and
$I(K_B)$ is not finitely normally generated. In contrast, in
Theorem~\ref{thm:main} the nonidentity elements of $U$ lie in the
finite residual but outside $I(K)$.

\subsection{Representations and local coefficients}
In Theorem~\ref{thm:test}(i) every finite-dimensional linear
representation over any field factors through $p$ as well.
Otherwise the nonidentity image of a word in its kernel could be
detected over a finite field, by the finite-system argument of
Theorem~\ref{thm:alternatives} applied to the new knot group.

\begin{proposition}\label{prop:coeff}
If $\mathcopy{P'}$ is perfect then $\ker p$ is perfect, and for any right
$\Z[A]$-module $M$ the exterior map induces
\[
 H_i(E(K_\alpha[J]);p^*M)\ \xrightarrow{\ \cong\ }\
 H_i(E(K);M)\qquad(i\ge0).
\]
If $A$ is residually solvable then $p$ realizes the maximal
residually solvable quotient.
\end{proposition}
\begin{proof}
Killing $\mathcopy{P'}$ leaves precisely $A$. The normal closure of a perfect
group is perfect, and all maps to solvable groups kill it. For
the homology claim, work on $E(J)$ over $\Lambda=\Z[z,z^{-1}]$
with the infinite cyclic cover. Absolute $H_1$ vanishes since
$\mathcopy{P'}$ is perfect. Relative to the boundary, $H_0,H_1$ both vanish
since its lift is connected. The first two surjections onto
cycles in the relative free complex split successively. Duality
therefore gives absolute $H_4=H_3=0$ and
\[
 H_2(E(J);\Lambda)\cong
  \overline{\Hom_\Lambda(H_2(E(J),\partial E(J);\Lambda),\Lambda)}.
\]
The bar reverses $z$. This group is torsion-free and has rank zero
by $\chi(E(J))=0$ and torsion of $H_0$, so it vanishes.
The map to $S^1\times D^3$ thus gives an acyclic mapping cone of
bounded free $\Lambda$-complexes. It is contractible by successive
splitting from below. Tensoring with $M$ via $z\mapsto\alpha$
needs no flatness. The map is the identity on the remaining piece
and the common boundary, so Mayer--Vietoris gives the assertion.
\end{proof}

\begin{corollary}\label{cor:fixed}
Recognition of the pair $(S^4,K_B)$ is undecidable even among
inputs with the same finite monodromies, all corresponding finite
branched total spaces diffeomorphic, the same finite-dimensional
representations over fields and isomorphisms on exterior homology
with every coefficient system pulled back from $B$. The input
groups can be generated by six elements or by thirty-two conjugates
of one meridian.
\end{corollary}
\begin{proof}
Insert $K(w)$ of Section~\ref{sec:one} at $\gamma$. If $w=1$
we insert the standard tube and the framing twist extends over it.
Otherwise the group contains a universal group by amalgamation.
In contrast $B$ is torsion-free with decidable word problem, by
the HNN normal form using divisibility by two and three. Thus even
abstract isomorphism to $B$, torsion-freeness and decidability of
the word problem separate the alternatives. A smooth identification
in the first case gives a PL identification, whereas the second
case excludes even a homeomorphism of pairs.

The inserted group needs at most five generators including its
meridian, which is already in $B$. For the meridional count use
Corollary~\ref{cor:rank}. Each of its sixteen meridians is a
conjugate of $\gamma$, a word in $t,t^{a^2}$. Include the unaltered
pair of letters for the unaltered meridian. This gives both bounds.
The reductions are effective by Section~\ref{sec:PL} using the fixed
tube for $\gamma$. Boundary parametrizations are part of the
construction.
\end{proof}

For each fixed $d\ge2$ this also obstructs deciding conjugacy to
the reference action on $X_d(K_B)$. A conjugacy induces a
homeomorphism of quotient pairs. In the positive case the
identification relative to the branch tube lifts. The common
manifold admits a finite PL identification by subdivision search.

\section{The complexity of identifying pairs with identical covers}\label{sec:ceer}

A computably enumerable equivalence relation is one whose related
pairs can be enumerated. Fix one such relation $\sim_*$ on the
nonnegative integers to which all the others reduce by computable
functions on individual inputs. For example take the disjoint sum
of the equivalence closures of all enumerable binary relations,
using a computable pairing function. Finite chains witness positive
instances. For background on this form of universality for word
problems see \cite[Section 2]{Nies}.

\begin{theorem}\label{thm:ceer}
For every fixed $m\ge1$ there is a computable family $L_i$ of
$2$-knots with universal exterior groups $G_i$ such that
\begin{equation}\label{eq:ceer}
 \copyeq{i equivalent to j iff (S^4,L_i) isomorphic to (S^4,L_j) iff G_i isomorphic to G_j iff G_i and G_j have isomorphic finite-index subgroups.}
 {\begin{aligned}
 i\sim_* j
 &\ \Longleftrightarrow\ (S^4,L_i)\cong(S^4,L_j)\\
 &\ \Longleftrightarrow\ G_i\cong G_j\\
 &\ \Longleftrightarrow\ G_i,G_j\text{ have isomorphic finite-index subgroups}.
 \end{aligned}}
\end{equation}
One can use oriented diffeomorphisms, PL homeomorphisms or arbitrary
homeomorphisms of pairs. The groups are unmarked. Each $L_i$ is
obtained by inserting the same exterior at a variable framed circle
in a fixed intermediate exterior.

The maps to the common reference $K_B[m]$ preserve all the data
of Theorem~\ref{thm:test}\textup{(ii)} and
Proposition~\ref{prop:coeff}, including the identifications of
field representations. The split maps to the reference group have
abstractly isomorphic kernels. With $\copyeq{g = gcd(d,m)}{g=\gcd(d,m)}$, $\copyeq{e = d/g}{e=d/g}$,
\begin{equation}\label{eq:covered}
 \copyeq{N_d(L_i) isomorphic to the free product of g copies of C_(3^e - 2^e).}
 {N_d(L_i)\cong\mathop{*}_{l=1}^g C_{3^e-2^e}.}
\end{equation}
The standard smooth sphere occurs exactly at $d\mid m$.
\end{theorem}

\subsection{Two properties that persist at finite index}
Put
\[
\mathcopy{  B_m=G(K_B[m])=B*_{t=b^m}\langle b\rangle,\qquad B_1=B .}
\]
These groups are torsion-free by the tree actions. They are
residually solvable. Indeed use the affine image $\beta_m$ with
$a$ unit translation and the right action of $b$ on translations
multiplication by $(3/2)^{1/m}$. Its kernel on $B$ acts freely on
the HNN tree since $\beta$ is injective on $\mathcopy{\langle a\rangle}$.
The kernel on $B_m$ is free by the amalgam tree, with trivial
edge groups and free vertex groups. Its derived series is normal
in $B_m$ and intersects trivially, by residual nilpotence of free
groups. For the latter, the power series calculation in
Theorem~\ref{thm:obstruction} separates each nonempty word after
finite truncation in a group of units with constant term one.
The affine image is metabelian, proving the assertion.

\begin{lemma}\label{lem:rootmark}
For any finite-index $H\le B_m$, $r\in B_m$ and $\mathcopy{k\ne0}$,
\begin{equation}\label{eq:rootmark}
 \copyeq{max {l >= 1 | z^l = r gamma^k r^(-1), z in H} = |k|.}
 {\max\{l\ge1\mid z^l=r\gamma^k r^{-1},\ z\in H\}=|k|.}
\end{equation}
Also, if $A,T\in B_m$ with $\mathcopy{A\ne1}$ and $(A^h)^T=A^j$ for
$0<h<j$, then neither lies in $\ker\beta_m$.
\end{lemma}
\begin{proof}
All conjugates of $\gamma$ lie in $H$ by the finite coset action,
since $b^d=1$ implies $t^d=1$. It suffices to bound roots in $B_m$.
For $m>1$, $\gamma^k$ fixes the $B$-vertex of the root amalgam
and no incident edge by its zero $b$-exponent. Every root commutes
with it and hence belongs to $B$. In $B$ all roots are in
$\ker\beta$, since the affine image is torsion-free. A nonidentity
element of this kernel has translation length at least four.
It has even length by the zero exponent condition, and a cyclically
reduced length-two word would have form $t^{-1}a^u t a^v$ with
$3u+2v=0$, forcing a pinch. Since $\gamma$ has length four this
proves \eqref{eq:rootmark}.

For the other assertion $A$ has zero $b$-exponent, and its translation
length must vanish. For $m>1$ it and its nonzero powers therefore
fix the same unique $B$-type vertex, also fixed by $T$. Conjugate
into $B$. In the HNN tree the same length argument puts $A$ in
a conjugate of $\mathcopy{\langle a\rangle}$. Its affine image is a nonzero
translation, and the multiplier of $T$ is $\mathcopy{j/h\ne1}$.
\end{proof}

\subsection{Recovering the inserted group}
Let $J_5$ be the five-twist spun trefoil and
$\mathcopy{P_5=P(5)=\Delta\rtimes\langle\mu_5\rangle}$, $\Delta=D(5)$.
We record the elementary facts needed about $\Delta$. It is perfect,
since the abelian recurrence in \eqref{eq:trefoil} has period six
and period five forces a constant, hence zero. It survives imposing
$\mu_5^5=1$. In this quotient, killing the central $c^3$ of
\eqref{eq:central} gives a quotient of the finite triangle group
$(5,3,2)$ on $a,c$ with $(ac)^2=1$. For finiteness one may use
the spherical triangles obtained by subdividing each face of an
icosahedron by its center and edge midpoints. The reflections act
simply transitively on the $120$ chambers, with relations from
backtracking and circuits about vertices by simple connectivity
of the dual cellulation. The even subgroup is the indicated
triangle group, using products with one common reflection.
Thus $\mathcopy{\langle c^3\rangle}$ has finite index. If infinite it would
have a nonzero transfer from the quotient group, impossible since
that group has finite abelianization. Indeed for right coset
representatives $r_i$, writing $r_i g=z_i r_{\pi(i)}$ gives
a homomorphism $g\mapsto\prod z_i$ taking $c^3$ to its index power.
Consequently $\Delta$ is finite.

It contains an element of order ten. In \eqref{eq:braid} send
$\mathcopy{a,a'}$ respectively to
$\copyeq{[[1,1],[0,1]]}{\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)}$ and
$\copyeq{[[1,0],[-1,1]]}{\left(\begin{smallmatrix}1&0\\-1&1\end{smallmatrix}\right)}$ over
$\F_5$. The braid and fifth-power relations hold, and $u_0$ maps to
$\copyeq{[[1,1],[1,2]]}{\left(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\right)}$,
which is $-I$ plus a nonzero square-zero matrix. It has order ten,
so some power of $u_0$ has order ten in $\Delta$.

Fix one nontrivial example $J_U$ from Section~\ref{sec:one}, with
group $P$, meridian $\mu$ and universal HNN base. In $P$ every
nonidentity finite subgroup fixes a unique vertex of the HNN tree,
since the edge groups are infinite cyclic. Its normalizer lies in
that vertex group, hence in $\mathcopy{P'}$. In $P_5$ there is just one maximal
finite subgroup, $\Delta$, and its normalizer is all of $P_5$.

Here is a first use of the distinction. Insert copies of $J_5$
in $K_B$ along disjoint circles $\gamma^k$ for a finite multiset
of positive integers $k$, and optionally $J_U$ at another copy of
$\gamma$. Every conclusion about preservation holds. The multiset
can be read off from the abstract group. In fact $p$ onto $B$ is
intrinsic as the maximal residually solvable quotient. For each
conjugacy class of maximal nontrivial finite subgroups take the image
of its normalizer. Discard trivial images. Each finite subgroup fixes
just one leaf vertex, by torsion-freeness of $B$ and the edges.
Hence the retained images are precisely the conjugates of
$\mathcopy{\langle\gamma^k\rangle}$ from the separate $P_5$ leaves, once per
leaf orbit. Apply \eqref{eq:rootmark} to their generators. This
proves uniqueness, without asserting an algorithm for arbitrary
presentations. Even at fixed multiset the insertion of the variable
$K(w)$ of Corollary~\ref{cor:fixed} separates bounded orders of
finite subgroups from unbounded ones.

\subsection{Synchronizing the letters}
Use the perfect universal group $U_*$ of \cite{Bri}. Inside it
take a computable list of words $x_i$ with $x_i=x_j$ exactly for
$i\sim_*j$. Indeed
$\mathcopy{\langle x_i\mid x_i=x_j\ (i\sim_*j)\rangle}$ is free on the
equivalence classes. Apply the effective word substitution at the
start of Section~\ref{sec:one} and embed the resulting finitely
presented group in $U_*$. Put
\[
 T=(U_*\times U_*)\rtimes C_2(\sigma),\qquad w_i=\sigma^{(x_i,1)}
\]
with $\sigma$ interchanging the factors. These are nonidentity
involutions and $w_i=w_j$ exactly for $i\sim_*j$. The finitely
presented group $T$ embeds in the base of $P$, hence in $\mathcopy{P'}$.

For generators $g_l$ of $U_*$, take $\sigma$ and its conjugates by
$(g_l,1)$ and $(g_l g_h,1)$. They generate $T$ since products give
$(g,g^{-1})$ for all the listed $g$, and the three terms for
$g_l,g_h,g_lg_h$ give $(1,[g_l,g_h])$ by multiplying the first two
and the inverse of the third. The second projection of these products
is onto. Hence they contain $\mathcopy{1\times U_*'}$ by normal generation
of the commutator subgroup. Use perfectness and interchange.

The group $T$ fixes a vertex whenever it acts on a simplicial tree
without inversions, a case of \cite{CK}. Indeed, if one factor has
a translating element, the other centralizes it and acts by
translations on its axis, necessarily trivially by perfectness.
The other factor then has a fixed vertex and so does its conjugate,
a contradiction. When all elements of a factor are elliptic, the
fixed subtrees of its finite generating set intersect pairwise,
since otherwise a product translates. The Helly property for
subtrees gives a common vertex. Project a fixed vertex of one
factor to the fixed subtree of the other. Commutativity gives a
common fixed subtree, on which the interchange also fixes a vertex.

Write $v_1,\ldots,v_{q-1}$ for the fixed generating involutions,
with $q\ge3$. Choose $M>2q$ and put $s=q(q+1)/2$. Make two
successive insertions, the first at $\gamma^M$ and the second
at $\alpha_i$ below, with the same $m$ throughout. Set
\begin{equation}\label{eq:circles}
 \copyeq{Gamma = B_m *_C P, C = <gamma^M> = <mu>, v_(i,k) = v_k (k < q), v_(i,q) = w_i, alpha_i = product_(k=1 to q) (gamma^k v_(i,k)), G_i = Gamma *_(alpha_i=mu_5) P_5.}
 {\begin{aligned}
 \Gamma&=B_m*_{C}P,\qquad
        C=\langle\gamma^M\rangle=\langle\mu\rangle,\\
 v_{i,k}&=v_k\ (k<q),\qquad v_{i,q}=w_i,\qquad
 \alpha_i=\prod_{k=1}^q\gamma^k v_{i,k},\\
 G_i&=\Gamma*_{\alpha_i=\mu_5}P_5.
 \end{aligned}}
\end{equation}
The projection to $B_m$ takes $\alpha_i$ to $\gamma^s$, so the
edge is infinite cyclic. In every quotient imposing $b^d=1$
the element $\gamma$ vanishes and with it the inserted $P$.
Thus $\alpha_i$ also vanishes. By Theorem~\ref{thm:test} at each
step, \eqref{eq:BSperiod} and Proposition~\ref{prop:root} this proves
the covering assertions of Theorem~\ref{thm:ceer}, including
\eqref{eq:covered}. Both insertions have perfect derived groups,
so Proposition~\ref{prop:coeff} applies consecutively.

Choose the framing of the last circle coherently. Remove a point outside
the intermediate knot and the chosen loops and trivialize the ambient
tangent bundle in the resulting $\R^4$. Use the normal framing for which the full
frame, starting with the positive tangent, is null-homotopic in
$SO(4)$. There is exactly one such class since
$\pi_1 SO(3)\to\pi_1 SO(4)$ is an isomorphism. It is preserved
under isotopy. Thus $i\sim_*j$ gives framed isotopy in the fixed
exterior and hence an oriented diffeomorphism of pairs, identical
near the branch tube.

Here are details of effectivity with this framing. One may fix
based immersed loops for the finite alphabet and its inverses with
a common tangent and compatible full frames at the basepoint.
Use the trivial frame class on each. Concatenation and small general
position perturbation preserve the class. More explicitly, fix a
smooth semialgebraic model of the intermediate pair in this chart
near the loops, using a sufficiently close polynomial approximation
of a fixed parametrization of its knot in a sphere chart. Smooth
embeddings of the compact sphere are stable under small $C^1$
perturbations. Enumerate rational polynomial embeddings of
$S^1\times D^3$ disjoint from the knot, testing full rank and
injectivity by real closed field decision \cite{BPR}. Use the tangent and
three normal-coordinate derivatives at the core, before
orthonormalization. Enumerate polynomial extensions of this frame
matrix over the disc with positive determinant. If it extends
continuously, extend smoothly agreeing with the prescribed
polynomial in a collar, then approximate the difference divided
by $1-x^2-y^2$ and multiply back. This supplies a polynomial
witness with the exact boundary. Approximation of a sufficiently
thin smooth tube gives candidates. The required word can be checked
by enumerating positive witnesses of free homotopy in the exterior,
using compatible triangulations. These searches run in parallel,
without testing whether two input words are equal. The framing
criterion is unchanged by moving the omitted point, since the
tangent trivializations on the overlap differ by a map on a
simply connected space.

\subsection{What an abstract isomorphism detects}
For both successive retractions in \eqref{eq:circles} take their
composite $p$ to $B_m$. Its kernel has the abstract description
\begin{equation}\label{eq:samekernel}
 \copyeq{ker(p) isomorphic to (free product over B_m/<gamma^M> of P') * (free product over B_m/<gamma^s> of Delta).}
 {\ker p\cong
 \left(\mathop{*}_{B_m/\langle\gamma^M\rangle}P'\right)
 *\left(\mathop{*}_{B_m/\langle\gamma^s\rangle}\Delta\right).}
\end{equation}
Indeed at each step the quotient of the tree by this kernel is
a star with one central vertex, since the central group surjects
onto $B_m$ and the leaf and its edge have the same image. Edge
stabilizers for the kernel are trivial. In particular the kernel is
perfect and is independent of $i$ as an abstract group. No assertion
is made that the actions on it coincide.

Every finite-index subgroup is $p^{-1}(H)$ for some finite-index
$H\le B_m$ by the finite coset action. Its maximal residually solvable
quotient is $H$ by \eqref{eq:samekernel}. Write
$\widetilde\Gamma=p^{-1}(H)\cap\Gamma$. For representatives $r$ of
$H\backslash B_m$ the subgroup $p^{-1}(H)$ is a star joining
$\widetilde\Gamma$ to $rP_5r^{-1}$ along
$\mathcopy{\langle r\alpha_i r^{-1}\rangle}$. In turn $\widetilde\Gamma$
is a star joining $H$ to $rPr^{-1}$ along $rCr^{-1}$. This follows
by the same orbit calculation, since vertices and edges off the
center act trivially on the cosets.

Exactly the classes of $r\Delta r^{-1}$ are maximal nontrivial
finite subgroups with normalizer having nontrivial image in $H$.
Their normalizers are the corresponding $rP_5r^{-1}$. This follows
from the unique fixed vertex argument above, including the normalizer
calculation in $P$. Killing the normal closure of these finite
subgroups recovers $\widetilde\Gamma$ since $P_5/\Delta$ is generated
freely by the meridian. The normalizer images recover the conjugacy
classes of the cyclic groups generated by $r\alpha_i r^{-1}$.

This already suffices for a simpler fixed-target example. In
\eqref{eq:circles} take $m=1,M=3$ and replace the last circle by
$\alpha=\gamma^2 w$ for a variable word in an embedded copy of $W$
in the base of $P$. The same proof gives \eqref{eq:samekernel}
with $s=2$. In the full group there is just one distinguished
finite subgroup up to conjugacy. Upon killing it normally the
normalizer recovers $\mathcopy{\langle\alpha\rangle}$ up to conjugacy.
Its generator is a square for $w=1$. Otherwise
$\mathcopy{\gamma^2\notin\langle\gamma^3\rangle}$ and
$\mathcopy{w\notin\langle\mu\rangle}$, so $\alpha$ has translation length two
in the tree of $\Gamma$ and cannot be a square, as positive
translation lengths are even. Thus recognition of a fixed pair
remains undecidable when both groups contain a universal group
and both inserted exteriors are fixed.

\subsection{Recovering the order of the letters}
Return to \eqref{eq:circles}. Suppose finite-index subgroups of
$G_i,G_j$ are isomorphic. By the preceding recovery this induces
an isomorphism $\omega$ of the corresponding intermediate subgroups
and an isomorphism $\mathcopy{\bar\omega:H\to H'}$ on their maximal residually
solvable quotients. After conjugating the two subgroups separately
by coset representatives we can use $\alpha_i,\alpha_j$ themselves.
More explicitly, choose one of the recovered cyclic subgroups
on the source side and its image on the target side. Conjugation
by the corresponding $r^{-1}$ on each side replaces $H,H'$ by
conjugate finite-index subgroups of $B_m$. Inner conjugacy in
the intermediate target is harmless. An isomorphism onto the
recovered infinite cyclic subgroup sends a generator to a generator,
so the exponent must be a sign. In particular
\begin{equation}\label{eq:conj}
 \copyeq{omega(alpha_i) is conjugate in Gamma to alpha_j^epsilon, epsilon = +/-1.}
 {\omega(\alpha_i)\ \text{is conjugate in }\Gamma
                     \text{ to }\alpha_j^\varepsilon,\qquad
             \varepsilon=\pm1 .}
\end{equation}

First $\omega(H)$ fixes a $B_m$-vertex of the tree of $\Gamma$.
Choose $n>0$ so that $a^n,b^{mn}$ lie in the normal core of $H$
in $B_m$. For every $g\in B_m$ set
\[
 A_g=g a^n g^{-1},\qquad T_g=g b^{mn}g^{-1},\qquad
                  (A_g^{2^n})^{T_g}=A_g^{3^n}.
\]
Apply Lemma~\ref{lem:rootmark} to their images under $\bar\omega$.
Neither image nor a nonzero power dies under $\beta_m$, whereas
every $P$-vertex group dies under $\beta_m p$. The length relation
makes $\omega(A_g)$ elliptic, so it and all its nonzero powers have
the same unique fixed $B_m$-vertex. Then $\omega(T_g)$ fixes that
vertex, also uniquely. Multiplication of $g$ on the right by
$a^{\pm1}$ leaves $A_g$ unchanged and by $b^{\pm1}$ leaves $T_g$
unchanged. Thus the vertex is independent of $g$. Left translation
by $H$ permutes this family under conjugation, proving the claim.

Conjugate the target so that $\omega(H)\le B_m$. Projection is
the identity there, so $\omega(H)$ has finite index in $B_m$.
Write $c=\omega(\gamma)$. For $1\le k\le q$, the element $c^k$
fixes just the standard $B_m$-vertex. Otherwise it lies in a
$B_m$-conjugate of $C$. Its maximal root order inside $\omega(H)$
would then be at least $M$, by \eqref{eq:rootmark}, whereas inside
$H$ the maximal root order of $\gamma^k$ is $k$. All of $T$
belongs to the domain since $\mathcopy{T\le P'}$. Its image fixes a vertex,
necessarily of $P$-type since $B_m$ is torsion-free. Each nontrivial
involution in the word fixes just that vertex.

If the distance between the two fixed vertices is $l$, the
translation length of $\omega(\alpha_i)$ is $2ql$. Indeed concatenate
the segment between the vertices translated by successive prefixes.
At each turn the incident edge moves since the letter fixes just one
vertex. The periodic extension is a line. Equation~\eqref{eq:conj}
gives $l=1$. A further conjugation by $B_m$ puts $\omega(T)$ in
$P$, hence in $\mathcopy{P'}$ since it is generated by involutions.

Align the two axes in \eqref{eq:conj}. Starting at a standard edge,
each axis has consecutive edges obtained by applying the successive
prefixes. After a cyclic shift matching vertex types, compare the
letters $a_l,b_l$ of the two readings, using the inverse reading
on the right if required. The difference between matching prefixes
is in the edge stabilizer, giving
\[
             a_l=d_{l-1} b_l d_l^{-1},\qquad
             d_l\in C,\qquad d_{2q}=d_0 .
\]
For example, choose $d_0$ taking the initial edge of the second
reading to that of the first and conjugating the period element
accordingly. If $A_l,B_l$ are the two length-$l$ prefixes, then
$d_l=A_l^{-1}d_0 B_l$ fixes the initial edge, and
$A_{2q}=d_0 B_{2q}d_0^{-1}$ gives the last equality.
At every $B_m$ letter it follows that
$\mathcopy{c^k=\gamma^{\varepsilon k'+Mz}}$ for $\mathcopy{1\le k,k'\le q}$ and
$z\in\Z$. Compare maximal roots in $\omega(H)$, where
\eqref{eq:rootmark} still applies. Then
$\mathcopy{k=|\varepsilon k'+Mz|}$, forcing $\mathcopy{z=0,\ k=k'}$ since $M>2q$.
The cyclic list $1,\ldots,q$ with $q\ge3$ admits no reversed
match and no nonidentity shift. It follows that $\varepsilon=1$
and $c=\gamma$ from the letter with $k=1$. Thus $d_{l-1}=d_l$
on the two sides of each $B_m$ letter. This holds at the $P$ letters as well
by exponent in $P_{\ab}$, since $C\to P_{\ab}$ is an isomorphism.

One element $d_0$ therefore conjugates every $v_k$ to its image
and $w_j$ to $\omega(w_i)$. The fixed $v_k$ generate $T$, so
$\omega(w_i)=d_0 w_i d_0^{-1}$. This forces $w_i=w_j$, hence
$i\sim_*j$. This completes the proof of Theorem~\ref{thm:ceer}.
In particular distinct classes have no homotopy equivalent connected
finite covers of their exteriors. The equivalence on these inputs
is itself enumerable, for one can enumerate inverse maps of the
finite presentations together with proofs of the required equalities.

\begin{corollary}\label{cor:equiv}
For fixed $d\ge2$, every computably enumerable equivalence relation
reduces simultaneously to conjugacy of semifree $C_d$-actions on
$\copyeq{S^4}{S^4}$, to equivalence of their fixed-sphere pairs, and to abstract
commensurability of the groups of their fixed-set complements.
The actions have standard quotient and are equivariantly homotopy
equivalent to one reference action.
\end{corollary}
\begin{proof}
Take $d\mid m$. The deck actions are on standard spheres. In the
positive case the identification is fixed near the branch set, so
lifts respecting the rotation. In the negative case the exterior
groups upstairs have index $d$ in the respective $G_i$, so cannot
be commensurable. The natural map upstairs is a homotopy equivalence
on the underlying spaces by Theorem~\ref{thm:test} and is identical
on the fixed sets of all nontrivial subgroups in branch coordinates.
It is an equivariant homotopy equivalence by the equivariant
Whitehead theorem. Indeed after equivariant cellular approximation
one uses the mapping cylinder, extending a deformation over each
orbit of cells $C_d/H\times D^j$ by the ordinary relative extension
on $H$-fixed points. This argument applies to the entire spaces,
without implying a homotopy equivalence on their free loci.
\end{proof}

\section{A boundary version for contractible manifolds}\label{sec:fill}

The preceding action problems detect the complement of a fixed
sphere. For reflections the distinction can remain entirely on
the boundary even with contractible complementary components.

\subsection{A single standard target}
We recall two facts about smooth integral homology four-spheres
$\Sigma$. Each bounds a contractible smooth five-manifold.
For this dimensional case of the homology sphere filling theorem
\cite{Kervaire} see Davis \cite[Lemma 2.3(2) and the case $k=4$
in its proof]{Davis}. In dimension four the surgery is performed
inside a framed bounding five-manifold. No change of the given
boundary by a homotopy sphere is needed. For a finite PL input with such
a realization we can find a contractible PL filling $W$ effectively.
Enumerate finite complexes with subdivision certificates for manifold
links and for the prescribed boundary. Test integral acyclicity by
matrices and search concurrently for proofs killing the finitely
many fundamental group generators. Simple connectivity and
acyclicity imply contractibility by Hurewicz and Whitehead.
Existence is what guarantees termination.

For such $W$, $W\times[0,1]$ is a PL ball. Its boundary is the
double, simply connected by van Kampen, so apply
\cite[Theorem N]{Smale} in dimension six. In higher dimensions the
same conclusion for contractible $W$ with connected boundary follows
by deleting an interior ball from the product and applying the
simply connected PL $h$-cobordism theorem \cite{RS}. The resulting
cobordism is simply connected and both boundary inclusions are
homology equivalences by duality. A PL identification of the product
with a ball can again be found by subdivision search.

If $\Sigma$ is the standard PL $\copyeq{S^4}{S^4}$, cap $W$ by a standard
five-ball. This is a PL homotopy five-sphere, topologically standard
by \cite[Theorem B]{Smale} and PL standard by
\cite[p.~318, Theorem 5.4]{KS} since $H^3(S^5;\Z/2)=0$. The cap
is a collared PL ball, with a cone triangulation collapsing to
an interior point. Regular
neighborhood uniqueness \cite{RS} identifies it with a small ball
up to ambient isotopy, so $W$ itself is a PL ball.

\begin{corollary}\label{cor:ref}
Recognition of the five-ball among compact contractible PL
five-manifolds is undecidable, even with a PL ball identification
of the product with an interval supplied. So is recognition of
$\R^5$ for their interiors, or of the equatorial reflection on
$S^5$ for the involutions induced on the boundaries of the products
by interval reversal. Both PL and topological recognition have
these conclusions.
\end{corollary}
\begin{proof}
Use $\Sigma=X_2(K(w))$ in Section~\ref{sec:one}. In the positive
case the preceding ball argument applies and product reversal
gives the usual reflection. Otherwise $\pi_1\Sigma$ is universal,
so $W$ cannot be a topological ball. The end is collared with
nontrivial stable fundamental group, ruling out $\R^5$. On the
boundary of the product the fixed set is $\partial W\times\{1/2\}$
and the two closed sides are copies of $W$ with extra collars.
Thus even the fixed set is not a topological sphere. The action
extends over the ball with contractible fixed set. Using
Theorem~\ref{thm:spectrum} for the original family gives in the
negative case the stated PA spectrum for nontrivial quotients of
the fixed-set group.
\end{proof}

\subsection{Varying the two inputs}
\begin{theorem}\label{thm:fill}
For each fixed $n\ge4$ there are effectively given compact
contractible $(n+1)$-manifolds $W_i$ with smooth models and PL
identifications of $W_i\times[0,1]$ with the standard ball.
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $i\sim_*j$.
\item $\pi_1\partial W_i\cong\pi_1\partial W_j$.
\item The boundaries are homeomorphic.
\item The manifolds are homeomorphic.
\item Their interiors are homeomorphic.
\item The boundary involutions of interval reversal on $S^{n+1}$
are conjugate.
\end{enumerate}
One may use PL or topological equivalence throughout.
Every boundary group is universal, has maximal finite quotient
$\Delta$, and all its linear representations over fields in finite
dimension factor through $\Delta$. Every interior becomes
$\R^{n+2}$ upon taking its product with $\R$.
\end{theorem}

\begin{proof}
Start with $n=4$. Take the connected sum $\Sigma$ of a double
cover as in Theorem~\ref{thm:main}, of group $A$, with an integral
homology four-sphere of group $\Delta$. For the latter, the
fivefold cyclic branched cover of the classical trefoil has group
$\Delta$ by \eqref{eq:braid} with the fifth power of the meridian
killed and then taking the cyclic kernel. It is a homology
three-sphere by perfectness. Remove a ball, cross with $D^2$ and
take the boundary. Van Kampen kills the extra circle without
changing $\Delta$ and duality gives the required homology.
Fix a single smooth contractible filling $W$ of $\Sigma$ as above,
and let $D=\Delta*A$.

Use the group $T$ and list of Section~\ref{sec:ceer} in $A$, repeating
fixed generators so $q$ is odd and at least five. For $z\in\Delta$
of order ten let
\begin{equation}\label{eq:eta}
 \copyeq{f_1 = z, f_2 = z^4, f_k = z^5 (3 <= k <= q), eta_i = product_(k=1 to q) (f_k v_(i,k)) in D.}
 {f_1=z,\qquad f_2=z^4,\qquad f_k=z^5\ (3\le k\le q),\qquad
             \eta_i=\prod_{k=1}^q f_k v_{i,k}\in D .}
\end{equation}
This cyclically reduced word has length $2q$ and projects to
$z^{5(q-1)}=1$ in $\Delta$. The cyclic order list $10,5,2,\ldots,2$
of the $\Delta$ letters has no proper period and no reversed match.

Glue $E(J_5)\times[0,1]$ to $W$ by identifying one hemisphere
of its side, $S^1\times D^2\times[0,1]$, with a tube
$S^1\times D^3$ for $\eta_i$ in $\Sigma$. Round corners.
Use the unique spin structure of the oriented homology sphere
($H^1,H^2$ vanish with mod-two coefficients). Choose the normal
framing for which the full frame loop lifts closed to the spin
bundle. As before, exactly one class works and it is preserved
by isotopy. For this fixed $\Sigma$ and a finite alphabet, fix
a spin-compatible trivialization over the graph of based loops
and use concatenation and perturbation as in Section~\ref{sec:ceer}.
Only a fixed neighborhood of the finite graph needs coordinates.
Thus equivalent words give framed isotopic circles and the isotopy
extends over a collar, identifying the resulting $W_i$.

The attaching region maps to the inserted piece by an integral
homology equivalence and normally generates its group. Thus
$W_i$ is simply connected and acyclic, hence contractible.
The other hemisphere joins two copies of the exterior along a
meridional cylinder. Van Kampen gives
\begin{equation}\label{eq:boundary}
 \copyeq{Q = P_5 *_(<mu_5>) P_5, F_i = pi_1(boundary W_i) = D *_(eta_i=mu_5) Q.}
 {Q=P_5*_{\langle\mu_5\rangle} P_5,\qquad
 F_i=\pi_1\partial W_i=D*_{\eta_i=\mu_5} Q .}
\end{equation}
All edge maps are injective, since $\eta_i$ has infinite order
and $Q$ has a projection to $\Z$ taking $\mu_5$ to one.
Every finite or finite-dimensional linear image kills $A$, hence
$\eta_i$ and both copies of $P_5$. Projection onto $\Delta$ is
defined, proving the image assertions. The factor $A$ embeds.

We prove that the abstract group still determines the input
class. In the free product tree of $D$, the axis stabilizer of
$\eta_i$ is exactly $\mathcopy{\langle\eta_i\rangle}$. Its orientation-preserving
part acts faithfully by translations because the edge stabilizers
are trivial. A shorter positive translation would make the cyclic
word a proper power up to conjugacy, excluded by its order list.
A reversal would conjugate $\eta_i$ to its inverse, also excluded.
Thus $\mathcopy{\langle\eta_i\rangle}$ is malnormal in $D$ by uniqueness of
the axis of every nonzero power. In the outer tree of
\eqref{eq:boundary} the fixed subtree of $\eta_i$ contains exactly
one $Q$-vertex. Two such vertices would force two distinct fixed
edges incident to one $D$-vertex. Every root preserves this subtree
and belongs to $Q$, where the projection to $\Z$ excludes a proper
root.

Let $\phi:F_i\to F_j$ be an isomorphism. Both $\phi(\Delta)$ and
$\phi(T)$ fix vertices in the outer tree, by finiteness and the
fixed-point property respectively. Neither can be in a conjugate
of $Q$. The first injects into the maximal finite quotient whereas
$Q$ dies there. The second, if in $Q$, would fix a vertex in the
tree of $Q$, and hence lie in a conjugate of $P_5$. Since its
abelianization is finite it would lie in the finite kernel $\Delta$,
although $T$ is infinite. The two vertices are thus of $D$-type.
Each specified letter fixes just its vertex by torsion-freeness of
edge groups. If the two vertices differed, $\phi(\eta_i)$ would
translate by the segment argument of Section~\ref{sec:ceer}. But
$\eta_i$ normalizes a nontrivial finite subgroup in one copy of
$P_5$, whose image has a unique fixed vertex. This is impossible.
After conjugation both groups are in $D$.

In the free product tree of $D$, $\phi(\Delta)$ is a conjugate of
$\Delta$ by the finite quotient and order, and $\phi(T)$ is contained
in a conjugate of $A$ by its fixed-point property and infinitude.
Their vertices are at distance $r\ge1$ and $\phi(\eta_i)$ translates
by $2qr$. If it were not conjugate in $D$ into $\mathcopy{\langle\eta_j\rangle}$,
it would fix only the standard $D$-vertex of the outer tree. The
finite subgroup it normalizes would then be in $D$. But a nontrivial
finite subgroup in the free product fixes a unique vertex, whose
stabilizer cannot contain a translation. Hence $\phi(\eta_i)$ is
conjugate in $D$ to a nonzero power of $\eta_j$. The exponent is
$\pm1$ by the root argument, so $r=1$. Align these adjacent vertices.
Cyclic normal form and the order list force the positive direction
and zero shift. With trivial edge stabilizers every fixed $v_k$ is
fixed and $w_i$ goes to $w_j$. Thus $w_i=w_j$ and $i\sim_*j$.

This proves (ii) implies (i), while (i) gives (iv) by the framed
construction. Boundary restriction gives (iii) and (ii), and
product reversal on the boundary has fixed set exactly $\partial W_i$.
An interior homeomorphism gives an isomorphism of the boundary
groups as well. Take nested cofinal collars alternately from each
end description. The composites of two successive inclusion maps
on fundamental groups are isomorphisms since they come from collars
of the same boundary. Thus the intermediate maps are isomorphisms,
up to changes of base path. The product ball gives the assertion
about crossing the interior with $\R$.

To raise $n$ by one, take $W_i\times S^1$ and attach $D^n\times D^2$
along $D^n\times S^1$ for a parametrized boundary disc. This kills
the circle and leaves an acyclic simply connected manifold.
The new boundary is the punctured old boundary times $S^1$ capped
by $S^{n-1}\times D^2$, preserving its group. In the positive case
oriented identifications can be adjusted to agree on the chosen
parametrized balls by isotopy. This inductively preserves the entire
argument.
\end{proof}

\section{The cost of untying a smooth sphere}\label{sec:cost}

For a smooth closed connected surface $F\subset\R^4$ let $r(F)$ be
its normal injectivity radius, $A(F)$ its area, and set
\[
 c(F)=\frac{\sqrt{A(F)}}{r(F)},\qquad
 L(F)=\inf_{F_t}\sup_{0\le t\le1} c(F_t).
\]
Here $F_0=F$, $F_1$ is a fixed standard representative and the
infimum is over smooth ambient isotopies. For spheres we take a
round sphere. Lishak and Nabutovsky \cite[Theorem 1.1]{LN} obtain
arbitrarily high fixed exponential towers for untying in this
metric. We give a computability bound with a quantifier over all
sufficiently large input budgets.

\begin{theorem}\label{thm:cost}
For every total computable $\copyeq{b: N -> N}{b:\N\to\N}$ and every sufficiently large
integer $N$ there is a smoothly unknotted $2$-sphere $F$ in $\R^4$
such that
\begin{equation}\label{eq:cost}
 \copyeq{c(F) <= N, L(F) > b(N)}
 {c(F)\le N,\qquad L(F)>b(N).}
\end{equation}
\end{theorem}

The argument uses only the dichotomy between smooth unknottedness
and a nonabelian group, as in \cite{Claude}. We give the effective
passage to the metric, since undecidability for triangulations alone
does not supply an algorithm on smooth inputs.

\subsection{Smooth inputs with computable upper bounds}

From the construction of Section~\ref{sec:one} keep the closed
manifold $M_w$ just before surgery on $t$, together with the
free homotopy class of this oriented circle. A finite PL
triangulation with an edge loop for this class is available by
Section~\ref{sec:PL}. It admits a smooth realization by surgery on
a sphere in $\copyeq{S^4}{S^4}$, is diffeomorphic to $S^1\times S^3$ if $w=1$,
and has nonabelian fundamental group otherwise. We can effectively
choose a polynomial embedding $P:S^2\to\R^4$ for which surgery on
the image, compactifying first, gives a manifold $M(P)$ PL
homeomorphic to $M_w$ by a map taking the new core to the class
of $t$ up to inversion. Keeping this marking will be important
for the nonorientable surfaces of Section~\ref{sec:ribbon}.

Indeed, enumerate rational polynomial vectors $P,B_1,B_2$ for which
\[
 (x,h)\longmapsto P(x)+h_1B_1(x)+h_2B_2(x)
 \quad (x\in S^2,\ |h|\le1)
\]
is injective with differential of rank four. These tests are
decidable over real closed fields. A smooth realization can be
moved off infinity and given a small normal frame, since the
self-intersection is zero. Extend to a neighborhood and approximate
in $C^1$ by rational polynomials. Embeddings of this compact
tube are open in $C^1$, so a straight-line isotopy gives the required
candidate. The framing on $\copyeq{S^2}{S^2}$ introduces no ambiguity since
$\pi_2(SO(2))=0$.

For each candidate, in parallel, search for compatible triangulations
of the exterior and $S^1\times D^3$ and a common subdivision with
$M_w$ after gluing. Require a finite witness that the image of
the core $S^1\times\{0\}$ is freely homotopic to $t$ or $t^{-1}$.
Use the product triangulation with the core a subcomplex and
enumerate edge-path moves. The geometric realization giving $M_w$
comes with that core. Isotopy of the tubular embeddings transports
it, and the PL identifications from smooth triangulation can be
chosen homotopic to the smooth ones. Thus the extra search still
terminates on at least one candidate. Here are details of the first search. Use
stereographic coordinates in the sphere and a fixed product
triangulation of the common boundary, obtained by radial projection
of polyhedral spheres and subdivision of products. Enumerate finite
complexes and semialgebraic simplex maps over the real algebraic
numbers. Agreement on faces, the prescribed boundary, a bijection
onto the required piece and $C^1$ regularity with full simplex rank
up to the faces are first-order tests, using the definitions of
limits and derivatives in the simplex planes. 

To see that the search succeeds, extend the boundary triangulation
smoothly \cite{Munkres}, subdividing so the boundary is a full
subcomplex. Approximate the simplex maps in ambient Euclidean
coordinates by Bernstein polynomials of the same degree, perturbing
the finitely many shared coefficients consistently to rational ones.
Convergence in $C^1$ follows by the finite-difference formula for
derivatives of Bernstein polynomials. On a simplex meeting the
boundary in a face $J$, let $h$ be the required correction on $J$.
Add
\[
 \copyeq{s^2 h((x_j/s)_(j in J)), s = sum_(j in J) x_j}{s^2 h\big((x_j/s)_{j\in J}\big),\qquad
 s=\sum_{j\in J}x_j}
\]
in barycentric coordinates, extended by zero at $s=0$. This
correction is compatible on all faces, is $C^1$ small and has
zero derivative at $s=0$. Use radial projection back to any sphere
factor. The formulas are semialgebraic with the prescribed boundary.

For clarity, in a boundary chart on each top simplex the old inward
coordinate is bounded below near $J$ by a positive multiple of $1-s$.
To see this, compare with distance to the full boundary. The original map and
its inverse are locally Lipschitz in the intrinsic metrics. For the
inverse, the derivatives of the simplex inverses are bounded, and
a short line segment in a half-ball chart admits the same Lipschitz
bound by chaining on a finite closed cover by the simplex images.
The piecewise linear function equal to zero on boundary vertices
and one on all others is Lipschitz and equals $1-s$ on the simplex.
This proves the bound also at corners. Hence the small perturbation
fixing the boundary stays inside. Composed with the old inverse in
these charts it differs from the identity by a Lipschitz-small map,
using the same finite closed cover. This proves local injectivity,
and compactness and uniform closeness give global injectivity.
Openness in the interior and compactness give surjectivity. Thus
the search finds compatible PL structures, which glue using collars.
By uniqueness of smoothings of a PL manifold in dimension four
\cite{HM}, a successful match makes $M(P)$ diffeomorphic to $M_w$.

If $w=1$, the core of the surgery on $P$ generates
$\pi_1(S^1\times S^3)$, by normal generation. It is therefore
isotopic to the product circle with one of the two orientations.
Reversing surgery gives the standard sphere for either framing.
In particular $P(S^2)$ bounds an embedded three-ball, which can be
pushed off infinity in its interior. Shrinking inside that ball and
straightening in a chart gives a smooth isotopy in $\R^4$.
In all cases van Kampen identifies the complement group with
$\pi_1 M_w$ and takes a meridian to $t$ up to conjugacy and
inversion. In particular for $w\ne1$ its quotient by the square
of this meridian contains $U$ by Theorem~\ref{thm:main}.
Finally an integer $X(F)\ge\max(1,c(F))$ for $F=P(S^2)$ is computable.
Bound first derivatives on the unit sphere to bound area and test
successively smaller rational normal radii for injectivity and
nonsingularity. These are again real closed field tests.

\subsection{A finite test for a geometric budget}

Write $r=r(F)$ and $A=A(F)$. The tube of radius $r/2$ has volume
at most $9\pi r^2 A/16$, since in every unit normal direction the
principal curvatures have absolute value at most $1/r$ by the
focal point criterion. Project onto a diameter direction.
Connectedness gives a three-ball of radius $r/2$ in each transverse
slice over an interval of length $\operatorname{diam}F$. Thus
\[
 \frac{\pi r^3}{6}\operatorname{diam}F\le\frac{9\pi r^2 A}{16},
 \qquad \operatorname{diam}F\le \tfrac{27}{8}c(F)^2r.
\]

Subtract coordinate minima and divide by the diameter. This
normalization into the unit box is continuous for the Hausdorff
metric. For a proposed integer budget $B\ge1$ put
\[
 \rho=(4\max\{B,X(F),X(F_*)\}^2)^{-1},\qquad \delta=\rho/1000,
\]
where $F_*$ is the target. Both normalized ends have normal radius
at least $\rho$, as does any normalized path of cost at most $B$.

Enumerate all nonempty subsets $S$ of a rational grid of mesh at
most $\delta/10$ in the unit box. Delete $S$ if some $x$ with
$\rho/4\le d(x,S)\le3\rho/4$ lies in the convex hull of its nearest
points in $S$. This is decidable. Join surviving vertices of Hausdorff
distance at most $4\delta$. Write $Y_a(S)=\{x\in\R^4:d(x,S)\ge a\}$.
For surviving vertices, inclusions as $a$ decreases in this band are
homotopy equivalences. Indeed, separate each $x$ strictly from the
convex hull to get a direction increasing squared distances to all
its nearest points. The same direction works nearby since $S$ is
finite. Patch the directions by a partition of unity. On the compact
band the one-sided derivative of the minimum along the resulting
flow is bounded below by a positive constant, since it is the minimum
of the active derivatives. Flowing to the higher level and stopping
there is a deformation retraction, with continuous hitting time by
the uniform lower bound.

For adjacent vertices we have
\[
\mathcopy{ Y_{.65\rho}(S)\subset Y_{.55\rho}(S')\subset
 Y_{.45\rho}(S)\subset Y_{.35\rho}(S').}
\]
Both two-step maps are equivalences. Thus the middle map induces
an isomorphism on fundamental groups based far outside the box.

A $\delta$-approximation $S$ of a normalized surface of radius
at least $\rho$ survives. For $x$ in the band let $p$ be its nearest
surface point, $d=|x-p|$, $u=(x-p)/d$. For any nearest grid point
$q\in S$ take a surface point $y$ within $\delta$ of $q$. The open
ball of radius $\rho$ centered at $p+\rho u$ misses the surface, so
\[
 (1-d/\rho)|y-p|^2\le |x-y|^2-d^2\le4\delta(d+\delta).
\]
Here $.249\rho\le d\le.751\rho$, so $|q-p|<.112\rho<d$.
It follows that $\mathcopy{\langle x-q,u\rangle>0}$ for every such $q$.
The same interlacing of four sets works between the surface and $S$,
using the normal tube on the surface side. Hence the group read
from $S$ is the complement group.

Test connectivity of any two $\delta$-approximations of the endpoints
in this finite graph. Such approximations are effective for our
inputs. A positive test implies $w=1$, since the two groups agree.
An isotopy of cost at most $B$ forces a positive test, by subdivision
in time and grid approximation. No bound on the number of subdivisions
or recognition of intermediate surfaces is needed.

\begin{proof}[Proof of Theorem~\ref{thm:cost}]
Replace $b$ by its nondecreasing computable majorant.
By the choice of $W$, we can compute words $w(e,m)$ trivial
exactly when machine $e$ halts on $(e,m)$. Let $F(e,m)$ be the
corresponding smooth input and put
\[
 N(e,m)=1+m+\max_{0\le j\le m} X(F(e,j)).
\]
Take an index $e_0$ of the machine which on $(e,m)$ runs the test
with $B=1+b(N(e,m+1))$ and halts exactly on a negative answer.
There is no circular input to the test. The words encode programs
syntactically, and $F(e,j)$ and its bound are produced without
executing the program encoded by the word.
For $e=e_0$ a positive answer would force $w(e_0,m)=1$, hence
halting, whereas the machine halts only on a negative answer.
Thus all the tests are negative and all the inputs $F(e_0,m)$ are
unknotted. Each has $L\ge B$. For any $N\ge N(e_0,0)$ take the unique
$m$ with $N(e_0,m)\le N<N(e_0,m+1)$. This proves both bounds.
\end{proof}

\section{Changing the branch surface}\label{sec:surface}

For a closed connected orientable surface $F$ of genus $g$ in $\copyeq{S^4}{S^4}$
let $X_d(F)$ denote the cyclic branched cover defined by the positive
meridian. We use the usual unknotted orientable surface in $S^3$,
and for a nonorientable surface we specify the signs of the standard
projective-plane summands. The latter signs fix the normal Euler
number.

\begin{proposition}\label{prop:standard}
For the standard orientable surface,
\[
 X_d(F)\cong\#^{g(d-1)}(S^2\times S^2)
\]
in the smooth category, taking the empty sum to be $\copyeq{S^4}{S^4}$.
For any smooth orientable $F$ for which $\pi_1 X_d(F)$ has no
nontrivial finite quotient, the integral homology and intersection
form of $X_d(F)$ are those of this sum.
\end{proposition}

\begin{proof}
Use the product picture
$(B^3\times S^1)\cup (S^2\times D^2)=S^4$ and take the product
of an unknotted circle in an equatorial disc of $B^3$ with $S^1$.
This is the standard torus in an equatorial $S^3$. The cyclic cover
of $B^3$ branched over the circle is $P_d$, a three-sphere minus $d$
open balls, by capping off first and lifting the cap. Hence the total
space is $\partial(P_d\times D^2)$. Write $P_d$ as a boundary
connected sum of $d-1$ copies of $S^2\times I$. This proves the
formula for one torus. Connected sum at branch points gives ordinary
connected sum upstairs, since the cover of a ball along a standard
disc is a ball and the sum can be made in product charts. The
standard sphere case follows from rotation in one complex coordinate.

Write $X=X_d(F)$. Its finitely generated abelianized group is zero
under the stated hypothesis. From $\chi(X)=2+2g(d-1)$, duality and
the universal coefficient theorem, $H_3(X)=0$ and $H_2(X)$ is free
of rank $2g(d-1)$. The tangent bundle off the ramification locus
is spin. By the Thom isomorphism, $w_2(X)$ is a multiple of the
dual of that locus. Take a Seifert hypersurface for $F$ by representing
the meridian class on the exterior by a circle-valued map, equal to
the angular projection on the boundary for a suitable normal framing,
and taking a regular fiber with its collar. The interior of this
hypersurface lifts in $d$ separate sheets, since a loop pushed to
one side has linking number zero. The closure of one sheet bounds
the ramification surface. Thus $w_2(X)=0$.

Push the interior of the Seifert hypersurface into $B^5$ and take
the analogous branched cover, using linking number with this
properly embedded oriented three-manifold. This bounds $X$ by an
oriented five-manifold $Y$. The kernel of $H_2(X;\Q)\to H_2(Y;\Q)$
equals its orthogonal complement by exactness and duality for the
pair. Its intersection with integral homology is primitive and
isotropic of half rank. Lift dual elements for a basis by
unimodularity. Their pairing matrix is $A+A^T$ for an integral $A$
because the form is even. Subtracting combinations of the isotropic
basis with these coefficients makes the lifts mutually orthogonal
and isotropic. This gives the claimed hyperbolic form.
\end{proof}

\begin{corollary}\label{cor:surface}
For each fixed standard surface type above, in any fixed closed
connected smooth four-manifold, recognition of a local standard
copy is undecidable in both the PL and topological categories.
For orientable types in $\copyeq{S^4}{S^4}$, one may promise either a standard
surface or simultaneous universality and absence of nontrivial
finite quotients in the groups of all connected finite branched
covers of degree at least two. The covers
have the same homology and form on both sides.
\end{corollary}

\begin{proof}
Take the local sum of the surface with the sphere of
Section~\ref{sec:one}. The complement groups in $\copyeq{S^4}{S^4}$ are amalgamated
at the meridian in the sense of a pushout. A standard torus contributes
just the infinite meridian group. A standard projective plane
contributes a cyclic group of order two generated by the meridian
\cite[Section 3]{Gordon}, so in the nonorientable case we get $O_2$.
This works for every choice of signs. Thus both negative groups
contain a universal subgroup. In the orientable case \eqref{eq:orbi}
still gives the cover group, since filling kills the lifted meridian
and introduces no generators. Proposition~\ref{prop:standard}
applies. Every transitive finite monodromy is cyclic since all
finite images of the knot group are cyclic. The meridian must
then act as a single cycle, accounting for all connected covers.
In an arbitrary fixed ambient manifold an additional
free factor, its fundamental group, occurs in both cases. The
Grushko rank formula distinguishes the groups even after adding
this factor, since the two groups before adding it have ranks one
and at least two. For a positive input the unknot bounds a smooth
three-ball which can be moved off the point at infinity. Thus the
unknotting can take place inside the local ball. The reduction is
effective by Section~\ref{sec:PL}.
\end{proof}

For orientable surfaces the basic undecidability in $\copyeq{S^4}{S^4}$ also
follows by the connected sum argument in \cite[Section 8]{Claude}.
The extra information here is supplied by the degree-two and higher
power quotients. In the next construction we keep a ribbon
presentation, at the expense of genus and of an additional input.

\section{Ribbon tori and ribbon surfaces of genus two}\label{sec:ribbon}

We isolate two dependencies in this section. We use the positive
sign of the two-relator theorem of MacManus and Vankov
\cite[Theorem 6.2]{MV}. Only the topological unknotting implication
for the torus uses Conway \cite[Theorem 1.1]{Conway}. Both are
preprint results. Neither enters the proof of
Theorem~\ref{thm:main}. For comparison, Gordon
\cite[Theorem 1.4]{Gordon} realizes a universal group with a
ribbon surface of genus $40$.

\begin{theorem}\label{thm:ribbon}
With the inputs just specified, the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Two unlinked spheres and two tubes suffice for a ribbon
torus with universal complement group.
\item There is an effective family of ribbon tori with eight spheres
and eight tubes for which it is undecidable whether the group is
infinite cyclic. In the cyclic case the torus is topologically
unknotted. Otherwise the complement and every cyclic branched
cover of degree at least two have universal groups.
\item There is such a family with eight spheres and nine tubes
in genus two, with smooth unknottedness in the cyclic case.
\end{enumerate}
For both families in \textup{(ii)} and \textup{(iii)}, in all cases
the finite branched covers have the standard homology and form and
their fundamental groups have no nontrivial finite quotients.
\end{theorem}

\subsection{A central word and a free subgroup}

Let $p=487$ and let $v$ be a word in a fixed finitely presented
universal group $U$. In the notation of \cite[Section 6]{MV}
there is an effective $\mathcopy{Z=Z_v(a,b)\in F(a,b)'}$ with
\begin{equation}\label{eq:mv}
 \copyeq{H_v = <a,b | (a^(p+1))^b = a^p, [Z,b] = 1>.}
 {H_v=\langle a,b\mid (a^{p+1})^b=a^p,\ [Z,b]=1\rangle .}
\end{equation}
If $v=1$ then $Z=1$ in $H_v$. Otherwise $Z$ has order
$n\ge p$, possibly infinite, and $H_v$ contains a central extension
of $U$. This makes $H_v$ universal \cite[Proposition 7.3]{MV}:
restrict to a finitely presented acyclic universal subgroup of $U$
\cite[Theorem A]{Bri}. The extension splits there by the vanishing
of the first two integral homology groups.

In both cases $Z$ is central in $H_v$. Indeed the word has the form
$[a,Y]^b E^{-1}$ with $Y=(a^{(p+1)/4})^b$ and
$\mathcopy{E\in\langle a,Y\rangle}$. Since $Y^4=a^p$, the latter subgroup
centralizes $a^p$ and its $b$-conjugate centralizes $(a^{p(p+1)})^b=a^{p^2}$.
Now $Z$ commutes with $a^{p^2}$ and with $b$, hence also with
$a^{(p+1)^2}$, by conjugating back twice. Coprimality gives the claim.

Set $c=ba^{-1}$ and $u=a^{-(p+1)}$. The first relation in
\eqref{eq:mv} is $c=b^u$. Thus with $a=c^{-1}b$ the presentation
has two meridians $b,c$ and two tube relations $c=b^u$, $b=b^Z$.
For a nonidentity input this proves (i). Here and below we use
oriented tubes between unlinked spheres. Choosing a path word for
the core gives precisely the conjugacy relation by van Kampen
\cite[Lemma 2.1]{Gordon}. The construction is effective by drawing
the paths in general position and thickening. The genus in a
connected presentation is the number of tubes minus the number of
spheres plus one.

Adjoin a generator $y$ and impose $y=Z^{yZ}$. Equivalently,
\[
 ZyZ=yZy,\qquad C=Zy,\quad D=C^3=(ZC)^2 .
\]
The equality of the two powers follows by cancelling $C$ on the
right and substituting $C=Zy$, and conversely. In particular $D$
commutes with $Z$. When $\mathcopy{v\ne1}$ the group obtained is
\[
\mathcopy{ K=H_v*_{\langle Z\rangle}
 \langle Z,C\mid (ZC)^2=C^3,\ Z^n=1\rangle ,}
\]
where a relation of infinite exponent is omitted.

We justify the amalgamation and the needed independence in the
second factor. Use the area construction of
\cite[proof of Proposition 7.8]{MV}. Take a hyperbolic triangle
$PQR$ of angles $\pi/n,\pi/2,\pi/3$, allowing an ideal vertex $P$.
For reflections $r_1,r_2,r_3$ in the sides $PQ,PR,QR$, the
orientation-preserving maps $s=r_1r_2$, $h=r_3r_1$, $k=hs$ have
orders $n,2,3$. Extend the group of these maps by the signed area
cocycle
\[
\mathcopy{ (g,\xi)(g',\eta)=(gg',\xi+\eta+
                  \operatorname{Area}(P,gP,gg'P)).}
\]
The four-point area identity proves associativity, including the
ideal case by limits, with repeated vertices giving zero. Then
$S=(s,0)$ and $J=(h,0)$ have the indicated orders, and
$V=JS=(k,0)$. The cube $V^3$ is a nonzero real translation in
the central factor, with signed area that of the nondegenerate
triangle $P,kP,k^2P$. Map $Z\mapsto S$, $C\mapsto V^2$.
Since $S=JV$, we have $(SV^2)^2=V^6$. Thus $D$ maps to a nonzero
central translation and $\mathcopy{\langle S\rangle}$ projects faithfully.
This proves $\mathcopy{\langle Z,D\rangle=C_n\times\Z}$, where $C_\infty=\Z$.
Since $b$ maps to $1$ in the infinite cyclic abelianization of $H_v$,
normal form gives
\begin{equation}\label{eq:ribbonfree}
 \copyeq{<b,D,Z> = F(b,D) x C_n in K.}
 {\langle b,D,Z\rangle=F(b,D)\times C_n \quad\text{in }K .}
\end{equation}

\subsection{The torus}

Use the group
\begin{equation}\label{eq:torus}
 \copyeq{Gamma_v = <a,b,y,t | (a^(p+1))^b = a^p, y = Z^(y Z), b = [t,D], t = t^Z>.}
 {\Gamma_v=\langle a,b,y,t\mid
 (a^{p+1})^b=a^p,\ y=Z^{yZ},\ b=[t,D],\ t=t^Z\rangle .}
\end{equation}
Both $t$ and $D$ commute with $Z$, so $[b,Z]=1$ follows.
When $v=1$, we get successively $Z=1$, $y=D=1$, $b=a=1$.
Otherwise \eqref{eq:torus} is the HNN extension of $K$ identifying
$(D,Z)$ with $(Db^{-1},Z)$ by conjugation by $t$.
The base injects even upon imposing $t^d=1$. Indeed, in
\eqref{eq:ribbonfree} replace the free basis by $D,Db^{-1}$.
Amalgamate $K$ along this direct product with
\[
 \copyeq{(F(B_i | i in Z/d) x C_n) semidirect C_d(t), B_i^t = B_(i+1), Z^t = Z,}{\big(F(B_i\mid i\in\Z/d)\times C_n\big)\rtimes C_d(t),
 \qquad B_i^t=B_{i+1},\quad Z^t=Z,}
\]
identifying $B_0=D$, $B_1=Db^{-1}$ and the two $Z$'s.
Eliminating the $B_i$ gives precisely the power quotient, as
in Lemma~\ref{lem:freepair}. The entire base is in the covering
kernel.

Here are the eight tubes. Let $M=(t,l,f,e)$, introduce a primed
copy $\mathcopy{M'}$, and set
\[
\mathcopy{ b=t^{-1}l,\quad c=f^{-1}e,\quad a=c^{-1}b,\qquad
 Z=\mathcal Z(M),\quad y=\mathcal Z(M'),\quad G=yZ ,}
\]
where $\mathcal Z$ is the word after these substitutions. Take
\begin{equation}\label{eq:eight}
 \copyeq{l = t^D, f = t^u, e = l^u, m' = m^G (m in M), t = t^Z.}
 {l=t^D,\qquad f=t^u,\qquad e=l^u,\qquad
 m'=m^G\quad(m\in M),\qquad t=t^Z .}
\end{equation}
Simultaneous conjugation gives $y=Z^G$, and the other substitutions
give $c=b^u$ and $b=[t,D]$. Conversely start in \eqref{eq:torus}
and define $l=tb$, $f=t^u$, $e=l^u$, $\mathcopy{m'=m^G}$. This recovers all
abbreviations and relations. The first seven edges are a tree.
Conway's theorem gives topological unknottedness in the cyclic case.

In a finite image the order of $a$ is prime to both $p$ and $p+1$:
equality of the orders of its two powers and coprimality imply this.
Thus $b$ normalizes $\mathcopy{\langle a\rangle}$, acting by $p/(p+1)$.
The element $Z$ lies in $\mathcopy{\langle a\rangle}$ since it is a commutator
word in $a,b$, and is fixed by $b$. Hence $Z=1$, giving only cyclic
images generated by $t$. The group $\mathcopy{\Gamma_v'}$ is perfect as well.
Indeed $a,b,y$ lie in the derived group, so $Z$ lies in its derived
group. Modulo this second derived group $y,D,b,a$ then vanish in
turn. Finally a nontrivial finite quotient of the covering kernel
would survive in the sense of having nontrivial image in a finite
quotient of the power quotient, by taking the core of its kernel.
This contradicts cyclicity. Proposition~\ref{prop:standard} applies.

\begin{proposition}\label{prop:hole}
For $\mathcopy{v\ne1}$ we have $H_2(\Gamma_v;\Z)\cong C_n$.
In particular this torus group cannot be a $2$-knot group.
\end{proposition}

\begin{proof}
In the presentation complex of \eqref{eq:torus} the first three
relators have independent unit exponent vectors on $a,y,b$.
The remaining cell gives the generator of the second homology,
represented by the commuting pair $Z,t$. Its image generates group
homology and factors through $C_n\times\Z$. For the reverse bound
use the HNN extension of $K\times C_n(k)$ given by
\[
 D^t=Db^{-1},\qquad Z^t=Zk,\qquad k^t=k .
\]
This identifies two copies of $\Z\times C_n\times C_n$ by an
isomorphism, so $k$ is central of exact order $n$. Killing it gives
$\Gamma_v$. Evaluating relators on the lifts takes values in
$\mathcopy{\langle k\rangle}$ and kills their commutators with the free group.
The Hopf formula therefore sends the class of $[Z,t]$ to $k$.
This proves the claim also for $n=\infty$. A sphere exterior has
zero second homology by Alexander duality, and maps onto the second
homology of its group.
\end{proof}

\subsection{A second handle and smooth cancellation}

Now fix a nonidentity input in \eqref{eq:mv} once and for all.
Retain $H,Z,K$ for these fixed groups and word. Fix an embedding
of $\mathcopy{U*\langle h\rangle}$ in $H$ by universality. For a variable
$v\in U$ set $j=[v,h]$, $W=[j,D]$. Replace the first tube in
\eqref{eq:eight} by $l=t^W$ and add $l=l^Z$. The two self-tubes
give $[b,Z]=1$ independently of the first tube. The same two-way
substitution now gives
\begin{equation}\label{eq:nine}
 \copyeq{<K,t | W^t = W b^(-1), Z^t = Z>.}
 {\langle K,t\mid W^t=Wb^{-1},\ Z^t=Z\rangle.}
\end{equation}

If $\mathcopy{v\ne1}$, each nonzero power of $j$ fails to commute with $h$
in the free product, so $\bar j$ has infinite order in
$\mathcopy{H/\langle Z\rangle}$. Restrict first to $\mathcopy{\langle H,D\rangle}$,
where $Z$ is central and the quotient by it is
$\mathcopy{(H/\langle Z\rangle)*\langle\bar D\rangle}$. In this free product
$\bar W,\bar b$ freely generate. Indeed, between successive
$\bar D$-syllables within a power of $\bar W$ a nonzero power of
$\bar j$ survives. At a junction containing $\bar b^k$, $\mathcopy{k\ne0}$,
the first-factor syllable survives by its exponent $k$ under the
map to $\Z$ killing $\bar j$. Use cyclically reduced words for
this check. Thus $\mathcopy{\langle W,b,Z\rangle=F(W,b)\times C_n}$ in $K$.
The preceding power-quotient argument applies to \eqref{eq:nine}
with $W$ in place of $D$. In finite images $Z=1$ as before,
so $y=D=W=1$, leaving only $t$. This gives all the negative
assertions and the homological conclusions.

Suppose $v=1$. We verify smooth unknottedness by describing the
paths of the tubes. With the other tubes attached, a tube core
may be replaced by a path homotopic rel ends in the exterior.
General position turns such a path homotopy into an isotopy,
fixed near the ends, as in Section~\ref{sec:surgery}. The oriented
thickening has no additional ambiguity along an interval with
fixed ends, since the oriented two-planes in the normal three-space form
$\copyeq{S^2}{S^2}$. See also \cite[Lemmas 3.3 and 3.5]{Kamada}. In this argument
the remaining surface need not be connected. Choose basing paths
and ports so that the empty-word connections used below form a
planar tree and local self-tubes on small spheres in a three-space.

\begin{enumerate}
\item Omitting the first tube leaves all relations of $K$ on the
abbreviations. Thus $W=1$ already in that exterior. Replace the
first tube by the empty-word connection $l=t$.
\item With either self-tube omitted we still have $l=t$, $e=f$,
so $a=b=1$ and $Z=1$. Replace both self-tubes successively by
local trivial tubes.
\item For the tube $f=t^u$, slide its $t$-end along the connection
to $l$ and then along the tube from $l$ to $e$. With paths read
from $f$, the new path word is $u\cdot1\cdot u^{-1}=1$. Here the
last path follows a push-off of the actual existing tube in the
opposite direction. Meridional turns at an end are absorbed by
moving around that port. We obtain the empty connection $f=e$.
With the tube $e=l^u$ omitted we now have $b=c=1$, so $u=1$
and this tube may also be straightened.
\item For each of the pairs $t,l$ and $f,e$, the two primed tubes
have the same word $G$. Slide one along the empty connection and
the other tube as above. This produces empty connections
$\mathcopy{t'=l'}$ and $\mathcopy{f'=e'}$. Thus $y=Z=1$ independently of the two remaining
primed connections. Straighten these last two.
\end{enumerate}
The resulting tree with two local handles proves (iii). This
finishes the proof of Theorem~\ref{thm:ribbon}.

There is a smaller version if one drops control of the covers.
Use only the four unprimed spheres, $l=t^j$, $f=t^u$, $e=l^u$ and
the two self-tubes. In the negative case $\mathcopy{\langle j,Z\rangle}$
and $\mathcopy{\langle jb^{-1},Z\rangle}$ are both $\Z\times C_n$, by the
noncentral powers of $j$ and the $b$-exponent, respectively.
Thus the HNN extension contains $H$. In the positive case the
first three steps above suffice. Trivial handles extend the smooth
examples to any genus $g\ge2$. The tori give the corresponding
topological examples for $g\ge1$. Adding standard projective
planes retains the negative examples by the degree-two argument,
giving nonorientable surfaces starting in genus five and three,
respectively, with the normal Euler numbers realized by these
particular sums.

\subsection{The geometric bound for surfaces with handles}

\begin{corollary}\label{cor:ribboncost}
The conclusion \eqref{eq:cost} holds for each fixed standard
surface type of Section~\ref{sec:surface}, with $F$ smoothly
isotopic to the corresponding standard $F_*$. With the input
\cite[Theorem 6.2]{MV}, in each orientable genus $g\ge2$ one
can require a ribbon presentation of $F$ from the family above.
One can also take the stated sums of the genus-two examples with
standard projective planes.
\end{corollary}
\begin{proof}
For the first assertion use the local sums of
Corollary~\ref{cor:surface}, in $\R^4$, with the polynomial
sphere of Section~\ref{sec:cost}. In the positive case make the
sum on a patch of the standard surface by inserting a punctured
unknot. This is isotopic to the original patch relative to its
collar. Indeed one may transport the small sum ball along an
unknotting and then align the two parametrized balls with their
surface discs by shrinking in adapted charts. The space of oriented
adapted frames with the chosen tangent and normal orientations is
connected. In the negative case an orientable local sum keeps the
noncyclic group. A projective-plane summand imposes the square of
the actual meridian. The marked search of Section~\ref{sec:cost}
therefore gives precisely $O_2$, which still contains $U$. For the ribbon assertion use
\eqref{eq:nine} with the halting words of Section~\ref{sec:cost}
embedded in $U$. The positive-case isotopies can avoid infinity,
by moving the point off the tracks of the surface and the end
models. A constant change of standard representative by a fixed
smooth isotopy adds only a fixed bound to the maximum cost.

We give the effectiveness details needed to apply the grid test
also to these inputs. Use fixed computable smooth models for the
elementary summands. For example one may approximate any fixed
smooth parametrization of a standard crosscap on the algebraic
model of $\R P^2$ by rational polynomials in the entries of the
orthogonal projection onto the line. Sufficiently close such
approximations are isotopic, and one choice suffices once and for
all. For the knots from tube diagrams, draw disjoint polygonal
paths for the words, going once around a transverse disc for each
letter with the indicated sign. Perturb rationally with ends
controlled, then round corners. For instance convolution near a
vertex with a compactly supported even smooth kernel preserves
the adjacent straight portions and gives a regular arc when
adjacent directions are not opposite. One can use a normalized
multiple of $\exp(-1/(1-t^2))$ on $|t|<1$, zero outside. Its
derivatives have effective bounds from exponential decay at
the endpoints. Frame each interval by orthonormalization on short
pieces and rotations at the ends. In flattened port coordinates,
attach thin round tubes and round the right angles in the radial
section in the same way. Use these operations also for the local
sums. They give finite overlapping charts with computable
derivatives through order two, including at the joins.

For precision about the choice of widths, try successively thinner
tubes and smaller roundings, interleaving the tests below. On small
convex chart patches bound second derivatives from above and the
least singular value of the differential away from zero by
subdivision. Taylor's estimate, after further shrinking, bounds
the chord below by a positive constant times parameter distance.
It gives a computable $C>0$ such that
\[
             |\operatorname{proj}_{N_p F}(q-p)|\le C|q-p|^2
\]
near the diagonal. Cover that diagonal by the interiors of these
patch products. On the remaining compact parameter pairs use
subdivision to certify a positive lower bound on chord length and
enlarge $C$. Only strict bounds are needed. The searches terminate
for sufficiently small widths by compactness and embeddedness.
Comparing squared distances shows that $p$ is the unique nearest
point on normal segments of length less than $1/(2C)$. First
derivative bounds control area and give finite Hausdorff
approximations. Thus the integers $X(F)$ and the samples needed in
Section~\ref{sec:cost} are available. The same negative-test
machine gives the conclusion for all sufficiently large $N$.
\end{proof}

\section{Squared relations in the double cover}\label{sec:square}

We turn to a constraint on killing a covering group. It is sensitive
to the marked action, even when the underlying group is a free
product of finite cyclic groups. Let
\[
\mathcopy{ P=*_{i=1}^n C_{d_i},\quad C_{d_i}=\langle a_i\rangle,\quad
 \psi(a_i)=a_i^{-1},\qquad \delta_x=x^{-1}\psi(x),}
\]
where the $d_i>1$ are odd. Call $x$ a chord. In $P\rtimes C_2(t)$
with action $\psi$, a commutator of two conjugate meridians becomes,
up to conjugacy or inversion, $(x^{-1}txt)^2=\delta_x^2$.
Its normal closure in $P$ is $\psi$-invariant. This is the
double-cover obstruction to reducing the group by finger moves
in Joseph, Klug, Ruppik and Schwartz \cite{Joseph} and
Jab\l onowski \cite[Theorem 8.7 and Section 11]{Jab}.

More precisely, the least number of these squares normally generating
$P$ is the square weight of \cite{Jab}. It bounds the Casson--Whitney
number from below when $P$ is an equivariant quotient of the
double branched cover group. One may use the spun connected sum of
the knots $T(2,d_i)$: spinning preserves the knot group and meridian,
and the double cover of each classical summand is a lens space with
cyclic group of order $d_i$ acted on by inversion. Equivalently,
the two meridians made involutions give the dihedral presentation
with their product of order $d_i$. The connected sum identifies
the meridians. For $k$ copies of the pair $3,5$ the stabilization
number is at most $k$ by Miyazaki's one-stabilization construction for the pair $3,5$,
as recalled in \cite[Section 5.2, proof of Theorem 1.3]{Joseph}. A lower bound of $k+2$ on the
unrestricted square weight would thus answer Question~4 of
\cite[Section 7]{Joseph} affirmatively.

Jab\l onowski conjectures square weight $n$ for arbitrary odd primes,
and treats, in particular, one short palindrome for three distinct
primes \cite[Conjecture 11.1 and Remark 11.3]{Jab}. We prove the
following restrictions. A syllable means a nonidentity element of
one factor in reduced form.
\begin{theorem}\label{thm:short}
Suppose $\delta_{x_1}^2,\ldots,\delta_{x_r}^2$ normally generate $P$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If each $x_j$ uses at most two factors or has at most three
syllables, then $\copyeq{r >= n}{r\ge n}$. This is sharp.
\item If $\copyeq{r < n}{r<n}$, at least two of the roots $\delta_{x_j}$ use at
least three factors even after cyclic reduction.
\item For $n\ge3$, two squares do not suffice
if the two chords have the form $a^i y a^j$, $a^k z a^l$ with
$a$ generating one fixed factor and $y,z$ in the product of the
others. There is no restriction on the exponents or the interior
lengths.
\end{enumerate}
\end{theorem}

We prove (i) here, (ii) in Section~\ref{sec:trace} and (iii) in
Section~\ref{sec:regular}. All three conclusions allow repeated and
composite odd orders. In particular, a reduction with fewer
than $2k$ moves in the example above requires a chord on at least
three factors with at least four syllables. Its root has length at
least seven, since exactly the central two syllables merge in a
nonempty $\delta_x$. These are necessary conditions. They do not
settle the unrestricted square weight or the geometric gap.

\subsection{A system of reflection equations}

On a complex vector space with basis $e,v_1,\ldots,v_n$ give the
basis vectors square one under a symmetric bilinear form. Put
$(e,v_i)=0$, $(v_i,v_j)=z_{ij}=z_{ji}$ for $\mathcopy{i\ne j}$.
Use a rotation by $2\pi/d_i$ in $e,v_i$ for $a_i$, fixing the
orthogonal complement. Only the individual planes need to be
nondegenerate. Write $R$ for this representation. The reflection
$T$ with normal $e$ implements $\psi$, so
\begin{equation}\label{eq:reflect}
 \copyeq{F_x = (e,R(x)e) = 0 implies R(delta_x^2) = 1.}
 {F_x=(e,R(x)e)=0\quad\Longrightarrow\quad R(\delta_x^2)=1.}
\end{equation}
Indeed the normals of $R(x)^{-1}TR(x)$ and $T$ are orthogonal.
For a syllable with label $i$ and angle $\theta$ write
$c=\cos\theta$, $s=\sin\theta$. Its action is
\[
 e\longmapsto ce+sv_i,\qquad
 w\longmapsto w+(c-1)(w,v_i)v_i-s(w,v_i)e\quad(w\perp e).
\]
For a reduced word with labels $i_1,\ldots,i_l$, $l\ge2$, the top
homogeneous term, indexing trigonometric factors by position, is
\begin{equation}\label{eq:topword}
 \copyeq{-s_1 s_l product_(h=2 to l-1) (c_h-1) product_(h=1 to l-1) z_(i_h i_(h+1)).}
 {-s_1s_l\prod_{h=2}^{l-1}(c_h-1)
              \prod_{h=1}^{l-1}z_{i_h i_{h+1}} .}
\end{equation}
Indeed to attain degree $l-1$ the current direction must be passed
to the next position at every step. The coefficient is nonzero by
oddness. For two labels this gives a nonconstant univariate
polynomial. For three distinct labels $i,j,k$ the equation is
\begin{equation}\label{eq:triple}
 \copyeq{Z = (1-c_2) X Y - s_2 v X - s_2 u Y + c_2 u v,}
 {Z=(1-c_2)XY-s_2 vX-s_2 uY+c_2uv ,}
\end{equation}
where $X=z_{ij}$, $Y=z_{jk}$, $Z=z_{ik}$, $u=c_1/s_1$, $v=c_3/s_3$.

Any two such equations on the same triple can be solved together.
For distinct middle labels fix the common input variable generically.
The determinant for the remaining two unknowns has a nonzero
quadratic term. For equal middle labels equate the right sides.
A nonconstant difference has a complex zero. If only constant terms
could differ, $c_2$ is the same, $s_2$ changes by at most a sign,
and the linear terms force the same sign change on both $u,v$.
Thus the constants coincide.

\begin{proof}[Proof of Theorem~\ref{thm:short}(i)]
Sharpness follows from $\delta_{a_i}^2=a_i^{-4}$. Suppose $\copyeq{r < n}{r<n}$
and choose a counterexample with $n$ minimal. Delete empty chords.
For every nonempty label set $S$,
\begin{equation}\label{eq:supportcount}
 \copyeq{count of j with support(x_j) contained in S <= |S|-1,}
 {\#\{j:\operatorname{supp}x_j\subset S\}\le |S|-1 ,}
\end{equation}
where containment includes equality. Otherwise project away the
factors in $S$. This commutes with $\psi$, and the remaining
chords still meet the length or support condition. The whole set
satisfies the bound by hypothesis. In particular no one-label
chord occurs.

Start with singleton blocks. Each block of size $m$ will have
$m-1$ satisfied equations and all its internal variables chosen.
All cross variables are free. By \eqref{eq:supportcount}, within any
$b$ blocks at most $b-1$ equations remain. For an equation on two
blocks use \eqref{eq:topword} if there are two labels. With three
labels at most one variable in \eqref{eq:triple} is fixed. Solve
for the output if it is free, and otherwise use the nonzero mixed
coefficient. Fill the other cross variables arbitrarily and merge.
If two equations use the same three blocks, solve together as above
when the labels coincide. Otherwise at most one variable is common,
which can be fixed first. Then merge the three blocks.

In the remaining case join each equation to its three unordered
block pairs in a bipartite graph. Distinct equations share at most
one pair. If there is a cycle, take a shortest one, with $l\ge3$
equations. They use exactly $l+1$ blocks. The lower bound follows
from the count above. Start with three blocks, add at most one
for each of the next $l-2$ equations, and none for the last since
it already contains two distinct pairs. Each third pair is private
within the cycle, since an additional incidence gives a chord or
a shorter cycle. Choose the actual variables in the connecting
pairs generically. For each equation solve for the variable in
its private pair. If this is an input its coefficient is a
nonconstant affine function of the other input, so only finitely
many exceptions have to be avoided. Merge the $l+1$ blocks.
Block pairs here record incidence only. Different variables in
one pair remain independent.

Each merge reduces the number of blocks. In a forest root each
component at an equation and solve outwards. At most one pair has
been used on entering each new equation, so the two-free-variable
argument applies. We now have \eqref{eq:reflect} simultaneously
while all factors retain their orders, a contradiction.
\end{proof}

\section{Two power relations and trace equations}\label{sec:trace}

\begin{lemma}\label{lem:bend}
If $A,B$ each have a nontrivial representation in $\PSL_2(\mathbb C)$,
so does $\mathcopy{(A*B)/\nc{w^q}}$ for $q\ge2$.
\end{lemma}

\begin{proof}
Pass to the free product of the two images. If the word is conjugate
into one side, kill that side. Otherwise write a cyclically reduced
representative as $\prod_{i=1}^h A_i B_i$. Lift these matrices to
$\mathrm{SL}_2(\mathbb C)$. Conjugate the two factors independently
to avoid all coordinate eigenlines, and put $D(s)=\operatorname{diag}
(s,s^{-1})$. In
\[
 \operatorname{tr}\prod_{i=1}^h D(s)A_i D(s)^{-1}B_i
\]
the coefficient of $s^{2h}$ is $\prod_i(A_i)_{12}(B_i)_{21}$,
and the opposite extremal coefficient interchanges the subscripts.
Both are nonzero. Subtract any prescribed value and
multiply by $s^{2h}$. The resulting polynomial has degree $4h$
and nonzero constant term. The trace thus takes the value $2\cos(\pi/q)$
at some $\mathcopy{s\ne0}$, giving the required projective power relation.
\end{proof}

This elementary trace argument is in the tradition of the
one-relator product results \cite{Boyer,FHR}. It permits successive
relations with arbitrary exponents at least two provided each
successive root involves at least two current blocks. Merge all
involved blocks after each step, applying Lemma~\ref{lem:bend} to
two nonempty parts of them. One nontrivial image remains for the
new block. Independent conjugation of the roots is allowed.

\begin{proof}[Proof of Theorem~\ref{thm:short}(ii)]
For $r=0$ the assertion is immediate. If all but the last of $\copyeq{r < n}{r<n}$ roots use at most two factors, draw
an edge for each of these $r-1$ roots, with loops for singletons
and empty roots omitted. At least $n-r+1\ge2$ components are trees,
including isolated vertices. Kill the other components and process
the tree edges in any order. Each joins two different blocks. Apply
Lemma~\ref{lem:bend} once more for the last root. This also works
for arbitrary powers at least two and for any factors satisfying
that lemma.
\end{proof}

\subsection{One occurrence of a factor}

\begin{theorem}\label{thm:once}
Let $n\ge3$ and all $\copyeq{d_i > 1}{d_i>1}$ be odd. For arbitrary $\copyeq{u,v in P}{u,v\in P}$
and integers $q,l\ge2$, the quotient $\mathcopy{P/\nc{u^q,v^l}}$ admits a
nontrivial representation in $\PSL_2(\mathbb C)$ if one cyclically
reduced root omits some factor or uses it exactly once.
\end{theorem}

\begin{proof}
Project each cyclic factor onto a cyclic group of any prime
order dividing its order. Reduction and cyclic reduction can
only decrease the number of occurrences of the distinguished
factor. A nontrivial representation of the resulting quotient
pulls back to one of the original quotient. We may thus take all
$d_i$ prime, with repetitions allowed.
Replacing each exponent by a prime divisor suffices, so take
$q,l$ prime. Interchange the relations if necessary so that $u$
is the indicated root. For an omitted factor apply Lemma~\ref{lem:bend} to the others
with the first relation, then restore the omitted factor for the
second relation. In the other case write $P=C_p*B$ and $u=aD$,
changing generator of $C_p$ if necessary. If $D$ has finite order,
conjugate it into a factor of $B$ and change the free generator
of the cyclic factor by the same partial conjugation. Then $u$
omits a factor in the new splitting. Otherwise $D=z^m$, where
$m\ge1$ and $z$ is not a proper power, by the translation action on
its axis.

Represent $B$ by independently conjugating determinant-one
diagonal matrices of the prescribed odd orders. Every infinite-order
element has nonconstant trace. Indeed split off one factor used
by a cyclic reduction, and induct on the number of factors.
The syllables in the remainder can simultaneously be made
nonscalar, since torsion is conjugate into a factor and the product
of the conjugating groups is irreducible. The extreme-coefficient
argument of Lemma~\ref{lem:bend} applies. For $\mathcopy{b\notin\langle z\rangle}$,
$\mathcopy{[b,z]\ne1}$ since the centralizer acts faithfully by translations
on the axis of $z$. This commutator has infinite order since it
abelianizes to zero. Thus for any finite list of such $b$ we can
make their commutator traces different from two and the trace
of $z$ transcendental, by using algebraically independent
parameters in rational charts. Diagonalize $z$ to $Z=\operatorname{diag}
(t,t^{-1})$. Both off-diagonal entries of each listed $b$ are
nonzero, by the commutator test.

Put $\zeta=\exp(2\pi i/p)$, $c=\zeta+\zeta^{-1}$. Take
$\eta=\exp(2\pi i/q)$ for odd $q$ and $\eta=i$ for $q=2$.
Then $\lambda=\eta+\eta^{-1}$ prescribes projective order $q$.
With $t$ first an indeterminate, set
\begin{equation}\label{eq:amat}
 \copyeq{alpha = (c - lambda t^m)/(1 - t^(2m)), beta = c - alpha, A = [[alpha,1],[alpha beta - 1,beta]].}
 {\alpha=\frac{c-\lambda t^m}{1-t^{2m}},\quad
 \beta=c-\alpha,\qquad
 A=\begin{pmatrix}\alpha&1\\\alpha\beta-1&\beta\end{pmatrix}.}
\end{equation}
Then $A$ has order $p$ and $\operatorname{tr}(AZ^m)=\lambda$.

We need control when one off-diagonal entry of $g(A,Z)$ vanishes
identically for a word $g(a,z)$. In this event
\begin{equation}\label{eq:diagonal}
 \copyeq{g(A,Z) = +/- Z^k, k = e_z(g) mod (m q),}
 {g(A,Z)=\pm Z^k,\qquad k\equiv e_z(g)\pmod {mq} ,}
\end{equation}
where $e_z$ denotes exponent sum. Indeed on a unit arc $t^m=e^{i\phi}$
one has $\beta=\bar\alpha$ and $|\alpha|<1$ near
$\cos\phi=c\lambda/4$, since $(4-c^2)(4-\lambda^2)>0$.
A diagonal change puts the matrices in $\mathrm{SU}(2)$ there.
Thus both off-diagonal entries vanish identically. The upper
diagonal entry $f(t)$ has real coefficients and satisfies
$f(t)f(t^{-1})=1$. Away from zero and infinity the only possible
zeros or poles have $t^{2m}=1$. At those points conjugation and
inversion agree, so the orders must vanish. This gives
$f(t)=\pm t^k$. To see the divisibility, use triangular specializations.
For $\mathcopy{q\ne p}$, both choices $t^m=\eta^{\pm1}\zeta^{-1}$ avoid
$\pm1$, by the different projective orders. Then $\alpha=\zeta$
and $A$ is upper triangular. Comparing the first diagonal entries
gives
\[
 \pm t^{k-e_z(g)}=\zeta^{e_a(g)}
\]
with one common sign on both sets of $m$ roots. Ratios within a
set give $m\mid k-e_z(g)$. Comparing sets gives divisibility of
the quotient by $q$ since $\eta^2$ has order $q$. Squaring the
displayed equality and taking the part of order dividing $p$ gives
\[
 k\equiv e_z(g)-m e_a(g)\pmod {mp}
\]
since $p$ is odd and prime to the order of $\eta$.

If $q=p$, then $\alpha=c/(1+t^m)$ after cancellation. Specializing
at $t=1$ gives $A^{e_a(g)}=\pm I$, whence $p\mid e_a(g)$ since
$p$ is odd. At $t^m=\zeta^{-2}$ the same triangular computation
gives $m\mid k-e_z(g)$ and
$(\zeta^{-2})^{(k-e_z(g))/m}=\pm1$, so again $mq\mid k-e_z(g)$.
In particular \eqref{eq:diagonal} is valid projectively with
$a=1$ and $z^{mq}=1$. For $\mathcopy{q\ne p}$ it is also valid with
$a=z^{-m}$ and $z^{mp}=1$. For $q=p$ it is valid for commuting
$a,z$ of orders dividing $p$.

If a given lift $Z_0$ has $Z_0^m$ nonscalar, choose $A_0$
with traces $c,\lambda$ for $A_0,A_0 Z_0^m$ so that all the
identities under consideration hold simultaneously. Conjugate
$Z_0$ to $\copyeq{[[T,-1],[1,0]]}{\left(\begin{smallmatrix}T&-1\\1&0\end{smallmatrix}\right)}$
and write $Z_0^m=u_m(T)Z_0-v_m(T)I$. Since $\mathcopy{u_m(T)\ne0}$ take
\[
 A_0=\begin{pmatrix}0&b\\-b^{-1}&c\end{pmatrix},
 \qquad b+b^{-1}=\frac{\lambda+v_m(T)c}{u_m(T)} .
\]
Generically diagonalizing $Z_0$ gives \eqref{eq:amat} up to
diagonal conjugacy. At an exceptional $T$ take a limit in the
companion basis, since the two roots for $b$ stay bounded away
from zero and infinity. This includes the nondiagonalizable case.

Read $v$ as an alternating word on the $a,z$ side and the $B$ side.
Absorb a $B$-entry in $\mathcopy{\langle z\rangle}$ into its neighbors.
Replace a diagonal entry from the other side by $z^k$ using
\eqref{eq:diagonal} projectively and absorb it. Multiply adjacent
entries on the same side and reduce cyclically, stopping on reaching
a single side. A replacement is used only when the off-diagonal
entry is identically zero as a rational function, so the integer
$k$ and the two exponent conditions apply simultaneously to all
such replacements. Thus the final word represents a conjugate
of the original projective image also at the specializations used
below.

If mixed entries remain, use the generic representation of $B$
above with the finite list of remaining $B$-entries. Both
off-diagonal entries on the other side are nonzero at transcendental
$t$. Bend that side by $D(s)$, which fixes $Z$, and solve the last
trace equation as in Lemma~\ref{lem:bend}.
If only the $B$ side remains, use the lemma on $B$ to impose the
$l$-th power of the remaining word. For a lift $Z_0$ of the image
of $z$, take $a=1$ if $Z_0^m$ is scalar. Otherwise use the companion
basis construction. Thus $u^q=1$ projectively and the reductions of
$v$ are still valid.

It remains to treat a single word $g(a,z)$ after reduction. Put
$b=e_a(g)$, $r=e_z(g)$. First suppose $q=p$. If $p\mid b$, kill
$B$ and keep $a$ of order $p$. Otherwise impose $z^p=1$ on $B$
using Lemma~\ref{lem:bend} and take $a=z^j$ with
$r+jb\equiv0\bmod p$. In either case \eqref{eq:diagonal} and
$p\mid e_a$ for the replaced words justify every reduction.

Suppose $\mathcopy{q\ne p}$. There are two more elementary specializations.
If $\gcd(mq,rl)>1$, set $a=1$ and impose on $z$ the power given
by this gcd. If $\gcd(mp,(r-mb)l)>1$, set $a=z^{-m}$ and impose
the latter power on $z$. In both cases the lemma keeps $B$
nontrivial. Thus we may assume
\begin{equation}\label{eq:twogcd}
 \copyeq{gcd(m q,r l) = gcd(m p,(r - m b) l) = 1.}
 {\gcd(mq,rl)=\gcd(mp,(r-mb)l)=1.}
\end{equation}
Here simply killing $a$ need not solve the second relation.

\smallskip
\noindent\emph{A real trace argument.}
Write $S(w)=w+w^{-1}$. The identities used in reducing $v$ are
rational identities over $\Q(\zeta,\eta)$. They remain valid
after replacing $\zeta,\eta$ by any primitive roots of their
respective orders, independently, since the orders are coprime.
By \eqref{eq:twogcd}, we can therefore choose
$\zeta^{mb-r}$ and $\eta^r$ as close to $i$ as possible on their
respective sets of roots. For an odd prime order $d$ the angular
error is $\pi/(2d)$, and for order four the error is zero.
Their sum is strictly less than $\pi/3$, since $\mathcopy{p\ne q}$.
Consequently
\begin{equation}\label{eq:signs}
 \copyeq{S(zeta^(m b - r) eta^r) < -1, S(zeta^(m b - r) eta^(-r)) > 1.}
 {S(\zeta^{mb-r}\eta^r)<-1,\qquad
 S(\zeta^{mb-r}\eta^{-r})>1 .}
\end{equation}
Choose $\xi$ of order $l$ for odd $l$, or four for $l=2$, with
$|S(\xi^m)|\le1$. This is possible by the same nearest-root
argument, as $\gcd(m,l)=1$.

For $|s|=1$, $\mathcopy{s\ne\pm1}$, form the product
\[
 \copyeq{H(s) = product_(t^m=s) (F(t) - S(xi)), F(t) = tr g(A,Z),}{H(s)=\prod_{t^m=s}\bigl(F(t)-S(\xi)\bigr),\qquad
 F(t)=\operatorname{tr}g(A,Z),}
\]
using \eqref{eq:amat}. This is continuous, real and invariant
under $s\mapsto s^{-1}$. Indeed $F$ has real coefficients and
$F(t)=F(t^{-1})$: exchanging the coordinate lines interchanges
$\alpha,\beta$ and inverts $Z$, and a diagonal conjugation restores
the off-diagonal normalization generically. The identity then
holds wherever the formula is defined.
At $s_\pm=\zeta^{-1}\eta^{\pm1}$ the triangular matrices give
$F(t)=S(\zeta^b t^r)$. As $\gcd(m,r)=1$, these arguments
$\zeta^b t^r$ run through all $m$-th roots of
$y_\pm=\zeta^{mb-r}\eta^{\pm r}$. Hence
\[
 \copyeq{H(s_+/-) = (-1)^(m-1) (S(y_+/-) - S(xi^m)).}{H(s_\pm)=(-1)^{m-1}\bigl(S(y_\pm)-S(\xi^m)\bigr).}
\]
For the product formula, factor
$S(w)-S(\xi)=(w-\xi)(w-\xi^{-1})/w$.
By \eqref{eq:signs} the signs are opposite. Invert either point
as necessary to place both in the open upper semicircle.
The intermediate value theorem gives a zero there and hence
$\mathcopy{t^m\ne\pm1}$ with $F(t)=S(\xi)$.

Finally, the extreme-coefficient argument for the infinite-order
word $z$ realizes $S(t)$ as its trace in a representation of $B$:
the Laurent polynomial takes every complex value. Since
$\mathcopy{t\ne\pm1}$, conjugate the image of $z$ to $Z$ and take $a$ to
$A$ in \eqref{eq:amat}. This kills both powers projectively
and preserves the order of $a$, as required.
\end{proof}

\subsection{A test for repeated occurrences}

Return to $P=C_p*B$ with $B$ the free product of the remaining
factors. Here $p$ and the orders of the other factors can be
arbitrary odd integers greater than one. Use $\zeta=\exp(2\pi i/p)$
and $c=\zeta+\zeta^{-1}$. We make no prime-order reduction in
this test. A nonzero exponent modulo an odd order still gives
distinct eigenvalues in the diagonal representation, which is
all the generic trace argument above needs.

Take two cyclically reduced roots
\[
 u=a^{r_1}B_1\cdots a^{r_m}B_m,\qquad
 v=a^{s_1}C_1\cdots a^{s_n}C_n
\]
in the same splitting, with all syllables nonidentity. Here $m,n$
count occurrences. Each entry in $B$ belongs to a unique maximal
cyclic subgroup, by the vertex or axis argument. Count the $B_i$
and $C_j$ in each such subgroup $H$ as $m_H,n_H$, distinguishing
conjugates. Choose the generic representation of $B$ above, so
all entries have distinct eigenvalues within each matrix and two
entries share an eigenline exactly when they commute.

\begin{proposition}\label{prop:intersect}
For the two squares $u^2,v^2$, a nontrivial projective representation
of the quotient exists if no $B_i$ commutes with a $C_j$, if all
entries are in one $H$, or if the tangent forms below are relatively
prime at every common eigenline. Except in the single-$H$ case the
construction preserves the orders of all the factors.
\end{proposition}

\begin{proof}
In the single-$H$ case kill $a$ and the square of a generator of $H$
by Lemma~\ref{lem:bend}. Otherwise vary $a$ on the quadric
\[
 Q=\{[A:h]\mid \operatorname{tr}A=ch,\ \det A=h^2\}
          \simeq\mathbb P^1\times\mathbb P^1,
 \qquad c=\zeta+\zeta^{-1}.
\]
Indeed $A-\zeta hI$ has rank one and its trace recovers $h$.
Put $\lambda_r=(\zeta^r-\zeta^{-r})/(\zeta-\zeta^{-1})$.
Replace each $a^r$ by $A-(\lambda_{r-1}/\lambda_r)hI$ and take
the traces of the resulting products, obtaining $U,V$ of bidegrees
$(m,m),(n,n)$. At $h=1$ this replaces $A^r$ by $A^r/\lambda_r$.
At $h=0$ write $A=l f$ with $f l=0$. Then $U=\prod_i f B_i l$
and likewise for $V$. Neither vanishes identically there. The
common zeros at infinity are exactly the two eigenlines for each
shared $H$.

At such a line $L$ take it as first coordinate and use the chart
\[
 A=P_z\begin{pmatrix}\zeta h&1\\0&\zeta^{-1}h\end{pmatrix}P_z^{-1},
 \qquad P_z=\begin{pmatrix}1&0\\z&1\end{pmatrix}.
\]
This parametrizes $A_{12}=1$ with $z=\zeta h-A_{11}$.
Write $D_r=\lambda_r^{-1}\operatorname{diag}(\zeta^r,\zeta^{-r})$,
and $\rho_i$ for the eigenvalue on $L$ when $B_i\in H$.
The two tangent forms are
\begin{equation}\label{eq:tangent}
 \copyeq{U_L(S,T) = tr product_(i=1 to m) ((E_12 + T D_(r_i)) M_i(S)), M_i(S) = [[rho_i,0],[(1/rho_i - rho_i)S,1/rho_i]] if B_i in H, (B_i)_(21) E_(21) if B_i not in H.}
 {\begin{aligned}
 U_L(S,T)&=\operatorname{tr}\prod_{i=1}^m
                 (E_{12}+T D_{r_i})M_i(S),\\
 M_i(S)&=\begin{cases}
 \begin{pmatrix}\rho_i&0\\(\rho_i^{-1}-\rho_i)S&\rho_i^{-1}\end{pmatrix}
       &B_i\in H,\\
 (B_i)_{21}E_{21}&B_i\notin H ,
 \end{cases}
 \end{aligned}}
\end{equation}
and $V_L$ with the corresponding replacements. Indeed set
$(z,h)=(\tau S,\tau T)$ and change basis by
$P_z\operatorname{diag}(1,\tau)$. Each $a$-position contributes
one $\tau$ and each entry outside $H$ contributes $\tau^{-1}$
in its leading part. An entry in $H$ has limit $M_i(S)$. Hence
\eqref{eq:tangent} is the coefficient in degree $m_H$, nonzero
by setting $T=0$, and the analogous degree is $n_H$ for $V$.

If there were no affine intersection the two curves would have
no common component and total intersection length $2mn$.
For instance, the Koszul resolution of their intersection on $Q$,
twisted by $(d,d)$ for $d\ge m+n$, gives
\[
 (d+1)^2-(d-m+1)^2-(d-n+1)^2+(d-m-n+1)^2=2mn
\]
by the section dimensions and higher cohomology vanishing for
nonnegative bidegrees. Relatively prime tangent forms give local
length $m_H n_H$. Indeed any cancellation of the lowest parts in
a combination of $U,V$ comes from a multiple of $(V_L,-U_L)$.
Subtract the corresponding multiple of $(V,-U)$ from the
coefficients and repeat up to the actual order of the combination.
The initial ideal is therefore generated by the two forms and
the length follows from the homogeneous complete intersection.
The total at infinity is $2\sum_H m_H n_H<2mn$, a contradiction.
This includes the case with no shared $H$.
\end{proof}

\section{Long chords and independent equations}\label{sec:long}

\subsection{Directed transitions}

We keep the order of the transitions in \eqref{eq:topword}. Work
over the free associative algebra $\mathcopy{\mathcal A=\mathbb C\langle
Z_{ij}:i\ne j\rangle}$ on a free right module with basis $e,v_i$.
Let $e^*$ be the first coordinate and let $f_i$ take $e,v_i,v_j$
to $0,1,Z_{ij}$ for $\mathcopy{j\ne i}$. Use the rotations of
Section~\ref{sec:square}, fixing $\ker e^*\cap\ker f_i$ at
position $i$. Put $P_0=ee^*$, $T=I-2P_0$ and $F_x=e^*R(x)e$.
The leading monomial of $F_x$ is uniquely
\[
 E(x)=Z_{i_1 i_2}\cdots Z_{i_{l-1}i_l}
\]
with the coefficient of \eqref{eq:topword}. If we kill $F_x$
and $F_{x^{-1}}$ in a nonzero unital quotient algebra, the
idempotents $P_0$ and $R(x)^{-1}P_0R(x)$ have both products zero.
The two reflections commute, so $\delta_x^2$ dies, while each
factor retains its order on its coordinate plane.

For finitely many chords of length at least two take both
orientations, make the polynomials monic and remove identical
polynomials. If leading words are distinct, have no proper
inclusions, and no nonempty proper suffix is a proper prefix
of another or the same leading word, the algebra quotient is
nonzero. Indeed, replace a leading word by the negative remainder.
Each replacement decreases length, and two simultaneous choices
are disjoint and commute on expansion. Induction gives a unique
linear reduction, vanishing on the two-sided ideal and fixing one.
The same proof works with any two-sided monomial well-order
under which the replacements decrease.

\begin{proposition}\label{prop:match}
Let all first and last labels belong to a set $D$, and all interior
labels to its complement, with at least one interior position per
chord. For each fixed oriented label sequence form a matrix with the
remaining monic polynomials as columns and matchings $J$ of the
path of interior positions as rows. With $j$ denoting the edge
between positions $j,j+1$, set
\begin{equation}\label{eq:matching}
 \copyeq{M_(J,x) = product_(j in J) (-xi_j(x) xi_(j+1)(x)), xi_j(x) = sin(theta_j(x))/(1 - cos(theta_j(x))).}
 {\mathcal M_{J,x}=\prod_{j\in J}(-\xi_j(x)\xi_{j+1}(x)),
 \qquad \xi_j(x)=\frac{\sin\theta_j(x)}{1-\cos\theta_j(x)} .}
\end{equation}
If every matrix has full column rank, imposing all the squares
$\delta_x^2$ preserves the free product of the factors outside $D$.
\end{proposition}

\begin{proof}
Retain the terms with two letters incident to $D$. They start with
a transition from $D$ and end with one into $D$, since only the
end positions use those labels. For such a word count a break
between adjacent letters if the end label of the first differs
from the start label of the second. The number of letters plus
breaks is at most $l-1$. Indeed each letter uses a passage between
two used positions and each break requires at least one additional
step. Equality forces each letter to use adjacent positions,
each break to skip exactly one edge and consecutive unbroken
letters to share a position. A scalar transition $f_i(v_i)=1$
between distinct used positions costs at least two steps and
prevents equality. The only possible breaks at equality are thus
passages through $e$ at adjacent interior positions. These edges
form a matching. Conversely each matching deletes exactly these
edges from $E(x)$ and contributes the coefficient
\eqref{eq:matching}, since the two internal factors $c-1$ there
are replaced by the product of the two sines with a minus sign.
The resulting word determines both the label sequence and the
matching by reinserting the edge at every break.

Taking the longest sequences in any putative dependence now shows
that the retained parts are independent. Order monomials first
by number of letters incident to $D$, then length, then
lexicographically. Row reduction gives distinct leading words with
the required first and last letters. They have no inclusion or
proper overlap since a departure from $D$ occurs only at the start
and an arrival only at the end. The preceding reduction applies.
A nonempty reduced word outside $D$ of length at least two still
has the nonconstant term \eqref{eq:topword} in the directed
variables and no reducible term. A single syllable retains its
order. Thus the representation is faithful on the indicated free
product.
\end{proof}

For example take the labels $4(123)^b4$ and vary the sign of
the exponent at each occurrence of $2$ independently. There are
$2^b$ chords. Using arbitrary subsets of the $1,2$ edges gives
the full character table of $\{\pm1\}^b$ up to nonzero row
scaling. Reversal uses the other label sequence and the reversed
edges. The three interior factors survive together.

\subsection{A regular representation with two compressions}
\label{sec:regcriterion}

There is also a criterion that allows repeated internal transitions
without any monomial test. Let $P=C_d*B$, $d>1$ odd, with $B$
any countable group and $\psi^2=1$ on $B$, extended by inversion
of the generator $a$ of $C_d$.

\begin{proposition}\label{prop:reg}
Consider finitely many chords $a^r y a^s$ with nonzero end
exponents modulo $d$. Assume $\mathcopy{y^2\ne1}$ and interiors $y$ distinct
up to inversion and $\psi$. Call $y$ exceptional if
$\psi(y)=y^{-1}$ and $\mathcopy{r\ne s\bmod d}$. Let $H$ be generated by
the squares of the exceptional interiors. Retain each triple
$(r,y,s)$ and add $(-s,y^{-1},-r)$ unless $\psi(y)=y^{-1}$.
Assume the exceptional squares freely generate $H$ and the list
\begin{equation}\label{eq:cosets}
 \copyeq{[H], [Hy] + [H psi(y)] for all retained triples}
 {[H],\quad [Hy]+[H\psi(y)]\quad\text{for all retained triples}}
\end{equation}
is independent in the complex vector space on right cosets.
Then $B$ and $C_d$ both embed after imposing all the corresponding
$\delta_x^2=1$. The two assumptions hold automatically if no
interior is exceptional.
\end{proposition}

\begin{proof}
Let $V$ be a countably infinite direct sum of copies of
$\mathbb C[B]$. Write $D_y=(y+\psi(y))/2$, $C_y=(y-\psi(y))/2$
using left multiplication. On $V\oplus V$ set
\[
 R_y=\begin{pmatrix}D_y&C_y\\ C_y&D_y\end{pmatrix},\qquad
 T=\operatorname{diag}(-I,I).
\]
This is a faithful action of $B$ by change of basis from two regular
actions. With $YX=I$ on $V$, represent $a^r$ by
\[
 A_r=\begin{pmatrix}
 c_r I&-s_rY\\s_r X&I+(c_r-1)XY
 \end{pmatrix},\qquad
 c_r=\cos(2\pi r/d),\quad s_r=\sin(2\pi r/d).
\]
Use $V=X(V)\oplus\ker Y$ in the second coordinate to see a rotation
and an identity block. Conjugating by $T$ implements $\psi$.
With $\alpha_r=c_r/s_r$, vanishing of the upper left block of
$A_r R_y A_s$ is equivalent to
\begin{equation}\label{eq:compression}
 \copyeq{Y(D_y X + alpha_s C_y) = alpha_r C_y X + alpha_r alpha_s D_y.}
 {Y(D_yX+\alpha_s C_y)=\alpha_r C_yX+\alpha_r\alpha_s D_y .}
\end{equation}
Impose this also for the inverse chord. When $\psi(y)=y^{-1}$
the inverse equation just swaps $r,s$, and for exceptional $y$
it suffices to impose in addition $YC_y=-C_y X$. The same
idempotent argument as above then kills the squares.

Put $L=\sum C_y V$ over exceptional interiors. On each copy
$L$ consists of sums with zero coefficient sum on every right
coset of $H$, since $2C_y=(y^2-1)y^{-1}$. The sum is direct and
each indicated $C_y$ is injective. In fact the edges $g\to y^2g$
on a coset give a tree by freeness, and a finite edge chain with
zero boundary vanishes by removing leaves. Hence after choosing $X$
we can prescribe $Y$ on $L$ by $YC_y=-C_yX$.

List the group-element basis as $p_1,p_2,\ldots$. Choose $Xp_i$
to be the identity basis vector in a copy unused by
$p_1,\ldots,p_i,Xp_1,\ldots,Xp_{i-1}$. Then
\[
 Xp_i,\quad D_yXp_i+\alpha_s C_y p_i
\]
over all indices and retained triples are independent modulo $L$.
For a finite dependence project to the copy for the largest index.
There \eqref{eq:cosets} applies directly. Prescribe $Y$ on these
vectors by $YXp_i=p_i$ and \eqref{eq:compression}, and extend to a
complement arbitrarily. This completes the construction. If there
are no exceptions, $H=1$ and the vectors in \eqref{eq:cosets} have
disjoint nonempty supports.
\end{proof}

\section{Powers on trees and two arbitrary interiors}\label{sec:regular}

To verify the two-square condition in Proposition~\ref{prop:reg}
we need the equality case of a translation-length argument. We
give the exact exponent test. Compare the general power alternative
for tree actions in Hagen, Martin and Sartori \cite{HMS}. We fix
the powers in advance and restrict the test to hyperbolic elements.

\begin{theorem}\label{thm:powers}
Let a group act without inversions on a simplicial tree with trivial
edge stabilizers. Fix $p,q\ge2$. The following table gives necessary
and sufficient conditions for the existence of noncommuting
hyperbolic $x,y$ such that $x^p,y^q$ do not freely generate.
The two orders in a row must occur at distinct fixed vertices.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Exponents & Required elliptic elements\\
\midrule
$\min(p,q)\ge4$ & Impossible\\
$\min(p,q)\le3$, $\max(p,q)\ge3$ & Orders $2$ and $4$\\
$\copyeq{p = q = 2}{p=q=2}$ & Orders $2$ and finite $m\ge3$\\
\bottomrule
\end{tabular}
\end{center}
For failure of the stronger conclusion that the pair freely generates
and every nonidentity element is hyperbolic, allow also an infinite
order elliptic element in place of $m$ in the last row.
\end{theorem}

\subsection{Reduction to exact overlap}

Two hyperbolic elements with disjoint axes, or overlap shorter
than both translation lengths, generate freely and purely
hyperbolically. Indeed, slightly enlarge the overlap on each
axis, or the endpoint of the bridge for disjoint axes, retaining
the strict length inequalities. The four outer half-trees are
disjoint. Each generator takes the complement of its backward
half-tree strictly inside its forward one by a positive distance,
and similarly for its inverse. Iterating a cyclically reduced word
gives nested half-trees with successive boundaries a positive
distance apart, hence an unbounded orbit.

Use left actions and write $L,M$ for the axes, $a,b$ for the
translation lengths. Put $X=x^p$, $Y=y^q$, interchanging the
pairs so $pa\le qb$. It remains to consider overlap
$\Delta\ge pa$. Invert a generator if needed to align directions.
Then $\Delta\le a+b$, since a longer interval makes $xy$ and $yx$
agree on a nondegenerate segment. If $a=b$ then already
$\Delta\le a$ by comparing $x,y$. Agreement on any nondegenerate
segment suffices by the edge hypothesis. Consequently $a<b$,
$\Delta<2b\le qb$.

Give the common segment coordinates $[0,\Delta]$ and put
\[
 j=\lfloor\Delta/(pa)\rfloor,\quad k=jp,\quad
 r=\Delta-ka,\qquad Z=X^{-j}Y.
\]
The line $YL$ is disjoint from $L$, with bridge on $M$ from
$\Delta$ to $qb$, as seen by projecting the two lines onto $M$.
The bridge from $L$ to $ZL$ thus runs from $r$ to $Z(0)$, and
that to $Z^{-1}L$ starts at $0$. When $r>0$, concatenate $[0,r]$
and the bridge to $Z(0)$. Its $Z$-translates join without folding.
The resulting axis overlaps $L$ in length $r<pa$, less also than
its own translation length $r+qb-\Delta$. The new pair $X,Z$
therefore works, and the change is a free basis change.

If $r=0$ and $Z$ is hyperbolic, its axis shares no segment of
positive length with $L$. Such a segment would be shorter than
the translation length since $ZL$ misses $L$, and the two bridges
would start at its distinct endpoints. Thus the only remaining
case is
\begin{equation}\label{eq:overlap}
 \copyeq{Delta = k a, Z = x^(-k) y^q nonidentity elliptic, b >= (k-1) a, k a < 2 b.}
 {\Delta=ka,\quad Z=x^{-k}y^q\text{ nonidentity elliptic},
 \qquad b\ge(k-1)a,\quad ka<2b .}
\end{equation}
In this case $\mathcopy{\langle X,Z\rangle=\langle X\rangle*\langle Z\rangle}$.
Indeed the unique fixed vertex of $Z$ lies off $L$. Cut inside the
bridge to $L$. All nontrivial powers of $Z$ carry the $L$-side
across the cut since they move its first edge at the fixed vertex.
All nonzero powers of $X$ carry the opposite side into the
$L$-side. Starting at the cut point itself, an alternating reduced
word cannot return. Consequently failure of freeness requires
$Z$ finite, whereas \eqref{eq:overlap} already rules out pure
hyperbolicity.

We use two elementary facts. Alternating cyclically reduced products
of nontrivial elliptic syllables at two distinct vertices a distance
$l$ apart translate by $l$ times the syllable count. Concatenate
the images of the joining path, with no folds by trivial edge
stabilizers. In particular for $S$ an involution and $U$ at the
other vertex, $S$ reverses a length $2l$ segment on the axis of
$SU$, centered at its fixed point.

Second, if an element reverses a segment of length greater than
the translation length of $g$ into its axis from that same axis,
it reverses the entire axis: the conjugate of $g$ agrees with
$g^{-1}$ on a nondegenerate segment. Its square is then trivial.
Even for a shorter reversed segment, if its image overlaps it
in positive length then the reversing element squares to one,
by reflection on the overlap.

\subsection{Necessity of the elliptic orders}

Let $d=(qb-ka)/2>0$. The point $Z^{-1}(0)$ has coordinate $-2d$
on $M$. A nontrivial elliptic element moves a point along a path
whose midpoint is its fixed vertex. Thus $Z$ maps $[-2d,-d]$
to $[-d,0]$ reversing direction.

Suppose first $q\ge3$. Then $d>b/2$, and $R=Zy^{-1}$ maps the
first interval shifted by $b$ onto the second in reverse. They
overlap by $d-|b-d|>0$, hence $R$ is an involution. Now
\[
 y=RZ,\qquad x^k=y^{q-1}R,\qquad
 y^{-1}x^k y=(RZ)^{q-3}R Z^2 .
\]
The fixed vertices of $R,Z$ are distinct. If $Z^2=1$, $R$
reverses $y$ and $x^k$ is an involution, impossible. Translation
lengths give $ka=(q-2)b$, forcing $q=3$ and $ka=b$. The product
$RZ^2$ is a $k$-th power. On its axis $R$ reverses a segment of
length $b>a$, so by applying the second fact to the root it
reverses the axis. Hence $Z^2=R(RZ^2)$ is an involution and
$Z$ has order four.

Suppose $q=2$ and $k\ge3$. We have $d=b-ka/2>a/2$. Equality would
require $k=3,b=2a$, making $x^2$ agree with $y$ on a segment.
Here $y$ translates by $b$, so the fixed vertex of $G=y Z y^{-1}$
has coordinate $b-d=ka/2$ on the common segment.
The element $G=y x^{-k}y$ reverses the interval
immediately to the left of $ka/2$ of length
$\min(d,ka/2)>a/2$ onto its right on $L$. Thus $S=x^{-1}G$ is an
involution by the overlap after translation by $-a$. We have
$x=GS$ with distinct fixed vertices. Write $W=yx^{-k}$, so
$W^2=Gx^{-k}$.
If $G$ is an involution then it reverses $x$, making
$W^2$ an involution and $W$ of order four at a vertex different
from that of $G$.

Otherwise $G$ cannot reverse a segment longer than $a$ on $L$,
so $d\le a$ and $k\le4$. At $k=4$ one gets $b=3a$, making $x^3$
agree with $y$ on a segment. Thus $k=3$. Now
$W^{-2}=(GS)^3G^{-1}$ is conjugate by cyclic reduction to $SG^2$,
of translation length $a$. The involution $S$ reverses a segment
of length $a$ on its axis, longer than the translation length of
the square root. Hence $G^2$ is an involution and $G$ has order
four.

Finally for $\copyeq{p = q = 2}{p=q=2}$ the integer $k$ is even. Put $A=x^{k/2}$,
$B=y$ and $D=A^{-1}B$. Then $Z=(A^{-1}DA)D$. If $D$ is elliptic
it is nontrivial, and the two fixed vertices are distinct since
$A$ is hyperbolic. Their product cannot be elliptic. Thus $D$
is hyperbolic. At the fixed vertex $z$ of $Z$ we have
$Dz=(A^{-1}DA)^{-1}z$. The middle segment of $[z,Dz]$ of length
$\ell(D)$ lies on both axes with opposite orientations for $D$
and $A^{-1}DA$. Consequently $A$ takes this segment back onto
the axis of $D$ in reverse. Multiply on the left by a power $D^i$
to align midpoints within $\ell(D)/2$. The overlap makes
$S=D^i A$ an involution. Thus $Z=SDSD=U^2$, $U=SD$ elliptic of
order different from one and two. Its fixed vertex differs from
that of $S$, since $SU=D$ is hyperbolic. If $Z$ is finite so is $U$.

\subsection{Sufficiency and the two chords}

Take $S,U$ as in the last row of the table. Put $D=SU$,
$x=D^2S$ and $y=xD$. They are hyperbolic by cyclic reduction
to $SU^2$ and $SUSU^2$, respectively, and $x^{-2}y^2=U^2$.
For the middle row take $U$ of order four and put $D=SU^2$.
For any $p\ge2$ take $x=D$, $y=UD^p$. Then $y$ is conjugate to
$(SU^2)^{p-1}SU^3$ and $y x^{-p}y=U^2D^p$ is an involution.
For exponent three instead put $R=D^p U^2$, $y=RU$, $x=yDy^{-1}$.
Here $R$ is an involution at a vertex different from that of $U$
since $RU^2=D^p$ is hyperbolic. Thus $x,y$ are hyperbolic,
$x^p=y^2R$ and $x^{-p}y^3=U$. These nonidentity elliptic products
also prove noncommutation, since commuting translations on a
common axis have no such product. This proves Theorem~\ref{thm:powers}.

\begin{proof}[Proof of Theorem~\ref{thm:short}(iii)]
We may work throughout with arbitrary odd orders. In particular
the free product of the other factors has no involutions. If one
interior is supported on at most one factor, the corresponding
root omits a factor. If an end exponent is zero, cyclic reduction
of that root uses the outer factor at most once. Apply
Theorem~\ref{thm:once}. If the interiors agree up to inversion
and $\psi$, kill $a$. The two remaining squares then agree up to
conjugation and inversion, and Lemma~\ref{lem:bend} suffices.

We may now use Proposition~\ref{prop:reg}. An interior with
$\psi(y)=y^{-1}$ has palindromic syllables. If it uses at least
two factors, it is hyperbolic in the free product tree: equal
end syllables merge to a nontrivial syllable on cyclic reduction.
If such an exceptional $y$ commutes with $z$, write both as powers
of a primitive translation $w$. The automorphism $\psi$ inverts
$w$ by cyclicity of the centralizer. Kill $a$ and impose $w^2=1$
by Lemma~\ref{lem:bend}.

For a single exceptional $y$, the cosets $H,Hy$ for
$\mathcopy{H=\langle y^2\rangle}$ are distinct. None of the cosets from $z$
meets these two, by noncommutation and $\psi(H)=H$. If $z$ is
not palindromic and the two supports for its orientations meet,
either $z^2\in H$ or $\psi(z)z\in H$, applying $\psi$ if necessary.
The former forces commutation. In the latter case
$h=\psi(z)z$ satisfies $\psi(h)=zhz^{-1}=h^{-1}$. A nonidentity
$h$ would give an axis reversal and hence an involution, impossible
in this free product. Trivial $h$ gives a palindrome.

For two exceptional interiors the subgroup $\mathcopy{H=\langle y^2,z^2\rangle}$
is free on these generators and acts freely by
Theorem~\ref{thm:powers}. Neither $y$ nor $z$ is in $H$, since
a free basis element cannot be a square by abelianization.
If $Hy=Hz$, both generators interchange the two cosets $H,Hy$
by right multiplication, so $H$ has index two in $\mathcopy{K=\langle
y,z\rangle}$. Vertex stabilizers of $K$ have order at most two,
hence are trivial. Thus $K$ is free, contrary to
$-1=2(1-\rank K)$ by the index formula. This proves independence
in \eqref{eq:cosets} in every case and finishes the proof.
\end{proof}

\section{Calculation files}\label{sec:computations}
After extraction, run \texttt{python run\_all.py} with Python 3.10 or later,
assertions enabled. Only the standard library is needed. The examples
are fixed. They test finite instances of the formulas.

\smallskip
\noindent\emph{From a presentation to a knot group.}
For example, present $B=S_3$ by saving the following line in
\texttt{P.json}, with signed indices starting at $1$ for the
generators and their inverses.
\begin{center}
\verb|{"generators": 2, "relators": [[1,1],[2,2,2],[1,2,1,2]]}|
\end{center}
The three commands below construct, in order, $\Pi(B)$ of
Theorem~\ref{thm:block}, the knot group of Theorem~\ref{thm:marked}(ii)
and the group of its double branched cover. Choose unused output names.
\begin{center}
\small
\begin{tabular}{@{}l@{}}
\verb|python presentation.py --input P.json --output K.json|\\
\verb|python presentation.py --input P.json --output G.json --target knot|\\
\verb|python presentation.py --input P.json --output N.json --target cover --degree 2|
\end{tabular}
\end{center}
In the last command any integer $d\ge2$ may replace $2$.
For $S_3$ the first command uses $14\,016$ blocks and gives
$1\,109\,363$ short relators. The second adjoins a free
generator $u$ to $B$ before constructing $\Pi$, then adds $t$
and abbreviations for $t^{-1}u$ and $t^{-1}ut$ to impose
\eqref{eq:K}. The third uses $d$ copies of this enlarged $\Pi$
and the $d$ relators obtained by eliminating $b_i$ in \eqref{eq:star}:
\[
 \copyeq{u_i* mu_i* (u_(i+1)*)^(-1) = 1 for i mod d.}
 {u_i^*\mu_i^*(u_{i+1}^*)^{-1}=1\qquad (i\bmod d).}
\]
For the same input this gives $1\,612\,419$ short relators for the
knot and $3\,224\,834$ for the double cover. The files store word
definitions and relations in a single template. Given the decoded
JSON object, \texttt{short\_relators} enumerates all relators by binary
multiplication without storing all the copies. The field \texttt{images}
records the input generators in each copy. With no arguments,
\texttt{presentation.py} checks five presentations, verifies the length
$2880$ before reduction in Section~\ref{sec:size} and tests the decoder
by changing individual signs.

\texttt{periods.py} realizes orders $7,14,21$ at period seven,
$22$ at period eleven and $13$ at period thirteen.
\texttt{equations.py} checks the shifts and the four-layer
identities, replays deductions for two small presentations,
and tests a permutation action on $8733$ points. It includes
changes of individual junctions and omissions of hypotheses
as negative controls.

\smallskip
\noindent\emph{Words and finite covers.}
\texttt{codes.py} tests cancellation, decoding, directed markers
and the exceptional action in degree two. It compares the two
word calculations on $1200$ closed walks and checks $200$
examples attaining the constants of Section~\ref{sec:code}.
\texttt{indices.py} computes minors of the cyclic matrices and
compares permutation orbits with \eqref{eq:gcd}.
\texttt{covers.py} tests reduction of the indices on $720$ intervals,
compares $187\,240$ words in the translate model before and after
reduction, and verifies the two actions in \eqref{eq:smallwreath}
at all $299$ cyclic positions over degrees $2$ through $24$.
It also tests the root labels and enumerates the finite
actions of $B_m$ on at most seven letters for $m=1,2,3,6$.
Of the $47\,416$ transitive actions counted with labels and $m$,
$43\,920$ are nonregular. A separate finite example replaces
$U_*$ by the alternating group on five letters.

\smallskip
\noindent\emph{Power relations.}
\texttt{rotations.py} checks \eqref{eq:triple} over $\F_{421}$ and
enumerates sparse support systems with $n-1$ equations through
$n=6$. \texttt{traces.py} checks the angles in \eqref{eq:signs}
by rational arithmetic and evaluates $5200$ endpoint products
over $\F_{2521}$. \texttt{tangents.py} compares the first possible
homogeneous terms in \eqref{eq:tangent} and the matching coefficients
in \eqref{eq:matching} with direct expansions.
\texttt{powers.py} uses free-product normal forms for the examples
in Theorem~\ref{thm:powers} and tests $832\,864$ products with
bounded input lengths and exponents.


\begin{thebibliography}{99}
\raggedright

\bibitem{Allcock}
D.~Allcock,
\emph{Triangles of Baumslag--Solitar groups},
Canadian Journal of Mathematics \textbf{64} (2012), 241--253.
\href{https://doi.org/10.4153/CJM-2011-062-8}{doi:10.4153/CJM-2011-062-8}.
\url{https://arxiv.org/abs/0808.0934v2}.

\bibitem{BPR}
S.~Basu, R.~Pollack, and M.-F.~Roy,
\emph{Algorithms in Real Algebraic Geometry},
2nd ed., Algorithms and Computation in Mathematics 10, Springer, 2006.
\href{https://doi.org/10.1007/3-540-33099-2}{doi:10.1007/3-540-33099-2}.

\bibitem{Baumslag}
G.~Baumslag,
\emph{A non-cyclic one-relator group all of whose finite quotients are cyclic},
Journal of the Australian Mathematical Society \textbf{10} (1969), 497--498.
\href{https://doi.org/10.1017/S1446788700007783}{doi:10.1017/S1446788700007783}.

\bibitem{BDH}
G.~Baumslag, E.~Dyer, and A.~Heller,
\emph{The topology of discrete groups},
Journal of Pure and Applied Algebra \textbf{16} (1980), 1--47.
\href{https://doi.org/10.1016/0022-4049(80)90040-7}{doi:10.1016/0022-4049(80)90040-7}.

\bibitem{BQ}
C.~Bleak and M.~Quick,
\emph{The infinite simple group $V$ of Richard J.~Thompson: presentations by permutations},
Groups, Geometry, and Dynamics \textbf{11} (2017), 1401--1436.
\href{https://doi.org/10.4171/GGD/433}{doi:10.4171/GGD/433}.
\url{https://arxiv.org/abs/1511.02123v2}.

\bibitem{BH}
W.~W.~Boone and G.~Higman,
\emph{An algebraic characterization of groups with soluble word problem},
Journal of the Australian Mathematical Society \textbf{18} (1974), 41--53.
\href{https://doi.org/10.1017/S1446788700019108}{doi:10.1017/S1446788700019108}.

\bibitem{Boyer}
S.~Boyer,
\emph{On proper powers in free products and Dehn surgery},
Journal of Pure and Applied Algebra \textbf{51} (1988), 217--229.
\href{https://doi.org/10.1016/0022-4049(88)90061-8}{doi:10.1016/0022-4049(88)90061-8}.

\bibitem{Bri}
M.~R.~Bridson,
\emph{The homology of groups, profinite completions, and echoes of Gilbert Baumslag},
in \emph{Elementary Theory of Groups and Group Rings, and Related Topics}, De Gruyter, 2020, 11--28.
\href{https://doi.org/10.1515/9783110638387-003}{doi:10.1515/9783110638387-003}.
\url{https://arxiv.org/abs/1907.08072v2}.

\bibitem{BW}
M.~R.~Bridson and H.~Wilton,
\emph{The triviality problem for profinite completions},
Inventiones Mathematicae \textbf{202} (2015), 839--874.
\href{https://doi.org/10.1007/s00222-015-0578-8}{doi:10.1007/s00222-015-0578-8}.
\url{https://arxiv.org/abs/1401.2273v3}.

\bibitem{BudHill}
R.~Budney and J.~A.~Hillman,
\emph{A small infinitely-ended $2$-knot group},
Journal of Knot Theory and Its Ramifications \textbf{26} (2017), 1750008.
\href{https://doi.org/10.1142/S0218216517500080}{doi:10.1142/S0218216517500080}.
\url{https://arxiv.org/abs/1403.4281v1}.

\bibitem{Claude}
Claude,
\emph{No Algorithm Recognizes the 4-Sphere},
preprint, 2026.
\href{https://raw.githubusercontent.com/anthropics/crypto-notes/main/notes/000142-four-sphere-recognition-undecidable/four-sphere-recognition-undecidable.pdf}{Full text}.

\bibitem{Conway}
A.~Conway,
\emph{Unknotting orientable surfaces},
preprint, 2026.
\url{https://arxiv.org/abs/2609.06544v1}.

\bibitem{CK}
Y.~Cornulier and A.~Kar,
\emph{On Property (FA) for wreath products},
Journal of Group Theory \textbf{14} (2011), 165--174.
\href{https://doi.org/10.1515/jgt.2010.044}{doi:10.1515/jgt.2010.044}.
\url{https://arxiv.org/abs/1004.2582v1}.

\bibitem{Davis}
M.~W.~Davis,
\emph{When are two Coxeter orbifolds diffeomorphic?},
Michigan Mathematical Journal \textbf{63} (2014), 401--421.
\href{https://doi.org/10.1307/mmj/1401973057}{doi:10.1307/mmj/1401973057}.
\url{https://arxiv.org/abs/1306.6046v3}.

\bibitem{FHR}
B.~Fine, J.~Howie, and G.~Rosenberger,
\emph{One-relator quotients and free products of cyclics},
Proceedings of the American Mathematical Society \textbf{102} (1988), 249--254.
\href{https://doi.org/10.1090/S0002-9939-1988-0920981-1}{doi:10.1090/S0002-9939-1988-0920981-1}.

\bibitem{Gluck}
H.~Gluck,
\emph{The embedding of two-spheres in the four-sphere},
Transactions of the American Mathematical Society \textbf{104} (1962), 308--333.
\href{https://doi.org/10.1090/S0002-9947-1962-0146807-0}{doi:10.1090/S0002-9947-1962-0146807-0}.

\bibitem{GGS}
F.~Gonz\'alez-Acu\~na, C.~McA.~Gordon, and J.~Simon,
\emph{Unsolvable problems about higher-dimensional knots and related groups},
L'Enseignement Math\'ematique \textbf{56} (2010), 143--171.
\href{https://doi.org/10.4171/LEM/56-1-5}{doi:10.4171/LEM/56-1-5}.
\url{https://arxiv.org/abs/0908.4009v1}.

\bibitem{Gordon}
C.~McA.~Gordon,
\emph{The unknotting problem for surfaces in the $4$-sphere},
preprint, 2026.
\url{https://arxiv.org/abs/2610.36331v1}.

\bibitem{HMS}
M.~Hagen, A.~Martin, and G.~Sartori,
\emph{Combination theorems for Wise's power alternative},
Journal of the London Mathematical Society \textbf{113} (2026), e70411.
\href{https://doi.org/10.1112/jlms.70411}{doi:10.1112/jlms.70411}.
\url{https://arxiv.org/abs/2503.20620v2}.

\bibitem{Higman51}
G.~Higman,
\emph{A finitely generated infinite simple group},
Journal of the London Mathematical Society \textbf{26} (1951), 61--64.
\href{https://doi.org/10.1112/jlms/s1-26.1.61}{doi:10.1112/jlms/s1-26.1.61}.

\bibitem{Hig}
G.~Higman,
\emph{Subgroups of finitely presented groups},
Proceedings of the Royal Society of London, Series A \textbf{262} (1961), 455--475.
\href{https://doi.org/10.1098/rspa.1961.0132}{doi:10.1098/rspa.1961.0132}.

\bibitem{Hillman}
J.~A.~Hillman,
\emph{Four-manifolds, geometries and knots},
Geometry \& Topology Monographs \textbf{5} (2002).
\url{https://arxiv.org/abs/math/0212142v1}.

\bibitem{HillmanSat}
J.~A.~Hillman,
\emph{Complements of connected hypersurfaces in $\copyeq{S^4}{S^4}$},
Journal of Knot Theory and Its Ramifications \textbf{26} (2017), 1740014.
\href{https://doi.org/10.1142/S0218216517400144}{doi:10.1142/S0218216517400144}.
\url{https://arxiv.org/abs/1502.04385v4}.

\bibitem{Hirsch}
M.~W.~Hirsch,
\emph{Differential Topology},
Graduate Texts in Mathematics 33, Springer, 1976.
\href{https://doi.org/10.1007/978-1-4684-9449-5}{doi:10.1007/978-1-4684-9449-5}.

\bibitem{HM}
M.~W.~Hirsch and B.~Mazur,
\emph{Smoothings of Piecewise Linear Manifolds},
Annals of Mathematics Studies 80, Princeton University Press, 1974.
\href{https://press.princeton.edu/books/paperback/9780691081458/smoothings-of-piecewise-linear-manifolds}{Publisher edition}.

\bibitem{Jab}
M.~Jab\l onowski,
\emph{Topological stabilization and algebraic unknotting numbers of $2$-knots},
preprint, 2026.
\url{https://arxiv.org/abs/2612.06088v2}.

\bibitem{Joseph}
J.~M.~Joseph, M.~R.~Klug, B.~M.~Ruppik, and H.~R.~Schwartz,
\emph{Unknotting numbers of $2$-spheres in the $4$-sphere},
Journal of Topology \textbf{14} (2021), 1321--1350.
\href{https://doi.org/10.1112/topo.12209}{doi:10.1112/topo.12209}.
\url{https://arxiv.org/abs/2007.13244v2}.

\bibitem{Kaiser}
T.~Kaiser,
\emph{A closer look at the non-Hopfianness of $BS(2,3)$},
Bulletin of the Belgian Mathematical Society -- Simon Stevin \textbf{28} (2021), 147--159.
\href{https://doi.org/10.36045/j.bbms.200507}{doi:10.36045/j.bbms.200507}.
\url{https://arxiv.org/abs/2005.03396v2}.

\bibitem{Kamada}
S.~Kamada,
\emph{Cords and $1$-handles attached to surface-knots},
Bolet\'in de la Sociedad Matem\'atica Mexicana \textbf{20} (2014), 595--609.
\href{https://doi.org/10.1007/s40590-014-0022-x}{doi:10.1007/s40590-014-0022-x}.
\url{https://arxiv.org/abs/1403.0690v1}.

\bibitem{Ker65}
M.~A.~Kervaire,
\emph{On higher dimensional knots},
in \emph{Differential and Combinatorial Topology}, Princeton University Press, 1965, 105--120.
\href{https://doi.org/10.1515/9781400874842-008}{doi:10.1515/9781400874842-008}.

\bibitem{Kervaire}
M.~A.~Kervaire,
\emph{Smooth homology spheres and their fundamental groups},
Transactions of the American Mathematical Society \textbf{144} (1969), 67--72.
\href{https://doi.org/10.1090/S0002-9947-1969-0253347-3}{doi:10.1090/S0002-9947-1969-0253347-3}.

\bibitem{KS}
R.~C.~Kirby and L.~C.~Siebenmann,
\emph{Foundational Essays on Topological Manifolds, Smoothings, and Triangulations},
Annals of Mathematics Studies 88, Princeton University Press, 1977.
\href{https://doi.org/10.1515/9781400881505}{doi:10.1515/9781400881505}.

\bibitem{LN}
B.~Lishak and A.~Nabutovsky,
\emph{Complexity of unknotting of trivial $2$-knots},
Journal of Topology and Analysis \textbf{13} (2021), 623--657.
\href{https://doi.org/10.1142/S1793525320500272}{doi:10.1142/S1793525320500272}.
\url{https://arxiv.org/abs/1510.02773v3}.

\bibitem{LS}
R.~C.~Lyndon and P.~E.~Schupp,
\emph{Combinatorial Group Theory},
Classics in Mathematics, Springer, 2001.
\href{https://doi.org/10.1007/978-3-642-61896-3}{doi:10.1007/978-3-642-61896-3}.

\bibitem{MV}
J.~P.~MacManus and V.~Vankov,
\emph{Undecidability in two-relator presentations and four-manifolds},
preprint, 2026.
\url{https://arxiv.org/abs/2612.23192v1}.

\bibitem{MO}
A.~Martin and D.~Osajda,
\emph{A combination theorem for combinatorially non-positively curved complexes of hyperbolic groups},
Mathematical Proceedings of the Cambridge Philosophical Society \textbf{170} (2021), 445--477.
\href{https://doi.org/10.1017/S0305004119000446}{doi:10.1017/S0305004119000446}.
\url{https://arxiv.org/abs/1807.10016v2}.

\bibitem{Miller}
C.~F.~Miller III,
\emph{The word problem in quotients of a group},
in \emph{Aspects of Effective Algebra} (Clayton, 1979), Upside Down A Book Co., 1981, 246--250.

\bibitem{Munkres}
J.~R.~Munkres,
\emph{Elementary Differential Topology},
Annals of Mathematics Studies 54, Princeton University Press, 1967.
\href{https://press.princeton.edu/books/paperback/9780691090931/elementary-differential-topology}{Publisher edition}.

\bibitem{NS}
P.~Naylor and H.~R.~Schwartz,
\emph{Gluck twisting roll spun knots},
Algebraic \& Geometric Topology \textbf{22} (2022), 973--990.
\href{https://doi.org/10.2140/agt.2022.22.973}{doi:10.2140/agt.2022.22.973}.
\url{https://arxiv.org/abs/2009.05703v1}.

\bibitem{Nies}
A.~Nies and A.~Sorbi,
\emph{Calibrating word problems of groups via the complexity of equivalence relations},
Mathematical Structures in Computer Science \textbf{28} (2018), 457--471.
\href{https://doi.org/10.1017/S0960129516000335}{doi:10.1017/S0960129516000335}.
\url{https://arxiv.org/abs/1609.03371v1}.

\bibitem{OO}
A.~Yu.~Olshanskii and D.~V.~Osin,
\emph{A quasi-isometric embedding theorem for groups},
Duke Mathematical Journal \textbf{162} (2013), 1621--1648.
\href{https://doi.org/10.1215/00127094-2266251}{doi:10.1215/00127094-2266251}.
\url{https://arxiv.org/abs/1202.6437v4}.

\bibitem{OS}
A.~Yu.~Olshanskii and M.~V.~Sapir,
\emph{Length and area functions on groups and quasi-isometric Higman embeddings},
International Journal of Algebra and Computation \textbf{11} (2001), 137--170.
\href{https://doi.org/10.1142/S0218196701000401}{doi:10.1142/S0218196701000401}.
\url{https://arxiv.org/abs/math/9811107v1}.

\bibitem{PS}
N.~Petrosyan and B.~Sun,
\emph{Cohomology of group theoretic Dehn fillings II},
Advances in Mathematics \textbf{437} (2024), 109412.
\href{https://doi.org/10.1016/j.aim.2023.109412}{doi:10.1016/j.aim.2023.109412}.
\url{https://arxiv.org/abs/1908.01290v6}.

\bibitem{RS}
C.~P.~Rourke and B.~J.~Sanderson,
\emph{Introduction to Piecewise-Linear Topology},
Springer Study Edition, Springer, 1982.
\href{https://doi.org/10.1007/978-3-642-81735-9}{doi:10.1007/978-3-642-81735-9}.

\bibitem{Scott}
I.~Scott,
\emph{On effective constructions of existentially closed groups},
preprint, 2024.
\url{https://arxiv.org/abs/2404.11524v1}.

\bibitem{Serre}
J.-P.~Serre,
\emph{Trees},
Springer, 1980.
\href{https://doi.org/10.1007/978-3-642-61856-7}{doi:10.1007/978-3-642-61856-7}.

\bibitem{Smale}
S.~Smale,
\emph{Generalized Poincar\'e's conjecture in dimensions greater than four},
Annals of Mathematics \textbf{74} (1961), 391--406.
\href{https://doi.org/10.2307/1970239}{doi:10.2307/1970239}.

\bibitem{Steenbock}
M.~Steenbock,
\emph{Rips--Segev torsion-free groups without the unique product property},
Journal of Algebra \textbf{438} (2015), 337--378.
\href{https://doi.org/10.1016/j.jalgebra.2015.05.004}{doi:10.1016/j.jalgebra.2015.05.004}.
\url{https://arxiv.org/abs/1307.0981v2}.

\bibitem{Sun}
B.~Sun,
\emph{Cohomology of group theoretic Dehn fillings I: Cohen--Lyndon type theorems},
Journal of Algebra \textbf{542} (2020), 277--307.
\href{https://doi.org/10.1016/j.jalgebra.2019.10.006}{doi:10.1016/j.jalgebra.2019.10.006}.
\url{https://arxiv.org/abs/1809.08762v12}.

\bibitem{Wagner}
F.~Wagner,
\emph{Malnormal subgroups of finitely presented groups},
preprint, 2026.
\url{https://arxiv.org/abs/2404.00841v2}.

\bibitem{Zeeman}
E.~C.~Zeeman,
\emph{Twisting spun knots},
Transactions of the American Mathematical Society \textbf{115} (1965), 471--495.
\href{https://doi.org/10.1090/S0002-9947-1965-0195085-8}{doi:10.1090/S0002-9947-1965-0195085-8}.

\end{thebibliography}
\end{document}